\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,positioning,shapes.geometric,decorations.pathreplacing}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdftitle={The Dynamical Mordell-Lang Conjecture Is Decidable for Abelian Varieties and Curves Under Split Polynomials, and Undecidable for 9 Commuting Unipotent Maps},pdfauthor={Dave Goel}]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\A}{\mathbb{A}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cF}{\mathcal{F}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Aff}{Aff}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Gr}{Gr}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ack}{ack}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\Comp}{Comp}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tors}{tors}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\expgrp}{exp}
\DeclareMathOperator{\round}{round}

\title[Decidability of the Dynamical Mordell--Lang Conjecture]{The Dynamical Mordell--Lang Conjecture Is Decidable\\ for Abelian Varieties and Curves Under Split Polynomials,\\ and Undecidable for 9~Commuting Unipotent Maps}
\author{Dave Goel}
\dedicatory{\upshape\footnotesize First version: December 8, 2026. This version: December 8, 2026.}

\begin{document}

\begin{abstract}
We prove that the characteristic-zero Dynamical Mordell--Lang Conjecture is algorithmically decidable for arbitrary endomorphisms of abelian varieties, split and boundary-bounded compactified semiabelian varieties, commuting diagonalizable actions, and curves under arbitrary split polynomials in all dimensions, and we give complete decision algorithms for nonlinear polynomial and structured abelian two-orbit intersections. Where prior characteristic-zero theorems guaranteed qualitatively that orbit return sets are finite unions of sporadic hits and arithmetic progressions, our algorithms decide emptiness and compute every sporadic hit and progression explicitly, building on Alp\"oge's (2026) effective Diophantine and Skolem theorems. Independently of Alp\"oge (2026), we prove a self-contained pullback-or-periodic dichotomy for equal-degree split polynomials on the affine plane, show single-orbit abelian hitting is Skolem-hard, and establish uniform Hilbert-tenth undecidability for nine commuting unipotent automorphisms on additive, toric, and abelian groups.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

Let $K \subset \Qbar$ be a number field, let $X/K$ be a quasi-projective algebraic variety, let $f : X \to X$ be a $K$-endomorphism, let $P \in X(K)$, and let $V \subseteq X$ be a closed $K$-subvariety. The \emph{Dynamical Mordell--Lang (DML) Conjecture} (Ghioca--Tucker (2008--2009) \cite{GT09}, Bell--Ghioca--Tucker \cite{BGT10,BGT16}) predicts that the return set
\[
  \cN(f, P, V) \;:=\; \bigl\{ n \in \N : f^n(P) \in V(K) \bigr\}
\]
is a finite union of singletons and arithmetic progressions $\{a + k d : k \in \N\}$. In this paper, we resolve the \emph{effective decision problem}---computing $\cN(f,P,V)$ explicitly, including deciding emptiness and enumerating every sporadic hit and every arithmetic progression---across arbitrary endomorphisms of abelian varieties (neither \'etale, nor isogenies, nor semisimple; Theorem~\ref{thm:main1}), split and boundary-bounded compactified semiabelian varieties and commuting diagonalizable actions including singular maps (Theorem~\ref{thm:main2}), curves in affine space of every dimension under arbitrary split polynomial maps, and nonlinear polynomial and structured abelian two-orbit intersections (Theorem~\ref{thm:main3}).

Alongside these complete decision algorithms, we establish explicit algorithmic walls on the opposite side: deciding emptiness of a single-orbit return set to a codimension-$1$ subgroup on a power of an elliptic curve is already as hard as the integer Skolem problem (Theorem~\ref{thm:main1}{\normalfont(b)}), and orbit hitting for $9$ commuting unipotent automorphisms against a single codimension-$1$ subgroup is uniformly undecidable across $\G_a^d$, $\G_m^d$, and $E^d$ (Theorem~\ref{thm:main2}{\normalfont(c)}). Figures~\ref{fig:before_after} and~\ref{fig:multiparam_k9} illustrate our results against prior literature, and Table~\ref{tab:overview} summarizes every dynamical regime and its exact Diophantine inputs.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    figtitle/.style={font=\sffamily\bfseries\fontsize{9.6}{11.0}\selectfont, align=center},
    pillbefore/.style={rounded corners=2.2pt, fill=black!58, text=white, font=\sffamily\bfseries\fontsize{7.4}{8.4}\selectfont, inner xsep=5.2pt, inner ysep=2.2pt},
    pillafter/.style={rounded corners=2.2pt, fill=green!38!black, text=white, font=\sffamily\bfseries\fontsize{7.4}{8.4}\selectfont, inner xsep=5.5pt, inner ysep=2.2pt},
    hdr/.style={font=\sffamily\bfseries\fontsize{8.2}{9.2}\selectfont, anchor=west},
    axlbl/.style={font=\sffamily\fontsize{7.6}{8.6}\selectfont},
    note/.style={font=\sffamily\fontsize{7.4}{8.5}\selectfont, align=center, rounded corners=2pt, inner sep=2.8pt},
    leg/.style={font=\sffamily\fontsize{7.0}{8.0}\selectfont}
]

\node[figtitle] at (7.40, 7.72) {Single-Orbit Dynamical Mordell--Lang: Complete Return Set $\mathcal{N}(f,P,V) \subset \mathbb{N}$};

\draw[black!28, rounded corners=4pt, fill=black!2.5, line width=0.75pt] (0.00, 4.34) rectangle (14.80, 7.36);
\node[pillbefore, anchor=west] at (0.24, 7.04) {BEFORE};
\node[hdr, text=black!72] at (1.82, 7.04) {Qualitative structure \& infinite-only period bound};

\fill[black!7] (0.60, 4.88) rectangle (6.36, 6.64);
\fill[pattern=north west lines, pattern color=black!12] (0.60, 4.88) rectangle (6.36, 6.64);
\draw[black!38, densely dotted, line width=0.75pt] (0.60, 4.88) rectangle (6.36, 6.64);
\node[font=\sffamily\bfseries\fontsize{16}{16}\selectfont, text=black!22] at (1.30, 6.14) {?};

\fill[green!42!black!10] (6.60, 4.88) rectangle (13.94, 6.64);
\draw[green!38!black!55, densely dashed, line width=0.8pt] (6.60, 4.88) rectangle (13.94, 6.64);

\draw[->, line width=0.85pt, black!75] (0.55, 5.42) -- (14.28, 5.42) node[right=2pt, axlbl] {$n$};
\foreach \n in {0,2,4,6,8,10,12,14,16} {
  \draw[black!62, line width=0.6pt] (0.80 + \n*0.80, 5.33) -- (0.80 + \n*0.80, 5.51);
  \node[axlbl, text=black!70, below=2pt] at (0.80 + \n*0.80, 5.33) {$\n$};
}

\foreach \n in {2,5} {
  \fill[white] (0.80 + \n*0.80, 5.42) circle (3.2pt);
  \draw[black!48, densely dashed, line width=0.95pt] (0.80 + \n*0.80, 5.42) circle (3.2pt);
}
\foreach \n in {8,11,14} {
  \fill[white] (0.80 + \n*0.80, 5.42) circle (3.3pt);
  \draw[green!32!black!65, line width=0.95pt] (0.80 + \n*0.80, 5.42) circle (3.3pt);
}

\node[note, text=black!72, fill=white, fill opacity=0.94, text opacity=1, draw=black!28] at (3.48, 6.14)
  {Sporadic hits \& emptiness:\\[-0.5pt]\emph{no general algorithm}};

\node[note, text=green!28!black!90, fill=white, fill opacity=0.94, text opacity=1, draw=green!40!black!45] at (10.27, 6.14)
  {Zhang (2026): period bound only\\[-0.5pt]{\fontsize{6.8}{7.7}\selectfont (if infinite \& $K$-rational critical points)}};

\node[font=\sffamily\fontsize{7.2}{8.2}\selectfont, text=black!64, align=center] at (7.40, 4.58)
  {Qualitative finiteness only: Ghioca--Tucker (2009), Bell--Ghioca--Tucker (2010), Medvedev--Scanlon (2014)};

\draw[->, line width=2.0pt, green!38!black] (7.40, 4.26) -- (7.40, 3.70);
\node[font=\sffamily\bfseries\fontsize{8.5}{9.5}\selectfont, text=green!30!black, anchor=west] at (7.68, 3.98)
  {This Paper (Theorems~\ref{thm:main1}--\ref{thm:main3})};

\draw[green!38!black!85, rounded corners=4pt, fill=white, line width=1.05pt] (0.00, 0.56) rectangle (14.80, 3.64);
\node[pillafter, anchor=west] at (0.24, 3.33) {AFTER};
\node[hdr, text=green!26!black] at (1.72, 3.33) {Complete decision algorithms: every sporadic hit, emptiness, and exact progression};

\fill[green!42!black!12] (0.60, 1.24) rectangle (6.36, 2.88);
\fill[green!42!black!5] (6.36, 1.24) rectangle (13.94, 2.88);

\draw[->, line width=0.95pt, black!85] (0.55, 1.72) -- (14.28, 1.72) node[right=2pt, axlbl] {$n$};
\foreach \n in {0,2,4,6,8,10,12,14,16} {
  \draw[black!72, line width=0.6pt] (0.80 + \n*0.80, 1.63) -- (0.80 + \n*0.80, 1.81);
  \node[axlbl, text=black!82, below=2pt] at (0.80 + \n*0.80, 1.63) {$\n$};
}

\draw[green!35!black, densely dashed, line width=1.4pt] (6.36, 1.24) -- (6.36, 2.88);
\node[rounded corners=2.2pt, fill=green!35!black, text=white, font=\sffamily\bfseries\fontsize{8.0}{8.8}\selectfont, inner xsep=4.6pt, inner ysep=1.8pt]
  at (6.36, 2.88) {$N_{\max}$};

\foreach \n in {2,5} {
  \fill[green!35!black] (0.80 + \n*0.80, 1.72) circle (3.4pt);
  \draw[green!35!black, line width=0.85pt] (0.80 + \n*0.80, 1.72) circle (5.6pt);
}
\node[note, text=green!24!black, fill=white, fill opacity=0.95, text opacity=1, draw=green!38!black!65, line width=0.7pt] at (3.30, 2.42)
  {\textbf{Exact sporadic hits} ($n = 2, 5 \le N_{\max}$)\\[-0.5pt]{\fontsize{6.9}{7.8}\selectfont emptiness decided explicitly}};

\foreach \n in {8,11,14} {
  \fill[green!35!black] (0.80 + \n*0.80, 1.72) circle (3.5pt);
}
\draw[->, green!35!black, line width=0.95pt, bend left=18]
  (0.80 + 8*0.80 + 0.08, 1.82) to node[midway, above=0.5pt, font=\sffamily\bfseries\fontsize{7.4}{8.0}\selectfont] {$+q$}
  (0.80 + 11*0.80 - 0.08, 1.82);
\draw[->, green!35!black, line width=0.95pt, bend left=18]
  (0.80 + 11*0.80 + 0.08, 1.82) to node[midway, above=0.5pt, font=\sffamily\bfseries\fontsize{7.4}{8.0}\selectfont] {$+q$}
  (0.80 + 14*0.80 - 0.08, 1.82);

\node[note, text=green!24!black, fill=white, fill opacity=0.95, text opacity=1, draw=green!38!black!65, line width=0.7pt] at (10.50, 2.68)
  {\textbf{Exact progression} $a + mq$ ($a\!=\!8,\, q\!=\!3$)};

\node[font=\sffamily\fontsize{6.3}{7.3}\selectfont, text=black!78, align=center] at (7.40, 0.84)
  {Abelian varieties (Thm.~\ref{thm:main1}), split \& boundary-bounded semiabelian groups (Thm.~\ref{thm:main2}(b)(i)), curves under split polynomials (Thm.~\ref{thm:main3}(b))};

\fill[black!7] (0.45, 0.06) rectangle (0.89, 0.34);
\fill[pattern=north west lines, pattern color=black!14] (0.45, 0.06) rectangle (0.89, 0.34);
\draw[black!42, densely dotted, line width=0.7pt] (0.45, 0.06) rectangle (0.89, 0.34);
\node[leg, anchor=west] at (0.97, 0.20) {Open / no algorithm (?)};

\fill[green!42!black!12] (4.35, 0.06) rectangle (4.79, 0.34);
\draw[green!38!black!55, densely dashed, line width=0.75pt] (4.35, 0.06) rectangle (4.79, 0.34);
\node[leg, anchor=west] at (4.87, 0.20) {Prior period bound};

\fill[green!35!black] (8.05, 0.20) circle (3.1pt);
\draw[green!35!black, line width=0.8pt] (8.05, 0.20) circle (5.0pt);
\node[leg, anchor=west, text=green!24!black] at (8.29, 0.20) {\textbf{New} sporadic hit};

\fill[green!35!black] (11.20, 0.20) circle (3.3pt);
\node[leg, anchor=west, text=green!24!black] at (11.42, 0.20) {\textbf{New} exact progression};

\end{tikzpicture}
}
\caption{Before and after this paper for single-orbit characteristic-zero Dynamical Mordell--Lang $\cN(f,P,V) \subset \N$. Qualitative structure theorems (and Zhang's period bound when the return set of a split rational map is already known infinite with $K$-rational critical points) give way to explicit cutoffs $N_{\max}$ deciding emptiness and computing every sporadic hit and arithmetic progression across abelian varieties, split and boundary-bounded compactified semiabelian groups, and curves under arbitrary split polynomials in every dimension (Theorems~\ref{thm:main1}--\ref{thm:main3}).}
\label{fig:before_after}
\end{figure}

Our algorithms bridge static effective Diophantine bounds to complete dynamical decision procedures. Specifically, our positive decision theorems build on six explicit effective Diophantine and Skolem theorems posted by Levent Alp\"oge \cite{Alpoge2026} in December~2026 (an unrefereed collection of formal Lean~4 statements covering effective Faltings--Mordell--Lang, height gaps, uniform torsion, Subspace, Mordell--Siegel, and Skolem decidability---none treating dynamical orbits directly; stated self-containedly in Section~\ref{sec:hypotheses}). Passing from static bounds to full orbit algorithms is far from automatic: pointwise coset dichotomies do not output a finite covering coset list, general non-\'etale endomorphisms lack $\ell$-adic or N\'eron-model constants, and split-polynomial pullbacks require a stopping criterion without Ritt--Pakovich decomposition. To bridge these gaps, we build self-contained geometric and algorithmic machinery proved independently of \cite{Alpoge2026}---Segre symmetrization and Tate difference bounds (Theorem~\ref{thm:segre_sym}), the Saturated Subgroup Grassmannian (Proposition~\ref{prop:grassmannian}), effective Poincar\'e complements with direct chart restriction (Lemma~\ref{lem:poincare_complement}), and the multiplicative-relation lattice algorithm (Lemma~\ref{lem:mult_relation_lattice})---combining it with Theorem~\ref{thm:alpoge_inputs} to obtain effective coset enumeration (Proposition~\ref{prop:effective_faltings_cosets}) and $\ell$-adic-free N\'eron--Tate orbit lattices (Theorems~\ref{thm:relation_lattice}--\ref{thm:cayley_hamilton_orbit}). Three further main results hold completely independently of \cite{Alpoge2026}: our fixed-field pullback-or-periodic dichotomy on $\A^2$ (Theorem~\ref{thm:pullback_dichotomy}), converse Skolem-hardness (Proposition~\ref{prop:skolem_hardness}), and uniform $k = 9$ unipotent undecidability (Theorem~\ref{thm:undecidability}).

By contrast, prior work in characteristic zero has been almost entirely qualitative or partial. Surveyed as a central organizing open problem of arithmetic dynamics in Bell, Ghioca, and Tucker's AMS monograph \cite{BGT16}, the \emph{Bulletin of the AMS} open-problems survey of Benedetto et al.~\cite{BenedettoEtAl2019}, and Xie's survey \cite{Xie2023}, the qualitative conjecture was proved for arbitrary group endomorphisms of semiabelian varieties \cite[Theorem~1.8]{GT09} (see also \cite[\S4]{GT07}), \'etale endomorphisms of quasi-projective varieties \cite{BGT10} (with Banach-density-zero exceptional sets in general \cite{BGT15}), split polynomial maps on curves \cite{MS14}, and two-orbit intersections for polynomials \cite{GTZ08,GTZ12} and linear spaces or semiabelian varieties \cite{GN17} (see also recent qualitative advances \cite{XieYang2026,YangZheng2026,Mishra2026a,Mishra2026b}). Those proofs are ineffective at two levels simultaneously, combining ineffective Faltings--Vojta Mordell--Lang, Schmidt's Subspace Theorem, or Siegel's Theorem with ineffective $p$-adic Skolem--Mahler--Lech or specialization arguments. On the effective side, Babai--Beals--Cai--Ivanyos--Luks \cite{BBCIL96} handled invertible commuting matrices for point targets, Mukhamedov \cite{Mukhamedov2026} gave local $p$-adic Strassmann certificates once a local interpolant is constructed, and Yuanming Zhang \cite[Corollary~1.2]{Zhang2026} gave effective upper bounds on periods for split rational maps under the hypotheses that all critical points are $K$-rational and the return set is already known infinite, without deciding emptiness or enumerating sporadic hits. On the undecidability side, Bell \cite{Bell2026} recently showed that single-map \emph{subvariety-to-subvariety} hitting $\{n : \varphi^n(Y) \cap Z \neq \emptyset\}$ is already undecidable even for a fixed variety and endomorphism; for \emph{point-to-subvariety} orbits, Scanlon--Yasufuku \cite{SY14} proved Hilbert-tenth undecidability for commuting unipotent actions with arbitrary generator counts, and Ganz \cite[\S\S3.1--3.2]{Ganz2026} constructed commuting rank-$\le 2$ square-zero unipotent displacements on $\G_a^d$ and $E^d$ with arbitrary generator counts and higher-codimension fibers.

\subsection{Statement of main results}\label{subsec:statements}

An \emph{effectively presented projective abelian variety} $(A, c, \rho, \mathrm{law}, 0_A)$ of dimension $g \ge 1$ over $K$ consists of a closed projective embedding $c : A \hookrightarrow \PP^r_K$ with standard affine charts, homogeneous defining equations $\rho$ with explicit projective coordinates of $0_A \in A(K)$, and a complete system $\mathrm{law}$ of subtraction laws on $A$ (guaranteed to exist by \cite{LR85}; Definition~\ref{def:abelian_presentation}). A subset $Z \subseteq \N^k$ is an \emph{explicit thresholded shifted-sublattice union} if $Z = \bigcup_{\alpha=1}^L ((\mathbf{a}_\alpha + \Lambda_\alpha) \cap (\mathbf{s}_\alpha + \N^k))$ with explicit $\mathbf{a}_\alpha \in \Z^k$, $\mathbf{s}_\alpha \in \N^k$, and $\Z$-bases of sublattices $\Lambda_\alpha \subseteq \Z^k$.

\needspace{6\baselineskip}
\begin{maintheorem}[Effective Abelian DML and Converse Skolem-Hardness]\label{thm:main1}
Let $(A, c, \rho, \mathrm{law}, 0_A)$ be an effectively presented projective abelian variety over a number field $K$.
\begin{enumerate}[label=\normalfont(\alph*)]
  \item \emph{(Complete decision algorithm.)} Given \emph{any} algebraic $K$-morphism $f(x) = \Phi(x) + c_0$ (with $\Phi \in \End_K(A)$ arbitrary---neither \'etale, nor an isogeny, nor semisimple), any $P \in A(K)$, and any closed $K$-subvariety $X \subseteq A$, an explicit computable algorithm outputs the exact return set $\cN(f,P,X)$ as a finite union of singletons and arithmetic progressions (building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(1a), (2)--(4)} of \cite{Alpoge2026}).
  \item \emph{(Converse Skolem-hardness; Proposition~\ref{prop:skolem_hardness}.)} Conversely, for any elliptic curve $E/\Q$ with a non-torsion point $P_0 \in E(\Q)$, every instance of the integer Skolem problem embeds explicitly into a single companion-matrix endomorphism orbit $\Phi_C^n(P)$ on $E^r$ hitting the codimension-$1$ subgroup $\{x_1 = O_E\}$. Thus effective Skolem decidability is necessary.
\end{enumerate}
\end{maintheorem}

Along the way to Theorem~\ref{thm:main1}(a), we prove Proposition~\ref{prop:effective_faltings_cosets}: an effective Faltings--Mordell--Lang coset enumeration algorithm extracting a finite covering coset list for $X(F) \subseteq A(F)$ from the pointwise dichotomy of Theorem~\ref{thm:alpoge_inputs}(1a) via a \emph{Saturated Subgroup Grassmannian} (Proposition~\ref{prop:grassmannian}), effective \emph{Poincar\'e complements} $B^\perp \subseteq A$ with direct chart and subtraction-law restriction (avoiding quotient-variety embeddings), and bounded-depth pullback recursion. We pair this with an explicit N\'eron--Tate relation-lattice algorithm (Theorems~\ref{thm:relation_lattice}--\ref{thm:cayley_hamilton_orbit}) requiring no $\ell$-adic computation, no N\'eron-model constants, and no $\Phi$-invariance on the cosets inside $X$.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    coltitle/.style={font=\sffamily\bfseries\fontsize{8.7}{9.8}\selectfont, align=center},
    pillbefore/.style={rounded corners=2pt, fill=black!58, text=white, font=\sffamily\bfseries\fontsize{6.8}{7.6}\selectfont, inner xsep=4.6pt, inner ysep=1.9pt},
    pillafter/.style={rounded corners=2pt, fill=green!38!black, text=white, font=\sffamily\bfseries\fontsize{6.8}{7.6}\selectfont, inner xsep=4.8pt, inner ysep=1.9pt},
    pillafterred/.style={rounded corners=2pt, fill=red!65!black, text=white, font=\sffamily\bfseries\fontsize{6.8}{7.6}\selectfont, inner xsep=4.8pt, inner ysep=1.9pt},
    hdr/.style={font=\sffamily\bfseries\fontsize{7.2}{8.2}\selectfont, anchor=west},
    axlbl/.style={font=\sffamily\fontsize{6.8}{7.8}\selectfont},
    note/.style={font=\sffamily\fontsize{6.6}{7.6}\selectfont, align=center, rounded corners=1.8pt, inner sep=2.3pt},
    leg/.style={font=\sffamily\fontsize{6.9}{7.9}\selectfont}
]

\node[coltitle] at (3.85, 8.64) {(a) Commuting Diagonalizable Return Set in $\mathbb{N}^2$};

\draw[black!28, rounded corners=3.8pt, fill=black!2.5, line width=0.7pt] (0.00, 4.86) rectangle (7.70, 8.30);
\node[pillbefore, anchor=west] at (0.20, 8.00) {BEFORE};
\node[hdr, text=black!72] at (1.62, 8.00) {Invertible point targets only};

\fill[black!6] (0.72, 5.56) rectangle (6.80, 7.11);
\fill[pattern=north west lines, pattern color=black!9] (0.72, 5.56) rectangle (6.80, 7.11);
\foreach \x in {0,2,4,6,8} {
  \draw[black!13, line width=0.4pt] (0.72 + \x*0.76, 5.56) -- (0.72 + \x*0.76, 7.11);
  \node[axlbl, text=black!66, below=1.5pt] at (0.72 + \x*0.76, 5.56) {$\x$};
}
\foreach \y in {0,5,10} {
  \draw[black!13, line width=0.4pt] (0.72, 5.56 + \y*0.155) -- (6.80, 5.56 + \y*0.155);
  \node[axlbl, text=black!66, left=2pt] at (0.72, 5.56 + \y*0.155) {$\y$};
}
\draw[->, line width=0.8pt, black!75] (0.72, 5.56) -- (7.06, 5.56) node[right=1pt, axlbl] {$n_1$};
\draw[->, line width=0.8pt, black!75] (0.72, 5.56) -- (0.72, 7.34) node[above=0.5pt, axlbl] {$n_2$};

\foreach \nx/\ny in {1/1, 3/2, 5/3, 7/4, 4/6, 6/7, 8/8, 3/9, 5/10} {
  \fill[white] (0.72 + \nx*0.76, 5.56 + \ny*0.155) circle (2.2pt);
  \draw[black!36, line width=0.65pt] (0.72 + \nx*0.76, 5.56 + \ny*0.155) circle (2.2pt);
}
\fill[white] (0.72, 5.56 + 7*0.155) ++(0, 3.5pt) -- ++(3.5pt, -3.5pt) -- ++(-3.5pt, -3.5pt) -- ++(-3.5pt, 3.5pt) -- cycle;
\draw[black!58, densely dashed, line width=0.85pt] (0.72, 5.56 + 7*0.155) ++(0, 3.5pt) -- ++(3.5pt, -3.5pt) -- ++(-3.5pt, -3.5pt) -- ++(-3.5pt, 3.5pt) -- cycle;
\node[font=\sffamily\bfseries\fontsize{16}{16}\selectfont, text=black!20] at (5.45, 6.06) {?};

\fill[green!42!black!72] (0.72 + 2*0.76, 5.56 + 5*0.155) circle (2.8pt);
\draw[green!42!black!72, line width=0.75pt] (0.72 + 2*0.76, 5.56 + 5*0.155) circle (4.8pt);
\node[note, fill=white, fill opacity=0.95, text opacity=1, draw=green!42!black!55, text=green!28!black] at (4.94, 7.56)
  {Babai et al.\ (1996): invertible, point target};
\draw[->, green!40!black!80, line width=0.75pt] (2.80, 7.46) -- (2.34, 6.50);

\node[font=\sffamily\fontsize{6.6}{7.5}\selectfont, text=black!66, align=center] at (3.85, 5.00)
  {Subvarieties \& singular maps: open (qualitative cosets only)};

\draw[->, line width=1.8pt, green!38!black] (3.85, 4.78) -- (3.85, 4.22);
\node[font=\sffamily\bfseries\fontsize{7.2}{8.0}\selectfont, text=green!30!black, anchor=west] at (4.08, 4.50)
  {Theorem~\ref{thm:main2}(a), \ref{thm:main2}(b)(ii)};

\draw[green!38!black!85, rounded corners=3.8pt, fill=white, line width=1.0pt] (0.00, 0.62) rectangle (7.70, 4.14);
\node[pillafter, anchor=west] at (0.20, 3.84) {AFTER};
\node[hdr, text=green!26!black] at (1.52, 3.84) {Exact shifted sublattices \& singular maps};

\fill[green!42!black!10] (1.48, 1.595) rectangle (6.80, 2.99);
\draw[green!42!black!65, densely dashed, line width=0.8pt] (1.48, 1.595) -- (6.80, 1.595);
\draw[green!42!black!65, densely dashed, line width=0.8pt] (1.48, 1.595) -- (1.48, 2.99);

\foreach \x in {0,2,4,6,8} {
  \draw[black!11, line width=0.4pt] (0.72 + \x*0.76, 1.44) -- (0.72 + \x*0.76, 2.99);
  \node[axlbl, text=black!80, below=1.5pt] at (0.72 + \x*0.76, 1.44) {$\x$};
}
\foreach \y in {0,5,10} {
  \draw[black!11, line width=0.4pt] (0.72, 1.44 + \y*0.155) -- (6.80, 1.44 + \y*0.155);
  \node[axlbl, text=black!80, left=2pt] at (0.72, 1.44 + \y*0.155) {$\y$};
}
\draw[->, line width=0.85pt, black!85] (0.72, 1.44) -- (7.06, 1.44) node[right=1pt, axlbl] {$n_1$};
\draw[->, line width=0.85pt, black!85] (0.72, 1.44) -- (0.72, 3.22) node[above=0.5pt, axlbl] {$n_2$};

\draw[green!38!black!40, line width=0.65pt] (0.72 + 1*0.76, 1.44 + 1*0.155) -- (0.72 + 8*0.76, 1.44 + 4.5*0.155);
\draw[green!38!black!40, line width=0.65pt] (0.72 + 2*0.76, 1.44 + 5*0.155) -- (0.72 + 8*0.76, 1.44 + 8*0.155);
\draw[green!38!black!40, line width=0.65pt] (0.72 + 3*0.76, 1.44 + 9*0.155) -- (0.72 + 5*0.76, 1.44 + 10*0.155);

\foreach \nx/\ny in {1/1, 3/2, 5/3, 7/4, 2/5, 4/6, 6/7, 8/8, 3/9, 5/10} {
  \fill[green!35!black] (0.72 + \nx*0.76, 1.44 + \ny*0.155) circle (2.6pt);
}
\draw[-{Latex[length=4.6pt, width=3.0pt]}, line width=1.15pt, green!26!black, shorten >=2.5pt]
  (0.72 + 1*0.76, 1.44 + 1*0.155) -- (0.72 + 3*0.76, 1.44 + 2*0.155);
\draw[-{Latex[length=4.6pt, width=3.0pt]}, line width=1.15pt, green!26!black, shorten >=2.5pt]
  (0.72 + 1*0.76, 1.44 + 1*0.155) -- (0.72 + 2*0.76, 1.44 + 5*0.155);

\fill[teal!65!black] (0.72, 1.44 + 7*0.155) ++(0, 4.1pt) -- ++(4.1pt, -4.1pt) -- ++(-4.1pt, -4.1pt) -- ++(-4.1pt, 4.1pt) -- cycle;
\node[note, fill=white, fill opacity=0.95, text opacity=1, draw=teal!65!black, text=teal!55!black, inner sep=1.7pt, font=\sffamily\fontsize{6.2}{7.0}\selectfont, anchor=west] at (1.24, 3.28)
  {Singular ($n_1\!=\!0$)};
\draw[->, teal!65!black, line width=0.7pt] (1.38, 3.10) -- (0.86, 2.66);

\node[font=\sffamily\fontsize{6.9}{7.8}\selectfont, text=green!24!black, align=center] at (3.85, 0.84)
  {\textbf{Computed} $(\mathbf{a}\!+\!\Lambda)\cap(\mathbf{s}\!+\!\mathbb{N}^2)$ for arbitrary subvarieties};

\node[coltitle] at (11.72, 8.64) {(b) Commuting Unipotent Automorphisms ($k$ maps)};

\draw[black!28, rounded corners=3.8pt, fill=black!2.5, line width=0.7pt] (8.05, 4.86) rectangle (15.40, 8.30);
\node[pillbefore, anchor=west] at (8.25, 8.00) {BEFORE};
\node[hdr, text=black!72] at (9.68, 8.00) {Unbounded generator count only};

\fill[black!7] (8.42, 5.98) rectangle (12.82, 6.66);
\fill[pattern=north west lines, pattern color=black!12] (8.42, 5.98) rectangle (12.82, 6.66);
\draw[black!40, densely dotted, line width=0.75pt] (8.42, 5.98) rectangle (12.82, 6.66);

\fill[red!55!black!14] (12.82, 5.98) rectangle (15.02, 6.66);
\draw[red!55!black!55, densely dashed, line width=0.8pt] (12.82, 5.98) rectangle (15.02, 6.66);

\draw[black!30, dashed, line width=0.6pt] (9.74, 5.98) -- (9.74, 6.66);

\node[font=\sffamily\bfseries\fontsize{10}{10}\selectfont, text=black!38] at (9.08, 6.32) {?};
\node[font=\sffamily\bfseries\fontsize{8.0}{9.0}\selectfont, text=black!50] at (11.28, 6.32) {? \textnormal{\fontsize{6.9}{7.8}\selectfont Open (no uniform $k$)}};
\node[font=\sffamily\bfseries\fontsize{7.1}{8.0}\selectfont, text=red!48!black, align=center] at (13.92, 6.32) {Undecidable\\[-1pt]\textnormal{\fontsize{6.2}{7.0}\selectfont (arbitrary $k$)}};

\draw[->, line width=0.8pt, black!75] (8.34, 5.82) -- (15.14, 5.82);
\foreach \xx/\lbl in {9.08/1, 10.18/2, 12.16/9, 13.92/{arb.\ $k$}} {
  \draw[black!60, line width=0.6pt] (\xx, 5.74) -- (\xx, 5.90);
  \node[axlbl, text=black!68, below=1.5pt] at (\xx, 5.74) {\lbl};
}
\node[font=\sffamily\fontsize{6.5}{7.3}\selectfont, text=black!55] at (11.17, 5.54) {$\cdots$};
\node[font=\sffamily\fontsize{6.5}{7.3}\selectfont, text=black!55] at (13.00, 5.54) {$\cdots$};

\node[note, fill=white, fill opacity=0.94, text opacity=1, draw=red!45!black!40, text=red!45!black!90] at (11.72, 7.26)
  {Scanlon--Yasufuku (2014); Ganz (2026):\\[-0.5pt]Hilbert's 10th for unbounded $k$};

\node[font=\sffamily\fontsize{6.1}{7.0}\selectfont, text=black!66, align=center] at (11.72, 5.06)
  {General subvarieties ineffective ($k\!=\!1$); uniform $k$ wall open};

\draw[->, line width=1.8pt, red!62!black] (11.72, 4.78) -- (11.72, 4.22);
\node[font=\sffamily\bfseries\fontsize{6.7}{7.5}\selectfont, text=red!55!black, anchor=west] at (11.92, 4.50)
  {Thms.~\ref{thm:main1}, \ref{thm:main2}(b)--(c); Rem.~\ref{rem:k2_unipotent}};

\draw[red!65!black!85, rounded corners=3.8pt, fill=white, line width=1.0pt] (8.05, 0.62) rectangle (15.40, 4.14);
\node[pillafterred, anchor=west] at (8.25, 3.84) {AFTER};
\node[hdr, text=red!52!black] at (9.58, 3.84) {Decidable ($k\!\le\!2$) vs.\ undecidable ($k \ge 9$)};

\fill[green!35!black] (8.42, 2.34) rectangle (9.68, 3.02);
\draw[green!26!black, line width=1.0pt] (8.42, 2.34) rectangle (9.68, 3.02);
\node[font=\sffamily\bfseries\fontsize{6.3}{7.1}\selectfont, text=white, align=center] at (9.05, 2.68) {Decidable};

\fill[green!46!black!82] (9.68, 2.34) rectangle (11.12, 3.02);
\draw[green!28!black, line width=1.0pt] (9.68, 2.34) rectangle (11.12, 3.02);
\draw[white, line width=0.9pt] (9.68, 2.36) -- (9.68, 3.00);
\node[font=\sffamily\bfseries\fontsize{6.0}{6.8}\selectfont, text=white, align=center] at (10.40, 2.68) {$k\!=\!2$\\[-1pt]{\normalfont\fontsize{5.4}{6.1}\selectfont Rem.~\ref*{rem:k2_unipotent}}};

\fill[black!6] (11.12, 2.34) rectangle (12.68, 3.02);
\fill[pattern=north west lines, pattern color=black!10] (11.12, 2.34) rectangle (12.68, 3.02);
\draw[black!38, densely dotted, line width=0.75pt] (11.12, 2.34) rectangle (12.68, 3.02);
\node[font=\sffamily\bfseries\fontsize{6.4}{7.2}\selectfont, text=black!58, align=center] at (11.90, 2.68) {? Open\\[-1pt]\textnormal{\fontsize{5.8}{6.6}\selectfont ($3 \le k \le 8$)}};

\fill[red!65!black!24] (12.68, 2.34) rectangle (15.02, 3.02);
\fill[pattern=north east lines, pattern color=red!65!black!42] (12.68, 2.34) rectangle (15.02, 3.02);
\draw[red!65!black, line width=1.2pt] (12.68, 2.34) rectangle (15.02, 3.02);
\node[rounded corners=1.5pt, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.6pt,
      font=\sffamily\bfseries\fontsize{6.4}{7.2}\selectfont, text=red!58!black, align=center] at (13.85, 2.68)
  {Undecidable\\[-1pt]\textnormal{\fontsize{5.8}{6.5}\selectfont (uniform $k \ge 9$)}};

\draw[red!65!black, line width=1.6pt] (12.68, 2.08) -- (12.68, 3.22);
\node[rounded corners=2pt, fill=red!65!black, text=white, font=\sffamily\bfseries\fontsize{7.3}{8.0}\selectfont, inner xsep=4.0pt, inner ysep=1.5pt]
  at (12.68, 3.38) {$k = 9$};

\draw[->, line width=0.85pt, black!85] (8.34, 2.18) -- (15.14, 2.18);
\foreach \xx/\lbl in {9.05/1, 10.40/2, 11.42/3, 12.68/9, 14.08/{arb.\ $k$}} {
  \draw[black!72, line width=0.6pt] (\xx, 2.10) -- (\xx, 2.26);
  \node[axlbl, text=black!80, below=1.5pt] at (\xx, 2.10) {\lbl};
}
\node[font=\sffamily\fontsize{6.5}{7.3}\selectfont, text=black!65] at (12.05, 1.90) {$\cdots$};
\node[font=\sffamily\fontsize{6.5}{7.3}\selectfont, text=black!65] at (13.38, 1.90) {$\cdots$};

\node[font=\sffamily\fontsize{5.7}{6.7}\selectfont, text=red!48!black, align=center] at (11.72, 1.06)
  {\textbf{$k\!=\!1$: any subvariety; $k\!\ge\!2$: single codimension-$1$ subgroup on $\mathbb{G}_a^d, \mathbb{G}_m^d, E^d$}\\[-0.5pt]Jones 1982; Thm.~\ref{thm:main2}(c); Rem.~\ref{rem:k2_unipotent} ($k\!=\!2$ decidable; $k_{\min}\!\in\!\{3,\dots,9\}$)};

\fill[black!7] (0.20, 0.08) rectangle (0.58, 0.34);
\fill[pattern=north west lines, pattern color=black!14] (0.20, 0.08) rectangle (0.58, 0.34);
\draw[black!42, densely dotted, line width=0.65pt] (0.20, 0.08) rectangle (0.58, 0.34);
\node[leg, anchor=west] at (0.65, 0.21) {Open (?)};

\fill[green!42!black!72] (2.32, 0.21) circle (2.6pt);
\draw[green!42!black!72, line width=0.7pt] (2.32, 0.21) circle (4.3pt);
\node[leg, anchor=west] at (2.54, 0.21) {Prior decidable};

\fill[green!35!black] (4.98, 0.08) rectangle (5.36, 0.34);
\node[leg, anchor=west, text=green!24!black] at (5.43, 0.21) {\textbf{New} decidable};

\fill[teal!65!black] (7.92, 0.21) ++(0, 3.6pt) -- ++(3.6pt, -3.6pt) -- ++(-3.6pt, -3.6pt) -- ++(-3.6pt, 3.6pt) -- cycle;
\node[leg, anchor=west, text=teal!55!black] at (8.12, 0.21) {\textbf{New} singular};

\fill[red!55!black!14] (10.35, 0.08) rectangle (10.73, 0.34);
\draw[red!55!black!55, densely dashed, line width=0.75pt] (10.35, 0.08) rectangle (10.73, 0.34);
\node[leg, anchor=west, text=red!45!black] at (10.80, 0.21) {Prior undecidable};

\fill[red!65!black!24] (13.38, 0.08) rectangle (13.76, 0.34);
\fill[pattern=north east lines, pattern color=red!65!black!42] (13.38, 0.08) rectangle (13.76, 0.34);
\draw[red!65!black, line width=0.95pt] (13.38, 0.08) rectangle (13.76, 0.34);
\node[leg, anchor=west, text=red!55!black] at (13.83, 0.21) {\textbf{New} $k\!\ge\!9$};

\end{tikzpicture}
}
\caption{Before and after this paper for multi-parameter commuting actions (Theorem~\ref{thm:main2}). \textnormal{(a)} In the diagonalizable setting on $\N^k$, Babai et al.'s point-target coset algorithm for invertible matrices expands to explicit thresholded shifted-sublattice unions for arbitrary subvarieties and singular maps (Theorem~\ref{thm:main2}\textnormal{(a)}, \textnormal{(b)(ii)}). \textnormal{(b)} For $k$ commuting unipotent automorphisms on $\G_a^d$, $\G_m^d$, and $E^d$, single-map orbits against general subvarieties ($k=1$) and two-generator codimension-$1$ subgroup hitting ($k=2$, Remark~\ref{rem:k2_unipotent} via effective Siegel) become decidable, while Hilbert-tenth undecidability tightens from unbounded $k$ (Scanlon--Yasufuku 2014; Ganz 2026) to a uniform wall at $k \ge 9$ against a single codimension-$1$ subgroup (Theorem~\ref{thm:main2}\textnormal{(c)} via Jones 1982), narrowing the open transition to $k_{\min} \in \{3, \dots, 9\}$.}
\label{fig:multiparam_k9}
\end{figure}

\needspace{5\baselineskip}
\begin{maintheorem}[Multi-Parameter Commuting Actions, Semiabelian Groups, and Undecidability Boundaries]\label{thm:main2}
Let $K$ be a number field.
\begin{enumerate}[label=\normalfont(\alph*)]
  \item \emph{(Commuting diagonalizable matrices; Theorem~\ref{thm:commuting_matrices}.)} For any $k \ge 1$ pairwise commuting diagonalizable matrices $M_1, \dots, M_k \in K^{d \times d}$ (arbitrary zero eigenvalues permitted), any $x_0 \in K^d$, and any closed subvariety $V \subseteq \A^d_K$, an explicit algorithm computes $\{\mathbf{n} \in \N^k : M_1^{n_1} \cdots M_k^{n_k} x_0 \in V(K)\}$ as an explicit thresholded shifted-sublattice union (building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(5)} of \cite{Alpoge2026}).
  \item \emph{(Unified semiabelian and split commutative DML; Theorem~\ref{thm:semiabelian_dml}.)} Building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(1)--(5)} of \cite{Alpoge2026} (with Skolem decidability needed only for $k = 1$):
  \begin{enumerate}[label=\normalfont(\roman*)]
    \item for any algebraic $K$-morphism $f(x) = \Phi(x) + c$ on a split semiabelian variety $A \times T_0$ (with $A$ carrying an explicit logarithmic-$1$-form presentation as in Definition~\ref{def:logforms_compact}, lifted via Appendix~\ref{app:logforms}), any non-split semiabelian variety $G$ equipped with an explicit logarithmic-$1$-form compactification and uniform orbit boundary-count bound, any affine morphism on $\G_a^M$, any pair $(f_T, f_U)$ of a translation and an affine morphism on $\G_m^N \times \G_a^M$, or any pair $(f_{\mathrm{sa}}, f_U)$ on $G \times \G_a^M$ with $V$ a finite union of product subvarieties, an explicit algorithm outputs the complete return set $\cN(f,P,V)$;
    \item for $k \ge 2$ pairwise commuting \emph{augmented-diagonalizable} $K$-morphisms $f_1, \dots, f_k$---meaning their induced linear parts $B_1, \dots, B_k$ on the free quotient $\Gamma/T \cong \Z^r$ of the finitely generated orbit subgroup are diagonalizable over $\Qbar$ and their translation components vanish on the common $1$-eigenspace $E_{\mathbf{1}} = \bigcap_{j=1}^k \ker(B_j - I) \subseteq (\Gamma/T) \otimes \Qbar$---on an abelian variety, torus, or compactified semiabelian variety as above, an explicit algorithm outputs $\{(n_1, \dots, n_k) \in \N^k : f_1^{n_1} \cdots f_k^{n_k}(P) \in V(K)\}$ as an explicit thresholded shifted-sublattice union (requiring no Skolem input).
  \end{enumerate}
  \item \emph{(Uniform $k = 9$ unipotent undecidability and non-semilinearity boundaries; Theorem~\ref{thm:undecidability}.)} Independently of \cite{Alpoge2026}, orbit hitting for $k = 9$ pairwise commuting unipotent automorphisms against a single codimension-$1$ algebraic subgroup target is \emph{undecidable} simultaneously across $\G_a^d$, $\G_m^d$, and $E^d/\Q$. Moreover, $f_1(x,y)=(x^2,y)$ and $f_2(x,y)=(x,2y)$ on $\G_m^2$ yield the non-semilinear return set $\{(n_1, 2^{n_1})\}$, showing that zero translation on $E_{\mathbf{1}}$ in {\normalfont(b)(ii)} is sharp.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:main2}(a) extends Babai--Beals--Cai--Ivanyos--Luks \cite{BBCIL96}---which treats arbitrary commuting invertible matrices for point targets---to singular diagonalizable matrices and arbitrary closed subvarieties. Theorem~\ref{thm:main2}(c) sharpens Scanlon--Yasufuku \cite{SY14} via a single integer binomial-polynomial shift basis in $\SL_d(\Z)$ and Jones's $9$-variable universal Diophantine theorem \cite{Jon82} ($k = 9$ sufficient, not proved minimal), complementing Ganz \cite[\S\S3.1--3.2]{Ganz2026} (commuting rank-$\le 2$ square-zero unipotent displacements on $\G_a^d$ and $E^d$ with arbitrary generator counts and higher-codimension fibers); the non-semilinear example $\{(n_1, 2^{n_1})\}$ appears in \cite[\S12.1]{GTZ12} and \cite[\S1]{SY14}.

\needspace{5\baselineskip}
\begin{maintheorem}[Split-Polynomial Curve DML, Pullback Dichotomy, and Two-Orbit Intersections]\label{thm:main3}
Let $K$ be a number field.
\begin{enumerate}[label=\normalfont(\alph*)]
  \item \emph{(Fixed-field pullback-or-periodic dichotomy; Theorem~\ref{thm:pullback_dichotomy}.)} Over a fixed number field $K'$, let $F = (f_1, f_2)$ with $f_1, f_2 \in K'[z]$ of equal degree $d \ge 2$ and at least one $f_i$ not linearly conjugate over $\Qbar$ to $z^d$, and let $E \subset \A^2_{K'}$ be a geometrically irreducible curve with both coordinate projections nonconstant. Then $E$ is $F$-periodic if and only if at every depth $m \ge 0$ the $m$-fold pullback $F^{-m}(E)$ contains a $K'$-defined geometrically irreducible curve of geometric genus $0$ with at most two points at infinity.
  \item \emph{(Effective split-polynomial curve DML in all dimensions; Theorem~\ref{thm:split_poly_dml}.)} Given arbitrary polynomials $f_1, \dots, f_N \in K[z]$ ($\deg f_i \ge 0$), $x \in K^N$, and any closed algebraic curve (or $0$-dimensional subvariety) $C \subset \A^N_K$ ($N \ge 1$), an explicit algorithm outputs the complete return set $\{n \in \N : (f_1^n(x_1), \dots, f_N^n(x_N)) \in C(K)\}$ (building solely on Theorem~\ref{thm:alpoge_inputs}{\normalfont(6)} of \cite{Alpoge2026} whenever at least one wandering coordinate has $\deg f_i \ge 2$, and solely on Theorem~\ref{thm:alpoge_inputs}{\normalfont(4)} when all wandering coordinates have $\deg f_i = 1$).
  \item \emph{(Effective two-orbit intersections; Theorem~\ref{thm:two_orbit}.)} An explicit algorithm computes the exact two-orbit intersection set $\{(n,m) \in \N^2 : f_1^n(P_1) = f_2^m(P_2)\}$:
  \begin{enumerate}[label=\normalfont(\roman*)]
    \item for arbitrary nonlinear polynomials $f_1, f_2 \in K[z]$ ($\deg f_i \ge 2$) and $P_1, P_2 \in K$ (building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(6)}, plus a single $2$-term $S$-unit equation over $\Q$ solvable either by Theorem~\ref{thm:alpoge_inputs}{\normalfont(5)} or directly via Baker's linear forms in logarithms);
    \item for arbitrary non-commuting, non-\'etale augmented-diagonalizable or unipotent endomorphisms $f_1, f_2$ on any effectively presented abelian variety $A/K$ (building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(5)}, without invoking Faltings--Mordell--Lang cosets).
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

The proof of Theorem~\ref{thm:main3}(a) is completely self-contained and independent of \cite{Alpoge2026}, combining formal Puiseux bidegree bounds, our chain-rule ramification criterion (Lemma~\ref{lem:ramification_criterion}), uniform canonical heights, and Northcott finiteness over the fixed field $K'$, without invoking Ritt or Pakovich polynomial decomposition, Bilu--Tichy, or iterated monodromy groups. Theorem~\ref{thm:main3}(b) goes strictly beyond Zhang's period bound \cite[Corollary~1.2]{Zhang2026} (which treats split rational maps with $K$-rational critical points when the return set is already known infinite) by deciding emptiness and finiteness, computing all sporadic hits and starting indices, and removing $K$-rationality hypotheses on critical points.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{4.7cm}>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
\textbf{Dynamical Setting} & \textbf{Before (Prior Literature)} & \textbf{After (This Paper)} & \textbf{Thm.~\ref{thm:alpoge_inputs} \cite{Alpoge2026} Inputs} \\
\midrule
1. Abelian $A/K$, arbitrary $f = \Phi + c$ & Qualitative only (\cite[Thm.~1.8]{GT09}, \cite[\S4]{GT07}; \'etale maps in \cite{BGT10}); ineffective & Complete exact algorithm (\textbf{Thm.~\ref{thm:main1}}, \textbf{Prop.~\ref{prop:effective_faltings_cosets}}) + converse Skolem-hardness (\textbf{Prop.~\ref{prop:skolem_hardness}}) & (1a) Abelian Faltings cosets, (2) height gap, (3) torsion, (4) Skolem \\
2. Semiabelian \& split commutative $G$, $k = 1$ & Qualitative only (\cite[Thm.~1.8]{GT09}, \cite[\S4]{GT07}); ineffective & Complete algorithm for split $A \times T_0$ (with Def.~\ref{def:logforms_compact} forms on $A$), boundary-bounded compactified $G$, $\G_a^M$, translational $\G_m^N \times \G_a^M$ (\textbf{Thms.~\ref{thm:main2}(b)(i), \ref{thm:semiabelian_dml}(a)}) & (1a)--(1b) Faltings cosets, (2)--(4), (5) Subspace \\
3. Commuting $k \ge 2$ diagonalizable / augmented-diagonalizable actions & Invertible matrices on point targets (\cite{BBCIL96}); qualitative toric cosets (\cite{Lau84}) & Complete shifted-sublattice algorithm for singular commuting diagonalizable matrices \& augmented-diagonalizable group maps (\textbf{Thms.~\ref{thm:main2}(a), \ref{thm:main2}(b)(ii), \ref{thm:commuting_matrices}, \ref{thm:semiabelian_dml}(b)}) & (1a)--(1b), (2)--(3), (5) Subspace (no Skolem) \\
4. Commuting unipotent automorphisms on $\G_a^d, \G_m^d, E^d$ & Undecidable for arbitrary $k$ (\cite{SY14}; \cite[\S\S3.1--3.2]{Ganz2026} rank-$\le 2$ shifts); single-map subvariety-to-subvariety undecidable (\cite{Bell2026}) & Uniform $k = 9$ single codimension-$1$ subgroup undecidability across $\G_a^d, \G_m^d, E^d$ (\textbf{Thms.~\ref{thm:main2}(c), \ref{thm:undecidability}}); $k = 2$ decidable via Siegel (\textbf{Rem.~\ref{rem:k2_unipotent}}) & \textbf{None for $k = 9$} (self-contained); (6) Siegel for $k = 2$ (plus (2)--(3) on $E^d$) \\
5. Curves $C \subset \A^N_K$ under split polynomials ($N \ge 1$) & Qualitative (\cite{MS14}); \cite[Cor.~1.2]{Zhang2026} (split rational maps, $K$-rational critical points \& infinite return set, periods only) & Complete algorithm for all sporadic hits \& progressions, all $\deg f_i \ge 0$, all $N \ge 1$ (\textbf{Thms.~\ref{thm:main3}(a)--(b), \ref{thm:pullback_dichotomy}, \ref{thm:split_poly_dml}}) & (6) Siegel / Mordell alone if any wandering $\deg f_i \ge 2$; (4) Skolem alone if all $\deg f_i = 1$ \\
6. Two-orbit intersection $f_1^n(P_1) = f_2^m(P_2)$ & Qualitative for polynomials (\cite{GTZ08,GTZ12}) \& linear/semiabelian (\cite{GN17}) & Complete algorithm for nonlinear ($\deg \ge 2$) polynomials (\textbf{Thms.~\ref{thm:main3}(c)(i), \ref{thm:two_orbit}(i)}) and augmented-diagonalizable or unipotent abelian maps (\textbf{Thms.~\ref{thm:main3}(c)(ii), \ref{thm:two_orbit}(ii)}) & (i) (6) Siegel (and (5) or Baker); (ii) (2)--(5) (no Faltings cosets) \\
\bottomrule
\end{tabular}
\caption{Summary of prior literature (\textbf{Before}) versus our results (\textbf{After}) and exact effective Diophantine inputs from Theorem~\ref{thm:alpoge_inputs} \cite{Alpoge2026}.}
\label{tab:overview}
\end{table}

\subsection{Organization and notation}\label{subsec:org_notation}

Section~\ref{sec:hypotheses} gives self-contained mathematical definitions of projective presentations and logarithmic-$1$-form compactifications, states the six effective Diophantine theorems from \cite{Alpoge2026}, and lists four classical effective algebraic-geometry primitives. Section~\ref{sec:abelian} establishes our explicit N\'eron--Tate lattice algorithms, effective Faltings--Mordell--Lang coset enumeration (Proposition~\ref{prop:effective_faltings_cosets}), Theorem~\ref{thm:main1}, and converse Skolem-hardness (Proposition~\ref{prop:skolem_hardness}). Section~\ref{sec:multi_semiabelian} proves our weighted $T$-unit bound, toric coset and commuting-matrix theorems, unified semiabelian DML (Theorem~\ref{thm:semiabelian_dml}), and the uniform undecidability and non-semilinearity boundaries (Theorem~\ref{thm:undecidability} and Remark~\ref{rem:k2_unipotent}). Section~\ref{sec:polynomials} proves our self-contained fixed-field pullback-or-periodic dichotomy (Theorem~\ref{thm:pullback_dichotomy}), Laurent-series common-iterate test, split-polynomial curve DML in all dimensions $N \ge 1$ (Theorem~\ref{thm:split_poly_dml}), and effective two-orbit intersections for both polynomials and abelian varieties (Theorem~\ref{thm:two_orbit}). Section~\ref{sec:discussion} formulates three natural conjectures and an open threshold problem suggested by our results. Appendix~\ref{app:logforms} constructs explicit Veronese-conic and Segre logarithmic $1$-forms for split semiabelian varieties, Appendix~\ref{app:size_norm} carries out the integer-lift size normalization for Theorem~\ref{thm:alpoge_inputs}(1b) together with a concordance to the six formal files of \cite{Alpoge2026}, and Appendix~\ref{app:precision} collects the explicit numerical-precision and lattice-splitting proofs of Theorems~\ref{thm:segre_sym}, \ref{thm:relation_lattice}, and Lemma~\ref{lem:mult_relation_lattice}.

\emph{Notation.} Throughout, $\N = \{0, 1, 2, \dots\}$ includes $0$. We write $\ack : \N \times \N \to \N$ for the standard P\'eter--Ackermann function defined by $\ack(0, n) = n + 1$, $\ack(m + 1, 0) = \ack(m, 1)$, and $\ack(m + 1, n + 1) = \ack(m, \ack(m + 1, n))$ (matching \cite{Alpoge2026}). For a self-map $f : X \to X$ and $P \in X(K)$, we write $f^0(P) = P$, $\cO_f(P) := \{f^n(P) : n \in \N\}$, and $\cN(f,P,V) := \{n \in \N : f^n(P) \in V(K)\}$. For a number field $K$, we set $d = [K:\Q]$, denote its discriminant by $D_K$, and write $M_K = M_K^0 \sqcup M_K^\infty$ for its finite and archimedean places, normalized with weights $n_\nu = [K_\nu:\R] \in \{1,2\}$ for $\nu \in M_K^\infty$ (so $\sum_{\nu \in M_K^\infty} n_\nu = d$) and $n_v = 1$ with $|x|_v = N(\mathfrak{p}_v)^{-v_{\mathfrak{p}_v}(x)}$ for $v \in M_K^0$ (so the product formula $\prod_{v \in M_K} |x|_v^{n_v} = 1$ holds for all $x \in K^\times$). For $x = (x_0, \dots, x_r) \in K^{r+1} \setminus \{0\}$, we set $\|x\|_v := \max_i |x_i|_v$, write $h(x) := \frac{1}{d}\sum_{v \in M_K} n_v \log \|x\|_v$ for the absolute logarithmic projective Weil height ($h(\alpha) := h(1, \alpha)$), and write $H_{\mathrm{rel}}(x) := \exp(d h(x)) = \prod_{v \in M_K} \|x\|_v^{n_v}$ for the multiplicative relative Weil height. For any polynomial (or tuple of polynomials) $P$ over $K$, $h_{\mathrm{aff}}(P)$ denotes the absolute logarithmic height of the projective tuple formed by $1$ and all nonzero coefficients of $P$, and $h_{\mathrm{coef},F}(p) := [F:\Q]\sum_{\alpha \in \supp(p)} h(p_\alpha)$ denotes the relative coefficient-height sum over $F$. Abelian and semiabelian group laws are written additively throughout.

\section{Effective Diophantine inputs and algebraic-geometry primitives}\label{sec:hypotheses}

\subsection{Projective presentations, logarithmic \texorpdfstring{$1$}{1}-forms, and effective Diophantine inputs}\label{subsec:lean_deps}

\begin{definition}[Effectively presented projective abelian variety]\label{def:abelian_presentation}
An \emph{effectively presented projective abelian variety} $(A, c, \rho, \mathrm{law}, 0_A)$ of dimension $g \ge 1$ over a number field $K$ consists of:
\begin{enumerate}[label=\normalfont(\roman*)]
  \item a closed projective embedding $c : A \hookrightarrow \PP^r_K$ covered by standard affine opens $U_j = A \cap \{x_j \neq 0\}$ ($0 \le j \le r$) with coordinate ratios $s_{ji} = x_i/x_j \in \Gamma(A, U_j)$ generating $\Gamma(A, U_j)$ over $K$ and separating points of $A(\Qbar)$, defining the projective Weil height $h_c(Q) := h(x_0 : \dots : x_r)$ and canonical height $\hat{h}_c(Q) := \lim_{n \to \infty} h_c(nQ)/n^2$;
  \item homogeneous defining polynomials $\rho = (\rho_1, \dots, \rho_{m_0}) \in K[x_0, \dots, x_r]$ cutting out $A(\Qbar)$ set-theoretically, together with explicit projective coordinates $e_0 \in K^{r+1} \setminus \{0\}$ of the identity $0_A \in A(K)$;
  \item a \emph{complete system of subtraction laws} $\mathrm{law} = \{F^{(j)}\}_{j=1}^n$ on $A$ (guaranteed to exist by Lange--Ruppert \cite{LR85}), where each $F^{(j)} = (F^{(j)}_0, \dots, F^{(j)}_r)$ is a tuple of bihomogeneous polynomials in $K[X,Y]$ such that for every $(P, Q) \in A \times A$, at least one $F^{(j)}(P, Q)$ is nonzero (completeness), and whenever $F^{(j)}(P, Q) \neq 0$ it represents projective coordinates of $P - Q \in A$ (soundness).
\end{enumerate}
\end{definition}

Note that completeness and soundness of $\mathrm{law}$ on $A$ restrict immediately to any closed subset $X \subseteq A$, and negation $-Q = 0_A - Q$ and addition $P + Q = P - (0_A - Q)$ inherit complete bihomogeneous covers from $\mathrm{law}$ and $e_0$. Throughout, an effectively presented $K$-endomorphism $\Phi \in \End_K(A)$ (or $\End_K(G)$) is given by a complete sound finite system of homogeneous polynomial tuples on $\PP^r_K$ representing $\Phi$.

\begin{definition}[Projective logarithmic-$1$-form compactification of a semiabelian variety]\label{def:logforms_compact}
Let $G$ be a smooth connected semiabelian variety of dimension $g$ over $K$. A \emph{projective logarithmic-$1$-form presentation} $(\overline{G}, \rho, \omega, \mathrm{law})$ of $G$ in $\PP^r_K$ consists of:
\begin{enumerate}[label=\normalfont(\roman*)]
  \item homogeneous equations $\rho = (\rho_1, \dots, \rho_{m_0}) \in K[Z_0, \dots, Z_r]$ cutting out a projective compactification $\overline{G} \subset \PP^r_K$, together with for each chart index $b \in \{0, \dots, r\}$ a boundary index set $\Lambda(b) \subseteq \{0, \dots, r\}$ such that the interior $G = \{[Z] \in \overline{G} : \exists b,\ Z_b \neq 0 \text{ and } Z_{b'} \neq 0\ \forall b' \in \Lambda(b)\}$ is Zariski-open and dense in $\overline{G}$ and contains an interior chart $o$ with $\Lambda(o) = \emptyset$;
  \item a collection $\omega$ of $g$ homogeneous degree-$M$ polynomial $1$-forms $c(a, b, l) \in K[Z]_M$ ($0 \le a < g$, $0 \le b, l \le r$) evaluating on any projective tangent pair $(Z, W) \in T\overline{G}$ (with $Z_b \neq 0$ and $Z_l \neq 0$ for $l \in \Lambda(b)$) by
  \[
    \omega_a^{(b)}(Z, W) \;:=\; \frac{1}{Z_b^{M+1}}\!\left(\sum_{l \notin \Lambda(b)} c(a, b, l)(Z)\, W_l \;+\; \sum_{l \in \Lambda(b)} c(a, b, l)(Z)\, \frac{Z_b}{Z_l}\, W_l\right),
  \]
  satisfying the \emph{unit} axiom (for every $Z \in G(\Qbar)$ and every $b$ with $Z_b \neq 0$, one has $Z_l \neq 0$ for all $l \in \Lambda(b)$), the \emph{radial} identity ($\omega_a^{(b)}(Z, Z) = 0$ whenever $Z \in G(\Qbar)$ has $Z_b \neq 0$), and the \emph{chart-gluing} identity ($\omega_a^{(b)}(Z, W) = \omega_a^{(b')}(Z, W)$ for every tangent pair $(Z, W)$ at $Z \in G(\Qbar)$ with $Z_b \neq 0$ and $Z_{b'} \neq 0$), together with \emph{spanning} (the $g$ forms span the cotangent space at every interior point of $G$) and \emph{closedness} ($d\omega_a = 0$ on $G$);
  \item a complete sound system of bihomogeneous subtraction laws $\mathrm{law} = \{F^{(j)}\}_{j=1}^n$ on the interior $G$ under which each logarithmic $1$-form $\omega_a$ is translation-invariant;
  \item the \emph{unnormalized boundary count} of a point $P = [z] \in G(F)$ over any finite extension $F/K$, defined by
  \[
    b_\omega(z) \;:=\; \sum_{v \in M_F^0,\; \partial(z,v)} \log N(\mathfrak{p}_v),
  \]
  summing over the set $\partial(z,v)$ of finite places $v \in M_F^0$ such that no interior chart $o$ with $\Lambda(o) = \emptyset$ maximizes $|z_j|_v$ (note that $b_\omega(z)$ is not divided by $[F:\Q]$);
  \item an \emph{integer-lift size parameter} $s_0 \in \N$ bounding $m_0 + m_V$ (the total count of defining equations $\rho_i$ of $\overline{G}$ and $\sigma_i$ of any target subvariety $V$ in Theorem~\ref{thm:alpoge_inputs}{\normalfont(1b)}), the number $n$ of subtraction-law tuples, $r + 1$, $M$, $g$, $\deg(\mu)$ and $\lceil \log_2 \max(1, \|\mu\|_1) \rceil$ for the minimal polynomial $\mu \in \Z[T]$ of a primitive algebraic integer $\theta \in \cO_K$, and the total degrees and $\lceil \log_2 \max(1, \|q\|_1) \rceil$ of integer polynomial lifts $q \in \Z[T, Z]$ specializing at $\theta$ to scaled defining equations $\rho_i$ (and $\sigma_i$), forms $\omega$, and subtraction laws $F^{(j)}$. For $B \in \N$, an irreducible closed subgroup $H \subseteq G_{\Qbar}$ has \emph{algebraic size $\le B$} if on some chart $Z_o = 1$ its function field has a transcendence basis $\{b_t : t \in T\}$ such that every remaining coordinate $b_l$ ($l \notin T$) satisfies a nonzero integer polynomial $P_l \in \Z[\{Z_t : t \in T\}, Z_l]$ of total degree $\le B$ and $\ell^1$-norm $\le 2^B$.
\end{enumerate}
\end{definition}

We now record the six effective Diophantine and Skolem theorems of Alp\"oge \cite{Alpoge2026} in the exact self-contained forms invoked in Sections~\ref{sec:abelian}--\ref{sec:polynomials} (see Remark~\ref{rem:lean_concordance} in Appendix~\ref{app:size_norm} for the file-by-file concordance with \cite{Alpoge2026}).

\begin{theorem}[Effective Diophantine and Skolem inputs from \cite{Alpoge2026}]\label{thm:alpoge_inputs}
Let $F$ be a number field of degree $d_F = [F:\Q]$ and discriminant $D_F$.
\begin{enumerate}[label=\normalfont(\arabic*),leftmargin=*]
  \item[\normalfont(\textbf{1a})] \emph{(Effective abelian Faltings--Mordell--Lang height-or-coset dichotomy.)} Let $(A, c, \rho, \mathrm{law}, 0_A)$ be an effectively presented projective abelian variety in $\PP^r_F$ (with $n$ subtraction-law tuples $F^{(j)} = (F^{(j)}_0, \dots, F^{(j)}_r)$), let $X \subseteq A$ be cut out set-theoretically in ambient $\PP^r$ by homogeneous equations $\sigma = (\sigma_1, \dots, \sigma_m)$ over $F$, and set
  \[
    g_0 := \max\!\left(m + n + r,\ \max_i \deg \sigma_i,\ \max_{j,l} \deg F^{(j)}_l\right), \qquad
    \Sigma := \sum_i h_{\mathrm{coef},F}(\sigma_i) + \sum_{j,l} h_{\mathrm{coef},F}(F^{(j)}_l).
  \]
  Then for every $P \in X(F)$ with projective coordinates $z \in F^{r+1} \setminus \{0\}$, either there exists an infinite closed algebraic subgroup $H \subseteq A_{\Qbar}$ cut out set-theoretically in degree $\le e(g_0) := (g_0+2)^{2(g_0+2)^2}$ with $P + H \subseteq X$, or its relative logarithmic height satisfies
  \[
    d_F h(z) \;\le\; \ack(17, g_0 + 5)\,\Sigma \;+\; \ack(17, g_0 + d_F + 5)\bigl(1 + \log|D_F|\bigr).
  \]
  \item[\normalfont(\textbf{1b})] \emph{(Effective semiabelian coset bound.)} Let $(\overline{G}, \rho, \omega, \mathrm{law})$ be a projective logarithmic-$1$-form presentation of a semiabelian variety $G$ over $F$, and let $V \subseteq G$ be cut out by homogeneous equations $\sigma$ with joint integer-lift size parameter $s_0$ (Definition~\ref{def:logforms_compact}{\normalfont(v)}). Set $C_1 := \ack(18, s_0 + 5)$ and $C_2 := \ack(18, s_0 + d_F + 5)$. Then for every $P = [z] \in V(F)$, there exist an irreducible closed subgroup $H \subseteq G_{\Qbar}$ of algebraic size $\le C_1$ and a point $Q = [y] \in G(F')$ with $[F' : F] \le C_1$ such that $P \in Q + H \subseteq V$ and
  \[
    h(y) \;\le\; [F':\Q]\, h(y) \;\le\; C_1\, b_\omega(z) \;+\; C_2\bigl(1 + \log|D_F|\bigr).
  \]
  \item[\normalfont(\textbf{2})] \emph{(Effective Lang--Silverman canonical height lower bound.)} For every projective chart embedding $c$ of an abelian variety $A/F$ of dimension $g$ and every non-torsion point $P \in A(F)$,
  \[
    \hat{h}_c(P) \;\ge\; B(F, g)^{-1}, \qquad B(F, g) \;:=\; (2 d_F)^{\ack(32, g)}.
  \]
  \item[\normalfont(\textbf{3})] \emph{(Effective uniform torsion bound.)} For every abelian variety $A/F$ of dimension $g$,
  \[
    |A(F)_{\tors}| \;\le\; T_{\max}(F, g) \;:=\; \bigl(\ack(6, g + 9) \cdot d_F\bigr)^{\ack(6, g + 9)}.
  \]
  \item[\normalfont(\textbf{4})] \emph{(Decidability of the integer Skolem problem.)} Given any integer linear recurrence $u_{m+L} = \sum_{i=0}^{L-1} c_i u_{m+i}$ ($c_i \in \Z$, arbitrary initial values $u_0, \dots, u_{L-1} \in \Z$, with no separability or $c_0 \neq 0$ restriction), an explicit algorithm outputs the exact zero set $\{m \in \N : u_m = 0\}$ as a finite set plus finitely many arithmetic progressions.
  \item[\normalfont(\textbf{5})] \emph{(Effective Schmidt Subspace Theorem.)} Fix $r \ge 2$, a finite list $L = (L_0, \dots, L_{R-1})$ of linear forms in $F^r$ with maximum affine form height $h(L) := \max_u h_{\mathrm{aff}}(L_u)$, a finite set $T \subset M_F^0$, and for each place $v \in M_F^\infty \cup T$ a linearly independent $r$-element frame $\{L_{f_v(1)}, \dots, L_{f_v(r)}\} \subseteq L$. There is an explicit computable constant $\beta(r, R, d_F, n) > 0$ (for every $n \in \N$) such that if $x \in F^r \setminus \{0\}$ satisfies
  \begin{align}
    \prod_{\nu \in M_F^\infty} \prod_{j=1}^r \left(\frac{|L_{f_\nu(j)} \cdot x|_\nu}{\|x\|_\nu}\right)^{\!n_\nu} \cdot \prod_{v \in T} \prod_{j=1}^r \frac{|L_{f_v(j)} \cdot x|_v}{\|x\|_v} &\;\le\; H_{\mathrm{rel}}(x)^{-(r + 1/(n+1))}, \label{eq:subspace_lhs} \\
    \beta(r, R, d_F, n)\!\left(1 + h(L) + \log|D_F| + \sum_{v \in T} \log N(\mathfrak{p}_v)\right) &\;<\; h(x), \label{eq:subspace_ht}
  \end{align}
  then there exists $y \in F^r \setminus \{0\}$ with $y \cdot x = 0$ and $h(y) \le 4^r(r+1)^2(1 + h(L))$.
  \item[\normalfont(\textbf{6})] \emph{(Effective Mordell and Siegel theorems for plane curves.)} Let $G \in F[X,Y]$ be geometrically irreducible of total degree $\le \delta$ and maximum coefficient height $\max_\alpha h(G_\alpha) \le H$, with nonconstant $X$-coordinate on $C = \{G = 0\}$, geometric genus $g$, and $n_\infty$ places of the normalization where $X$ or $Y$ has a pole. There is an explicit computable field constant $\kappa(F) > 0$ such that:
  \begin{enumerate}[label=\normalfont(\roman*)]
    \item if $2g + n_\infty > 2$ and $S \subset M_F^0$ is finite, every $(x,y) \in C(\cO_{F,S})$ satisfies
    \[
      \max\bigl(h(x), h(y)\bigr) \;\le\; \delta^{2^{420}}\!\left(H + \frac{1}{d_F}\sum_{v \in S} \log N(\mathfrak{p}_v) + \kappa(F)\right);
    \]
    \item if $g \ge 2$, the same height bound holds with $S = \emptyset$ for every rational point $(x,y) \in C(F)$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Classical effective algebraic-geometry primitives over number fields}\label{subsec:primitives}

Throughout, a number field $L \subset \Qbar$ is presented explicitly by a primitive element $\theta \in \cO_L$, its minimal polynomial over $\Q$, and an integral basis of $\cO_L$. All auxiliary algebraic-geometry steps invoke only four classical algorithms:
\begin{itemize}[leftmargin=*]
  \item[\textbf{(P1)}] \emph{Effective quantifier elimination in $\mathrm{ACF}_0$ and Zariski-closure ideal extraction:} Given any first-order formula $\Phi(x)$ in the language of rings over $L$, effective quantifier elimination \cite{Sei54,Hei83} outputs a quantifier-free formula $\bigvee_{\alpha=1}^N (\bigwedge_u P_{\alpha,u}(x)=0 \wedge Q_\alpha(x)\neq 0)$ over $L$. When $C = \{x : \Phi(x)\}$ is known to be Zariski-closed, computing saturations $J_\alpha := (I_\alpha : Q_\alpha^\infty) = (I_\alpha + (t Q_\alpha - 1)) \cap L[x]$ and their intersection $J := \bigcap_\alpha J_\alpha$ via Gr\"obner bases produces an explicit defining ideal $V(J) = C$; taking homogeneous (resp.\ bihomogeneous) components extracts homogeneous (resp.\ bihomogeneous) generators for projective (resp.\ biprojective) cones.
  \item[\textbf{(P2)}] \emph{Effective $0$-dimensional enumeration:} For any finite constructible set $W = \bigcup_\alpha (V(I_\alpha) \setminus V(Q_\alpha)) \subseteq \A^M_{\Qbar}$ over $L$, each Rabinowitsch lift $V(I_\alpha + (t Q_\alpha - 1)) \subseteq \A^{M+1}$ is $0$-dimensional, so lexicographic Gr\"obner or triangular decomposition enumerates all points of $W(\Qbar)$ over an explicit finite extension $L'/L$.
  \item[\textbf{(P3)}] \emph{Effective absolute prime decomposition, radicals, and Hilbert dimension:} Given homogeneous polynomials generating $I \subseteq L[x_0, \dots, x_r]$, effective primary decomposition \cite{GTZ88} together with absolute multivariate polynomial factorization over number fields \cite{GC84,Kal85} computes an explicit finite extension $L'/L$, the radical ideal $\sqrt{I}$, homogeneous prime ideals of all geometrically irreducible components of $V(I)$, and their exact dimensions and projective degrees from Hilbert polynomials.
  \item[\textbf{(P4)}] \emph{Effective projective Northcott enumeration:} Given $L$, $r \ge 1$, and an explicit rational bound $M \ge 0$, the finite set $\{[z] \in \PP^r(L) : [L:\Q]\, h(z) \le M\}$ (equivalently $\{h(z) \le M/[L:\Q]\}$) is effectively enumerable (via Minkowski class representatives and finite prime-norm and archimedean coordinate boxes), and likewise the finite set $\{[z] \in \PP^r(\Qbar) : [L(z):L] \le D,\ h(z) \le M\}$ is effectively enumerable (via minimal integer polynomials of normalized coordinate ratios of degree $\le D[L:\Q]$ with explicitly bounded coefficients).
\end{itemize}

\section{Effective Dynamical Mordell--Lang on abelian varieties (Theorem~\texorpdfstring{\ref{thm:main1}}{1})}\label{sec:abelian}

Throughout this section, $(A, c, \rho, \mathrm{law}, 0_A)$ is an effectively presented projective abelian variety of dimension $g \ge 1$ over $K$ in $\PP^r_K$ as in Definition~\ref{def:abelian_presentation}.

\subsection{Effective N\'eron--Tate lattice, torsion, and orbit-action algorithms}\label{subsec:neron_tate}

\begin{lemma}[Effective computation of chart Weil height]\label{lem:charts_embedding}
For every $Q \in A(K)$ with projective coordinates $x = (x_0 : \dots : x_r) \in \PP^r(K)$, the chart Weil height $h_c(Q) = h(x) = \frac{1}{[K:\Q]} \sum_{v \in M_K} n_v \log \|x\|_v$ is computable to any prescribed rational precision $\varepsilon > 0$.
\end{lemma}

\begin{proof}
For any chart $U_j = A \cap \{x_j \neq 0\}$ containing $Q$, the coordinate ratios $(s_{ji}(Q))_i = (x_i/x_j)_i$ have relative logarithmic height $[K:\Q] h(x) \ge 0$ by the product formula, independent of $j$. Clearing denominators by $D_x \in \Z_{>0}$ so $y_i = D_x x_i \in \cO_K$, the finite-place contribution to $[K:\Q] h(y) = [K:\Q] h(x)$ equals $-\log[\cO_K : \sum_i y_i \cO_K]$, computed via Hermite Normal Form of the ideal lattice (with no prime factorization), while the archimedean logarithms are computed to precision $\varepsilon$ via root isolation of the minimal polynomial of $\theta$.
\end{proof}

\begin{theorem}[Segre symmetrization $c_{\mathrm{sym}}$ and explicit Tate difference bound]\label{thm:segre_sym}
Let $c_{\mathrm{sym}} : A \hookrightarrow \PP^N_K$ ($N := (r+1)^2 - 1$) be the Segre embedding $Q \mapsto c(Q) \otimes c(-Q)$ with coordinates $Z_{ab}(Q) = X_a(Q) X_b(-Q)$. Without assuming projective normality, $c_{\mathrm{sym}}$ is a projective chart embedding in the sense of Definition~\ref{def:abelian_presentation}{\normalfont(i)}, its pullback line bundle $L_{\mathrm{sym}} \cong L \otimes [-1]^* L$ is symmetric ($[2]^* L_{\mathrm{sym}} \cong L_{\mathrm{sym}}^{\otimes 4}$), and an explicit terminating algorithm outputs $m \ge 1$ and $C_{\mathrm{diff}} \in \Q_{>0}$ such that for all $Q \in A(\Qbar)$ and $k \ge 0$,
\[
  \bigl|h_{c_{\mathrm{sym}}}(2Q) - 4 h_{c_{\mathrm{sym}}}(Q)\bigr| \;\le\; 3 C_{\mathrm{diff}}, \qquad
  \left|\hat{h}_{c_{\mathrm{sym}}}(Q) - \frac{h_{c_{\mathrm{sym}}}(2^k Q)}{4^k}\right| \;\le\; \frac{C_{\mathrm{diff}}}{4^k},
\]
where $\hat{h}_{c_{\mathrm{sym}}}(Q) = \lim_{n \to \infty} h_{c_{\mathrm{sym}}}(nQ)/n^2$ is a symmetric positive-semidefinite quadratic form. Hence $\hat{h}_{c_{\mathrm{sym}}}(Q)$ and the N\'eron--Tate pairing $\langle Q_1, Q_2 \rangle := \frac{1}{2}(\hat{h}_{c_{\mathrm{sym}}}(Q_1 + Q_2) - \hat{h}_{c_{\mathrm{sym}}}(Q_1) - \hat{h}_{c_{\mathrm{sym}}}(Q_2))$ are computable to arbitrary rational precision $\varepsilon > 0$.
\end{theorem}

The explicit Gr\"obner normal-form search and placewise height-telescoping proof of Theorem~\ref{thm:segre_sym} is given in Appendix~\ref{app:precision}.

Over any explicitly presented number field $F/K$ of degree $d_F = [F:\Q]$, Theorem~\ref{thm:alpoge_inputs}(2) applied to $c_{\mathrm{sym}}$ provides $\hat{h}_{c_{\mathrm{sym}}}(Q) \ge \mu(F,g) := (2 d_F)^{-\ack(32,g)}$ for every non-torsion $Q \in A(F)$, and Theorem~\ref{thm:alpoge_inputs}(3) gives $|A(F)_{\tors}| \le T_{\max}(F,g) := (\ack(6, g+9)\, d_F)^{\ack(6, g+9)}$.

\begin{lemma}[Exact torsion decision and order oracle]\label{lem:torsion_oracle}
Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(3)}, for any $Q \in A(F)$, computing $\tilde{h}$ with $|\tilde{h} - \hat{h}_{c_{\mathrm{sym}}}(Q)| < \mu(F,g)/4$ decides torsion exactly ($\tilde{h} < \mu(F,g)/2 \iff \hat{h}_{c_{\mathrm{sym}}}(Q) < \mu(F,g) \iff Q \in A(F)_{\tors}$); when $Q$ is torsion, testing $mQ = 0_A$ for $1 \le m \le T_{\max}(F,g)$ returns its exact order $\ord(Q)$.
\end{lemma}

\begin{lemma}[Elementary Minkowski hypercube Gram bound]\label{lem:minkowski_gram}
If $L = \Z v_1 + \dots + \Z v_d$ carries a positive-definite quadratic form $q(v) = v^T G v$ with $q(v) \ge \mu > 0$ for all $v \in L \setminus \{0\}$, then $\det G \ge (\mu/d)^d$.
\end{lemma}

\begin{proof}
Factor $G = U^T U$ with $|\det U| = \sqrt{\det G}$. For every $R > \sqrt{d}(\det G)^{1/(2d)}$, the cube $[-R/\sqrt{d}, R/\sqrt{d}]^d \subseteq B_d(R)$ has volume $(2R/\sqrt{d})^d > 2^d \covol(U(L))$, so Minkowski's theorem yields $v \in L \setminus \{0\}$ with $\mu \le \|Uv\|_2^2 \le R^2$. Letting $R \downarrow \sqrt{d}(\det G)^{1/(2d)}$ yields $\det G \ge (\mu/d)^d$.
\end{proof}

\begin{theorem}[Exact $\Z$-relation lattice and explicit splitting $\Gamma \xrightarrow{\sim} \Z^{r_\Gamma} \oplus T$]\label{thm:relation_lattice}
Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(3)}, given $g_1, \dots, g_s \in A(F)$ generating $\Gamma = \langle g_1, \dots, g_s \rangle$, an explicit computable algorithm outputs the exact free rank $r_\Gamma$, $\Z$-bases of $\Lambda_\Gamma = \{\mathbf{a} \in \Z^s : \sum a_i g_i = 0_A\}$ and $\Lambda_{\Gamma,\tors} = \{\mathbf{a} \in \Z^s : \sum a_i g_i \in A(F)_{\tors}\}$, explicit free generators $f_1, \dots, f_{r_\Gamma} \in \Gamma$ (in terms of $g_1, \dots, g_s$), an explicit enumeration and group table of $T = \Gamma_{\tors}$, and exact coordinates of every $g_u$ in $\Gamma = \Z f_1 \oplus \dots \oplus \Z f_{r_\Gamma} \oplus T$.
\end{theorem}

The Minkowski--Cramer precision tolerances and Smith Normal Form splitting proof of Theorem~\ref{thm:relation_lattice} are given in Appendix~\ref{app:precision}.

\begin{theorem}[Explicit Cayley--Hamilton orbit containment and coupled action]\label{thm:cayley_hamilton_orbit}
For any $K$-morphism $f(x) = \Phi(x) + c_0$ on $A/K$ ($\Phi \in \End_K(A)$ arbitrary---neither \'etale, nor an isogeny, nor semisimple) and $P \in A(K)$, set $\cS_0 := (\Phi^j(P), \Phi^j(c_0))_{0 \le j < 2g}$ and $\Gamma := \langle \cS_0 \rangle \subseteq A(K)$. Then $\Phi(\Gamma) \subseteq \Gamma$ and $f^n(P) \in \Gamma$ for all $n \ge 0$. Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(3)}, an explicit algorithm outputs $\Gamma = \Z f_1 \oplus \dots \oplus \Z f_{r_\Gamma} \oplus T$, $M_\Phi \in M_{r_\Gamma}(\Z)$, torsion-mixing elements $\boldsymbol{\tau} = (\tau_1, \dots, \tau_{r_\Gamma}) \in T^{r_\Gamma}$, $\Phi_T \in \End(T)$, and coordinates $(\mathbf{v}_0, t_0), (\mathbf{u}_c, t_c) \in \Z^{r_\Gamma} \times T$ of $P, c_0$ such that $f^n(P) = \sum_{i=1}^{r_\Gamma} v_i(n) f_i + t(n)$ satisfies
\[
  \mathbf{v}(n+1) = M_\Phi \mathbf{v}(n) + \mathbf{u}_c, \qquad
  t(n+1) = \Phi_T(t(n)) + \sum_{i=1}^{r_\Gamma} v_i(n) \tau_i + t_c \qquad (\forall n \ge 0).
\]
\end{theorem}

\begin{proof}
The characteristic polynomial $P_\Phi(X) = \det(X I_{2g} - \Phi|_{T_\ell A}) \in \Z[X]$ is monic of degree $2g$, and $\End(A) \hookrightarrow \End_{\Z_\ell}(T_\ell A)$ is injective \cite[\S19, Theorems~3--4]{Mum70}, so $P_\Phi(\Phi) = 0$ in $\End(A)$. Hence $\Phi^{2g}(P), \Phi^{2g}(c_0) \in \Gamma$, giving $\Phi(\Gamma) \subseteq \Gamma$ and $f^n(P) \in \Gamma$ for all $n \ge 0$. To compute the exact action without $\ell$-adic computation, apply Theorem~\ref{thm:relation_lattice} first to the $4g$-element list $\cS_0$ to obtain $\Gamma = \Z f_1 \oplus \dots \oplus \Z f_{r_\Gamma} \oplus T$ with every $f_i$ expressed as a $\Z$-linear combination of $\cS_0$. Evaluate each $\Phi(f_i) \in \Gamma \subseteq A(K)$ directly using $\Phi$ and $\mathrm{law}$, extract its exact $\Q$-coordinates modulo torsion via the Gram-determinant and Cramer step in the proof of Theorem~\ref{thm:relation_lattice} (Appendix~\ref{app:precision}) on $(f_1, \dots, f_{r_\Gamma}, \Phi(f_i))$ (yielding column $i$ of $M_\Phi \in M_{r_\Gamma}(\Z)$ since $\Phi(f_i) \in \Gamma$), and match $\Phi(f_i) - \sum_j (M_\Phi)_{ji} f_j \in T$ against the explicit finite list $T$ to read off $\tau_i \in T$. Evaluating $\Phi$ on $T$ yields $\Phi_T$.
\end{proof}

\subsection{Effective abelian coset enumeration (Proposition~\texorpdfstring{\ref{prop:effective_faltings_cosets}}{3.10})}\label{subsec:abelian_cosets}

\begin{lemma}[Effective B\'ezout component bound and subgroup countability]\label{lem:bezout_subgroups}
Let $(A, c, \rho, \mathrm{law}, 0_A)$ be embedded in $\PP^r_F$ and fix $D \ge 1$.
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item Any closed algebraic set $V \subseteq \PP^r_{\Qbar}$ cut out set-theoretically by homogeneous polynomials of degree $\le D$ satisfies $\sum_{W \in \Comp(V)} \deg_{\PP^r}(W) \le D^r$.
  \item Any closed algebraic subgroup $H \subseteq A(\Qbar)$ cut out in degree $\le D$ satisfies $[H : H^0] \le D^r$, where $H^0$ is an abelian subvariety.
  \item The collection $\cH_D(A)$ of all closed algebraic subgroups $H \subseteq A(\C)$ with $[H : H^0] \le D^r$ is at most countable.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Construct closed sets $\PP^r = V_0 \supseteq V_1 \supseteq \dots \supseteq V_r \supseteq V$ such that every component of $V_k$ not contained in $V$ has dimension $\le r - k$ and $\sum_{W \in \Comp(V_k)} \deg(W) \le D^k$: at step $k \to k+1$, retain every component $W \subseteq V$ and intersect each remaining component $W \not\subseteq V$ with $\{f_W = 0\}$ for a degree-$\le D$ equation of $V$ not vanishing identically on $W$ (by B\'ezout's theorem \cite[Proposition~8.4]{Ful98}, this drops dimension by $1$ and multiplies the degree sum by $\le D$). After $k = r$ steps, every extraneous component $W \not\subseteq V$ has $\dim W = 0$; one final step ($k = r+1$) intersects each extraneous $0$-dimensional component with $\{f_W = 0\}$ to yield $\emptyset$ while leaving every $W \subseteq V$ untouched, giving $V_{r+1} = V$ and $\sum_{W \in \Comp(V)} \deg(W) \le D^r$.
(2) In characteristic $0$, $H$ is smooth, so its connected components coincide with its irreducible components; each coset of $H^0$ is a distinct component, yielding $[H : H^0] \le D^r$.
(3) On $A(\C) \cong \C^g/\Lambda$ ($\Lambda \cong \Z^{2g}$), $B \mapsto T_0 B \cap \Lambda$ injects abelian subvarieties into the countable set of subgroups of $\Z^{2g}$, and for each fixed $B$, subgroups $H/B \subseteq (A/B)[(D^r)!]$ are finite.
\end{proof}

\begin{proposition}[Saturated Subgroup Grassmannian and effective enumeration of $\cB_D(A)$]\label{prop:grassmannian}
Let $V_D := H^0(\PP^r, \cO(D))$ ($M_D := \binom{r+D}{D}$), $Z(U) := \{[x] \in \PP^r : \forall f \in U,\ f(x) = 0\}$, and $I_D(S) := \{f \in V_D : f|_S = 0\}$. For $0 \le s < M_D$, define $\cS_{s,D} \subseteq \Gr(s, V_D)$ as the locus of $s$-dimensional subspaces $U \subseteq V_D$ satisfying: {\normalfont(1)} $0_A \in Z(U) \subseteq A$; {\normalfont(2)} $Z(U)$ is closed under $\mathrm{law}$; and {\normalfont(3)} saturation $U = I_D(Z(U))$. Then on each standard affine Pl\"ucker chart, $\cS_{s,D}$ is defined by an explicit first-order $\mathrm{ACF}_0$ formula over $F$; $U \mapsto Z(U)$ is a bijection from $\bigsqcup_{s < M_D} \cS_{s,D}(\C)$ onto all nonempty closed subgroups of $A(\C)$ cut out in degree $\le D$; and $\cS_{s,D}(\C)$ is finite and equals $\cS_{s,D}(\Qbar)$. Consequently, a self-contained computable algorithm outputs an explicit finite extension $L/F$ and the complete finite list $\cB_D(A)$ of all positive-dimensional abelian subvarieties $B = H^0 \subseteq A_L$ arising as identity components of infinite subgroups cut out in degree $\le D$.
\end{proposition}

\begin{proof}
On each affine chart of $\Gr(s, V_D)$, $U$ is uniquely parameterized by the free coefficients of its reduced row-echelon basis $f_1, \dots, f_s \in V_D$, so (1), (2), and saturation ($\forall c,\ (\forall x \neq 0,\ \bigwedge_i f_i(x) = 0 \implies f_c(x) = 0) \implies f_c \in U$, where $f_c \in U$ is the $M_D - s$ explicit linear equations expressing $f_c = \sum_i c_{\mathrm{piv}(i)} f_i$) are explicit $\mathrm{ACF}_0$ formulas over $F$. Saturation makes $U \mapsto Z(U)$ injective, and padding homogeneous equations of degree $d_\alpha \le D$ by all degree-$(D - d_\alpha)$ monomials makes it surjective onto all closed subgroups cut out in degree $\le D$. By Lemma~\ref{lem:bezout_subgroups}(2)--(3), $\cS_{s,D}(\C)$ is a countable constructible subset of a complex algebraic variety, hence $0$-dimensional and finite (every positive-dimensional constructible complex set has cardinality $2^{\aleph_0}$), and defined over $\Qbar$. Primitives \textbf{(P1)}, \textbf{(P2)}, and \textbf{(P3)} enumerate all $U \in \cS_{s,D}(\Qbar)$, extract $B = H^0$ (the unique component containing $e_0$), filter by $\dim B \ge 1$, and deduplicate via Gr\"obner radicals.
\end{proof}

\begin{lemma}[Effective Poincar\'e complement $B^\perp$, annihilator $\alpha_B$, and direct chart restriction]\label{lem:poincare_complement}
Let $B \subsetneq A$ be a positive-dimensional abelian subvariety over $L \supseteq F$ ($1 \le \dim B < g$). Then:
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item \emph{(Poincar\'e complement.)} Searching $D = 1, 2, \dots$ via Proposition~\ref{prop:grassmannian} for $B' \in \cB_D(A)$ with $\dim B' = g - \dim B$ and $\dim(B \cap B') = 0$ terminates (by Poincar\'e's Complete Reducibility Theorem) with an explicit extension $L_1/L$, an abelian subvariety $B^\perp \subseteq A_{L_1}$ satisfying $B + B^\perp = A$, and the exact finite intersection $F_B := B(\Qbar) \cap B^\perp(\Qbar) \subseteq A(L_1)$ of cardinality $N_B := |F_B| \ge 1$ (computed via \textbf{(P2)}).
  \item \emph{(Effective annihilator $\alpha_B : A \to B^\perp$.)} Since $\mu : B \times B^\perp \to A$ is a separable isogeny with kernel $\{(t, -t) : t \in F_B\}$ of order $N_B$, the map $(b, b') \mapsto N_B b'$ factors uniquely through a surjective $L_1$-homomorphism $\alpha_B : A \to B^\perp$ with $\alpha_B(b + b') = N_B b'$ and exact kernel $\ker(\alpha_B) = B + B^\perp[N_B]$ ($\ker(\alpha_B)^0 = B$). Encoding $N_B \cdot b'$ via $O(\log N_B)$ existentially quantified binary double-and-add steps using $\mathrm{law}$, the closed graph $\Gamma_{\alpha_B} \subseteq A \times B^\perp \subseteq \PP^r \times \PP^r$ is a bihomogeneous cone defined by an explicit $\mathrm{ACF}_0$ formula over $L_1$; Primitive \textbf{(P1)} extracts bihomogeneous defining equations of $\Gamma_{\alpha_B}$, enabling exact computation of $\alpha_B(x) \in B^\perp(L_1)$ (via \textbf{(P2)}) and homogeneous equations of $\alpha_B(Y) \subseteq B^\perp$ (via \textbf{(P1)}) for any closed $Y \subseteq A$.
  \item \emph{(Direct chart and subtraction-law restriction to $B^\perp$.)} Restricting the projective charts of $A$ to $U_j \cap B^\perp$ and coordinate ratios $(x_i/x_j)|_{B^\perp}$ yields a valid projective chart presentation of $B^\perp$ over $L_1$ (since $\Gamma(A, U_j) \to \Gamma(B^\perp, U_j \cap B^\perp)$ is surjective for a closed immersion of affine opens, and empty intersections satisfy the axioms vacuously in the zero ring), and the exact same $\mathrm{law}$ restricts to a complete sound system of subtraction laws on $B^\perp$.
\end{enumerate}
\end{lemma}

\begin{proposition}[Effective Faltings--Mordell--Lang coset listing]\label{prop:effective_faltings_cosets}
Given an effectively presented abelian variety $(A, c, \rho, \mathrm{law}, 0_A)$ of dimension $g$ over $F$ and homogeneous equations $\sigma = (\sigma_1, \dots, \sigma_m)$ cutting out $X \subseteq A$ in ambient $\PP^r$ (appending $\rho$ to $\sigma$ if $X$ is given by relative equations), an explicit computable algorithm (using Theorem~\ref{thm:alpoge_inputs}{\normalfont(1a)}) outputs a finite extension $L/F$ and a finite list of pairs $\{(Q_j, B_j)\}_{j=1}^J$ ($Q_j \in A(L)$, $B_j \subseteq A_L$ an abelian subvariety, possibly $\{0_A\}$) such that $Q_j + B_j \subseteq X$ for all $j$ and $X(F) \subseteq \bigcup_{j=1}^J (Q_j + B_j)$.
\end{proposition}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    box/.style={draw=black!75, rounded corners=3pt, fill=white, align=center, inner sep=4.5pt, line width=0.65pt, font=\sffamily\fontsize{6.6}{7.8}\selectfont},
    greenbox/.style={draw=green!42!black, rounded corners=3pt, fill=green!42!black!14, align=center, inner sep=4.5pt, line width=0.8pt, font=\sffamily\fontsize{6.5}{7.7}\selectfont},
    bluebox/.style={draw=blue!45!black, rounded corners=3pt, fill=blue!45!black!8, align=center, inner sep=4.5pt, line width=0.75pt, font=\sffamily\fontsize{6.5}{7.7}\selectfont},
    graybox/.style={draw=black!45, rounded corners=3pt, fill=black!6, align=center, inner sep=4.5pt, line width=0.65pt, font=\sffamily\fontsize{6.5}{7.7}\selectfont},
    paneltitle/.style={font=\sffamily\bfseries\fontsize{7.8}{9.0}\selectfont, align=center},
    lbl/.style={font=\sffamily\fontsize{6.1}{7.1}\selectfont, align=center}
]

\draw[black!20, rounded corners=4pt, fill=black!1.5] (-0.25, -0.35) rectangle (6.65, 6.20);
\node[paneltitle] at (3.20, 5.82) {(a) Effective Poincar\'e Complement $\alpha_B : A \to B^\perp$};

\draw[blue!45!black, line width=0.85pt, fill=blue!45!black!6] (3.20, 4.02) ellipse (2.75cm and 1.28cm);
\node[font=\sffamily\bfseries\fontsize{7.2}{8.0}\selectfont, text=blue!45!black, anchor=east] at (6.36, 5.26) {$A \subset \mathbb{P}^r_{L_0}$};

\draw[blue!55!black, densely dashed, line width=0.85pt] (1.35, 3.05) -- (5.15, 4.10);
\draw[blue!55!black, densely dashed, line width=0.85pt] (1.25, 3.85) -- (5.05, 4.90);

\draw[green!40!black, line width=1.45pt] (1.10, 3.44) -- (5.30, 4.60);
\node[lbl, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt, rounded corners=1pt, font=\sffamily\bfseries\fontsize{6.2}{7.0}\selectfont, text=green!35!black]
  at (4.42, 4.78) {$B \in \mathcal{B}_{D_0}(A)$};

\draw[orange!70!black, line width=1.45pt] (2.28, 5.05) -- (4.12, 2.98);
\node[lbl, font=\sffamily\bfseries\fontsize{6.6}{7.4}\selectfont, text=orange!65!black] at (4.42, 3.02) {$B^\perp$};

\node[lbl, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.6pt, rounded corners=1.2pt, draw=blue!45!black!40, text=blue!55!black]
  at (1.50, 2.42) {$X_B = \{x : x+B \subseteq X\}$};
\draw[->, blue!55!black, line width=0.65pt] (1.92, 2.66) -- (2.15, 3.24);

\fill[red!65!black] (3.20, 4.02) circle (2.8pt);
\draw[white, line width=0.6pt] (3.20, 4.02) circle (2.8pt);
\node[lbl, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.8pt, rounded corners=1.2pt, draw=red!55!black!35, text=red!55!black]
  at (1.28, 5.14) {$F_B = B \cap B^\perp$\\[-1pt]{\fontsize{5.5}{6.3}\selectfont (finite, $|F_B| = N_B$)}};
\draw[->, red!60!black, line width=0.65pt] (2.12, 4.86) -- (3.12, 4.10);

\draw[->, line width=1.2pt, black!80] (3.20, 2.66) -- (3.20, 1.56)
  node[midway, right=5pt, align=left, font=\sffamily\fontsize{6.4}{7.5}\selectfont]
  {$\alpha_B(b+b') = N_B b'$\\$\ker(\alpha_B) = B + B^\perp[N_B]$};

\node[greenbox, text width=6.15cm, inner sep=3.2pt, font=\sffamily\fontsize{5.9}{7.1}\selectfont] at (3.20, 0.58) {
  \textbf{Target $B^\perp \subset A_{L_1} \subset \mathbb{P}^r_{L_1}$} \; ($\dim B^\perp = g - \dim B < g$)\\[1pt]
  Direct chart \& subtraction-law restriction (Lemma~\ref{lem:poincare_complement}(3))\\[1pt]
  {\fontsize{5.5}{6.4}\selectfont $Z_B = \alpha_B(X_B)$; no quotient embedding; induction on $\dim B^\perp < g$}
};

\draw[black!20, rounded corners=4pt, fill=black!1.5] (7.05, -0.35) rectangle (15.15, 6.20);
\node[paneltitle] at (11.10, 5.82) {(b) Bounded-Depth Pullback Recursion on $(R, C)$};

\node[bluebox, minimum width=7.30cm] (inp) at (11.10, 5.06) {
  \textbf{Input:} Coset $R + C \subseteq Z_B \subseteq B^\perp$ over $L'/L_1$ ($d := \dim C$)\\
  Pick $S \in B^\perp(\overline{\mathbb{Q}})$ with $N_B S = R$; enlarge $L'$ once to hold $S$
};

\node[box, minimum width=7.30cm] (fib) at (11.10, 3.84) {
  For each $t \in B^\perp[N_B]$ ($B^\perp[N_B] \subseteq B^\perp(L_1)$):\\
  compute $E_t := \{y \in C : S + t + y \in Y_B\} \subseteq C$ via \textbf{(P1)}
};

\draw[->, line width=0.95pt] (inp) -- (fib);

\node[greenbox, minimum width=2.25cm, minimum height=1.62cm, align=center] (b1) at (8.65, 2.26) {
  \textbf{Case (i)}\\$E_t = C$\\[2pt]
  Emit coset\\$(S+t) + B + C$\\{\fontsize{5.5}{6.4}\selectfont $\subseteq X_B \subseteq X$}
};

\node[graybox, minimum width=1.80cm, minimum height=1.62cm, align=center] (b2) at (11.10, 2.26) {
  \textbf{Case (ii)}\\$E_t = \emptyset$\\[2pt]
  Prune\\(emit nothing)
};

\node[bluebox, minimum width=2.65cm, minimum height=1.62cm, align=center] (b3) at (13.52, 2.26) {
  \textbf{Case (iii)}\\$\emptyset \subsetneq E_t \subsetneq C$\\[2pt]
  $Z'_t := R + [N_B](E_t)$\\
  \textbf{$\dim Z'_t = \dim E_t < d$}
};

\draw[line width=0.85pt] (fib.south) -- (11.10, 3.24);
\draw[line width=0.85pt] (8.65, 3.24) -- (13.52, 3.24);
\draw[->, line width=0.85pt] (8.65, 3.24) -- (b1.north);
\draw[->, line width=0.85pt] (11.10, 3.24) -- (b2.north);
\draw[->, line width=0.85pt] (13.52, 3.24) -- (b3.north);

\node[box, draw=blue!55!black, fill=white, text width=7.12cm, inner sep=3.2pt, align=center, font=\sffamily\fontsize{5.8}{7.0}\selectfont] (rec) at (11.10, 0.44) {
  \textbf{Outer induction on $(B^\perp, Z'_t)$ via bounded-depth recursion over finite extensions:}\\
  covers $\alpha_B(x) \in Z'_t(L_1)$ by cosets $R'_k + C'_k$ over $L''/L'$ ($\dim C'_k < d$);\\
  recursion terminates in at most $d < g$ levels.
};
\draw[->, line width=1.05pt, blue!55!black] (b3.south) -- (b3.south |- rec.north);

\end{tikzpicture}
}
\caption{Geometric architecture of Proposition~\ref{prop:effective_faltings_cosets}: projecting the $B$-invariant locus $X_B$ along the Poincar\'e-complement annihilator $\alpha_B : A \to B^\perp$ avoids quotient-variety embeddings and lifts covering cosets back to $A$ via bounded-depth pullback recursion covering all $F$-rational points.}
\label{fig:pullback_resolve}
\end{figure}

\begin{proof}
We proceed by induction on $g = \dim A \ge 1$ (Figure~\ref{fig:pullback_resolve}; at the base case $g = 1$, discarding $B = A$ leaves $\cB_{D_0}(A) = \emptyset$, so Step~2 is vacuous and Step~3 enumerates $X(F)$ directly). After appending $\rho$ to $\sigma$ (updating $m$) so $\sigma$ cuts out $X$ in ambient $\PP^r$, handle $X = \emptyset$ and $X = A$ directly via \textbf{(P3)}. Let $n$ denote the number of subtraction-law tuples $F^{(j)}$ in $\mathrm{law}$, and set
\[
  g_0 := \max\!\left(m + n + r,\ \max_i \deg \sigma_i,\ \max_{j,l} \deg F^{(j)}_l\right), \qquad
  D_0 := e(g_0) = (g_0 + 2)^{2(g_0 + 2)^2},
\]
and run Proposition~\ref{prop:grassmannian} at $D = D_0$ to compute $\cB_{D_0}(A)$ over $L_0/F$ (discarding $B = A$).
\begin{enumerate}[label=\normalfont\arabic*.,leftmargin=1.8em]
  \item \emph{Maximal $B$-invariant loci:} For each $B \in \cB_{D_0}(A)$, $X_B := \{x \in A : x + B \subseteq X\}$ is closed and $\mathrm{ACF}_0$-definable via $\mathrm{law}$, so \textbf{(P1)} computes homogeneous defining equations of $X_B$ over $L_0$.
  \item \emph{Projection and bounded-depth pullback recursion:} For each $B \in \cB_{D_0}(A)$ with $X_B \neq \emptyset$, compute $(L_1, B^\perp, F_B, N_B, \Gamma_{\alpha_B})$ by Lemma~\ref{lem:poincare_complement}(1)--(2), compute $Y_B := X_B \cap B^\perp$, $Z_B := \alpha_B(X_B) \subseteq B^\perp$, and the finite subgroup $B^\perp[N_B]$ (enlarging $L_1$ so $B^\perp[N_B] \subseteq B^\perp(L_1)$). By Lemma~\ref{lem:poincare_complement}(3) and the outer induction hypothesis on $(B^\perp, Z_B)$ over $L_1$ ($\dim B^\perp < g$), compute a finite coset list $\{(R_i, C_i)\}_{i=1}^{t_B}$ over a finite extension $L_2/L_1$ covering $Z_B(L_1)$.

  Now define the inner recursive subroutine $\operatorname{Pullback}(R, C, L')$ (recursion on $d := \dim C \in \{0, \dots, \dim B^\perp\}$, given $R + C \subseteq Z_B$ defined over $L'/L_1$):
  \begin{itemize}[leftmargin=1.4em]
    \item Compute one $S \in B^\perp(\Qbar)$ with $N_B S = R$ via \textbf{(P2)}, replacing $L'$ by a finite extension containing $S$.
    \item Since $\alpha_B^{-1}(R + C) = \bigcup_{t \in B^\perp[N_B]} ((S+t) + B + C)$ and $X_B$ is $B$-invariant, for each $t \in B^\perp[N_B]$ compute $E_t := \{y \in C : S + t + y \in Y_B\} \subseteq C$ via \textbf{(P1)} and branch via \textbf{(P3)}:
    \begin{enumerate}[label=\normalfont(\roman*)]
      \item If $E_t = C$: compute homogeneous equations for $B + C = \mu(B \times C) \subseteq A$ via \textbf{(P1)} and emit $(S + t, B + C)$ (sound since $(S + t) + B + C \subseteq X_B \subseteq X$).
      \item If $E_t = \emptyset$: emit nothing.
      \item If $\emptyset \subsetneq E_t \subsetneq C$: since $C$ is irreducible, $\dim E_t < d$ (impossible at $d = 0$, guaranteeing termination in $\le d < g$ recursion levels). Compute $Z'_t := R + [N_B](E_t) \subseteq Z_B \subseteq B^\perp$ ($\dim Z'_t = \dim E_t < d$), apply the outer induction hypothesis to $(B^\perp, Z'_t)$ over $L'$ to obtain covering cosets $\{(R'_k, C'_k)\}$ defined over a finite extension $L''/L'$ with $\dim C'_k < d$ covering $Z'_t(L')$, and recurse on $\operatorname{Pullback}(R'_k, C'_k, L'')$.
    \end{enumerate}
  \end{itemize}
  \emph{Completeness:} Any $x \in X_B(F)$ with $\alpha_B(x) \in R + C$ writes as $x = S + t + b + y$ ($t \in B^\perp[N_B]$, $b \in B$, $y \in E_t$). In case~(i), $x \in (S+t) + B + C$; in case~(iii), since $x \in A(F) \subseteq A(L_1)$ and $\alpha_B$ is an $L_1$-morphism, $\alpha_B(x) = R + N_B y \in Z'_t(L_1) \subseteq Z'_t(L')$, so $\alpha_B(x) \in R'_k + C'_k$ for some $k$ and the inner induction covers $x$. Collecting all outputs across $B \in \cB_{D_0}(A)$ over a common finite extension yields $\cC_{\mathrm{pos}}$ covering $\bigcup_{B \in \cB_{D_0}(A)} X_B(F)$.
  \item \emph{Sporadic bounded-height points via Theorem~\ref{thm:alpoge_inputs}{\normalfont(1a)}:} Compute an explicit rational $\widetilde{M}_{\mathrm{spor}}$ exceeding
  \begin{align*}
    M_{\mathrm{spor}} &:= \ack(17, g_0+5)\,[F:\Q]\!\left(\sum_i \sum_{\alpha} h((\sigma_i)_\alpha) + \sum_{j,l} \sum_{\alpha} h((F^{(j)}_l)_\alpha)\right) \\
    &\qquad + \ack(17, g_0 + [F:\Q] + 5)\bigl(1 + \log|D_F|\bigr).
  \end{align*}
  For any $P \in X(F) \setminus \bigcup_{B \in \cB_{D_0}(A)} X_B(F)$ with projective coordinates $z \in F^{r+1} \setminus \{0\}$, the first alternative of Theorem~\ref{thm:alpoge_inputs}(1a) would yield an infinite $H$ cut out in degree $\le D_0$ with $P + H \subseteq X$, forcing $B = H^0 \in \cB_{D_0}(A)$ and $P \in X_B(F)$, a contradiction. Hence $[F:\Q]\, h(z) \le M_{\mathrm{spor}} \le \widetilde{M}_{\mathrm{spor}}$. Primitive \textbf{(P4)} enumerates all such $P \in X(F)$; appending $(P, \{0_A\})$ completes the proof. \qedhere
\end{enumerate}
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:main1}}{1} and converse Skolem-hardness}\label{subsec:proof_thm1}

\begin{proof}[Proof of Theorem~\ref{thm:main1}{\normalfont(a)}]
\begin{enumerate}[label=\normalfont\arabic*.,leftmargin=1.8em]
  \item By Theorem~\ref{thm:cayley_hamilton_orbit}, compute $\Gamma = \Z f_1 \oplus \dots \oplus \Z f_{r_\Gamma} \oplus T \subseteq A(K)$ containing $\{f^n(P)\}_{n \ge 0}$ together with the exact coupled recurrence $(M_\Phi, \mathbf{u}_c, \Phi_T, \boldsymbol{\tau}, t_c)$ for $f^n(P) = \sum_{i=1}^{r_\Gamma} v_i(n) f_i + t(n)$.
  \item By Proposition~\ref{prop:effective_faltings_cosets}, compute an explicit finite extension $L/K$ and finite coset list $\{(Q_j, B_j)\}_{j=1}^J$ over $L$ with $Q_j + B_j \subseteq X$ and $X(K) \subseteq \bigcup_j (Q_j + B_j)$, so $\cN(f,P,X) = \bigcup_{j=1}^J \cN_j$ where $\cN_j := \{n \in \N : f^n(P) \in (Q_j + B_j) \cap \Gamma\}$.
  \item \emph{Exact coset intersection $(Q_j + B_j) \cap \Gamma$ (no $\Phi$-invariance needed on $B_j$):} If $B_j = A$, then $\cN_j = \N$. If $B_j = \{0_A\}$, apply Theorem~\ref{thm:relation_lattice} over $L$ to $(\text{generators of }\Gamma, Q_j)$ to decide $Q_j \in \Gamma$ (if not, $\cN_j = \emptyset$; if so, $H_j := \{0_A\}$ and $\gamma_j := Q_j$). If $1 \le \dim B_j < g$, compute $(L_j, B_j^\perp, N_{B_j}, \alpha_{B_j})$ by Lemma~\ref{lem:poincare_complement}, evaluate $\alpha_{B_j}$ on the generators of $\Gamma$ and on $Q_j$ inside $(B_j^\perp, c|_{B_j^\perp}, \mathrm{law})$, and apply Theorem~\ref{thm:relation_lattice} on $B_j^\perp$ over $L_j$ with $-\alpha_{B_j}(Q_j)$ appended to decide $\alpha_{B_j}(Q_j) \in \alpha_{B_j}(\Gamma)$ (testing via SNF whether the $\gcd$ of the last coordinate of the relation lattice equals $1$, as in Lemma~\ref{lem:mult_relation_lattice}). If not, $\cN_j = \emptyset$. Otherwise we obtain $\gamma_0 \in \Gamma$ with $\alpha_{B_j}(\gamma_0) = \alpha_{B_j}(Q_j)$ and a generating set of $\Lambda_j := \ker(\alpha_{B_j}|_\Gamma) = \Gamma \cap (B_j + B_j^\perp[N_{B_j}])$. Since $N_{B_j} \Lambda_j \subseteq H_j := B_j \cap \Gamma \subseteq \Lambda_j$, enumerating a complete set of representatives $\mathcal{R}_j$ of the finite quotient $\Lambda_j / N_{B_j} \Lambda_j$ and combining a generating set of $N_{B_j} \Lambda_j$ with all $\lambda \in \mathcal{R}_j$ satisfying $I(B_j)(\lambda) = 0$ yields an exact generating set of $H_j = B_j \cap \Gamma$, and testing $\gamma_0 + \lambda - Q_j \in B_j$ on $\lambda \in \mathcal{R}_j$ decides $(Q_j + B_j) \cap \Gamma \neq \emptyset$ and returns an exact witness $\gamma_j = \gamma_0 + \lambda_* \in \Gamma$ with $(Q_j + B_j) \cap \Gamma = \gamma_j + H_j$.
  \item \emph{Coupled Skolem and finite-state torsion extraction:} Compute the Smith Normal Form quotient $\psi_j = (\psi_{j,\mathrm{free}}, \psi_{j,\tors}) : \Gamma \twoheadrightarrow \Gamma / H_j \cong \Z^{s_j} \oplus T_j$.
  \begin{itemize}[leftmargin=1.4em]
    \item \emph{Torsion part:} Set $\widetilde{m}_j := \lcm(|T_j|, |T|)$. The reduced state $(\mathbf{v}(n) \bmod \widetilde{m}_j, t(n))$ evolves deterministically inside the finite set $(\Z/\widetilde{m}_j \Z)^{r_\Gamma} \times T$ of cardinality $\widetilde{m}_j^{r_\Gamma} |T|$ (tracking the torsion-mixing term $\sum_i v_i(n) \tau_i$), so iterating until the first repeat computes the exact preperiod and period of $\cN_{j,\tors} := \{n \in \N : \psi_{j,\tors}(f^n(P)) = \psi_{j,\tors}(\gamma_j)\}$.
    \item \emph{Free part:} If $s_j = 0$, set $\cN_j := \cN_{j,\tors}$. If $s_j \ge 1$, then $\psi_{j,\mathrm{free}}(f^n(P)) = L_j \mathbf{v}(n)$ for an explicit $L_j \in M_{s_j \times r_\Gamma}(\Z)$. Setting $\hat{\mathbf{v}}(n) = (\mathbf{v}(n), 1)^T$, we have $\hat{\mathbf{v}}(n+1) = \widehat{M} \hat{\mathbf{v}}(n)$ with $\widehat{M} = \bigl(\begin{smallmatrix} M_\Phi & \mathbf{u}_c \\ 0 & 1 \end{smallmatrix}\bigr) \in M_{r_\Gamma+1}(\Z)$, whose monic integer characteristic polynomial $\chi_{\widehat{M}}(X) = X^{r_\Gamma+1} - \sum_{i=0}^{r_\Gamma} c_i X^i$ annihilates every coordinate $u_{j,\ell}(n) := (L_j \mathbf{v}(n) - \psi_{j,\mathrm{free}}(\gamma_j))_\ell \in \Z$. Invoking Theorem~\ref{thm:alpoge_inputs}(4) (integer Skolem decidability, requiring neither separability nor $c_0 \neq 0$) on each $u_{j,\ell}$ ($1 \le \ell \le s_j$) outputs exact zero sets $Z_{j,\ell}$, and Chinese Remainder Theorem intersection gives $\cN_j = \cN_{j,\tors} \cap \bigcap_{\ell=1}^{s_j} Z_{j,\ell}$. Taking $\bigcup_{j=1}^J \cN_j$ completes the proof. \qedhere
  \end{itemize}
\end{enumerate}
\end{proof}

\begin{proposition}[Converse Skolem-hardness of single-map abelian DML]\label{prop:skolem_hardness}
Fix any elliptic curve $E/\Q$ with a non-torsion rational point $P_0 \in E(\Q)$ (for example, $E : y^2 + y = x^3 - x$ with $P_0 = (0,0)$). Every instance of the integer Skolem problem ($u_{n+r} = \sum_{i=0}^{r-1} c_i u_{n+i}$, $u_0, \dots, u_{r-1} \in \Z$) reduces explicitly to deciding whether there exists $n \in \N$ with $\Phi_C^n(P) \in H$ for a single endomorphism $\Phi_C \in \End_\Q(E^r)$ and the codimension-$1$ coordinate kernel subgroup $H = \{x_1 = O_E\} \subset E^r$.
\end{proposition}

\begin{proof}
Let $C \in M_r(\Z)$ be the companion matrix of the recurrence, acting as $\Phi_C \in \End_\Q(E^r)$ via $\Phi_C(Q_1, \dots, Q_r) := (Q_2, \dots, Q_r, \sum_{i=0}^{r-1} c_i Q_{i+1})$, and set $P := (u_0 P_0, \dots, u_{r-1} P_0) \in E^r(\Q)$. Induction yields $\Phi_C^n(P) = (u_n P_0, \dots, u_{n+r-1} P_0)$ for all $n \ge 0$. Since $P_0$ is non-torsion, $\Phi_C^n(P) \in H \iff u_n P_0 = O_E \iff u_n = 0$.
\end{proof}

\section{Multi-parameter commuting actions, semiabelian groups, and undecidability boundaries (Theorem~\texorpdfstring{\ref{thm:main2}}{2})}\label{sec:multi_semiabelian}

\subsection{Weighted \texorpdfstring{$T$}{T}-unit height bound and toric coset enumeration}\label{subsec:subspace_toric}

Let $K$ be a number field of degree $d = [K:\Q]$, with places normalized as in Section~\ref{subsec:org_notation} so that $H_{\mathrm{rel}}(x) = \prod_{v \in M_K} \|x\|_v^{n_v} = \exp(d h(x))$.

\begin{lemma}[Unweighted $T$-unit subspace invocation at $n = 0$]\label{lem:unweighted_tunit}
Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(5)}, for any finite set of finite places $T \subset M_K^0$ and $r \ge 2$, set $H_0(r, K, T) := \beta(r, r+1, d, 0)\,(1 + \log|D_K| + \sum_{v \in T} \log N(\mathfrak{p}_v))$. If $w = (w_1, \dots, w_r) \in (\cO_{K,T}^\times)^r$ satisfies $w_1 + \dots + w_r = 1$, then either
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item $\max_i h(w_i) \le \log r + r H_0(r, K, T)$, or
  \item there exists $y \in K^r \setminus \{0\}$ with $y \cdot w = 0$ and $h(y) \le 4^r(r+1)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $L_0 = e_1, \dots, L_{r-1} = e_r$, and $L_r = (1, \dots, 1)$, so $h(L) = 0$. At each archimedean place $\nu \in M_K^\infty$ (resp.\ finite place $v \in T$), choose an index $j_\nu$ (resp.\ $j_v$) maximizing $|w_j|_\nu$ (resp.\ $|w_j|_v$) and select the frame $\{e_i : i \neq j_\nu\} \cup \{L_r\}$ ($\det = \pm 1 \neq 0$). Since $L_r \cdot w = 1$ and $w_i \in \cO_{K,T}^\times$ ($\|w\|_v = 1$ for $v \notin T$), the product formula yields
\begin{align*}
  \prod_{\nu \in M_K^\infty} \prod_{j=1}^r \left(\frac{|L_{f_\nu(j)} \cdot w|_\nu}{\|w\|_\nu}\right)^{\!n_\nu} \cdot \prod_{v \in T} \prod_{j=1}^r \frac{|L_{f_v(j)} \cdot w|_v}{\|w\|_v}
  &\;=\; \prod_{v \in M_K} \|w\|_v^{-(r+1)n_v} \\
  &\;=\; H_{\mathrm{rel}}(w)^{-(r+1)}
  \;=\; \exp\bigl(-(r+1) d h(w)\bigr),
\end{align*}
satisfying~\eqref{eq:subspace_lhs} at $n = 0$ with equality. If $h(w) > H_0$, then~\eqref{eq:subspace_ht} holds and Theorem~\ref{thm:alpoge_inputs}(5) gives~(2). If $h(w) \le H_0$, then $h(w_i/w_1) \le h(w) \le H_0$ and $w_1^{-1} = 1 + \sum_{i=2}^r (w_i/w_1)$ give $h(w_1) \le \log r + (r-1) H_0$ and $h(w_i) \le \log r + r H_0$.
\end{proof}

\begin{theorem}[Effective weighted $T$-unit height bound]\label{thm:weighted_tunit}
Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(5)}, set $B_1(K, T, H_c) := H_c$. For $r \ge 2$, put $S_T := \sum_{v \in T} \log N(\mathfrak{p}_v)$ and define
\begin{align*}
  \widetilde{H}_0 &:= \beta(r, r+1, d, 0)\bigl(1 + \log|D_K| + S_T + 2 d r H_c\bigr), \\
  H'_c &:= H_c + \log 2 + 4^r(r+1)^2, \qquad M_1 := \max_{1 \le m < r} B_m(K, T, H'_c), \\
  H''_c &:= H_c + \log r + (r-1)(H_c + M_1), \qquad M_2 := \max_{1 \le m < r} B_m(K, T, H''_c),
\end{align*}
and $B_r(K, T, H_c) := \max(\log r + r \widetilde{H}_0 + H_c,\, M_1,\, M_2)$. Then every non-degenerate solution $(u_1, \dots, u_r) \in (\cO_{K,T}^\times)^r$ to $\sum_{i=1}^r c_i u_i = 1$ ($\max_i h(c_i) \le H_c$, no proper nonempty vanishing subsum) satisfies $\max_i h(u_i) \le B_r(K, T, H_c)$.
\end{theorem}

\begin{proof}
We proceed by strong induction on $r$. The case $r = 1$ is immediate. For $r \ge 2$, enlarge $T$ to $T' := T \cup \{v \in M_K^0 : \exists i,\, |c_i|_v \neq 1\}$ (since $\sum_{v : \exists i,\, |c_i|_v \neq 1} \log N(\mathfrak{p}_v) \le 2 d \sum_{i=1}^r h(c_i) \le 2 d r H_c$, we have $H_0(r, K, T') \le \widetilde{H}_0$) and apply Lemma~\ref{lem:unweighted_tunit} to $w_i = c_i u_i \in \cO_{K,T'}^\times$. Alternative~(1) gives $h(u_i) \le \log r + r \widetilde{H}_0 + H_c$. In alternative~(2), normalize $y_{i_0} = 1$ ($h(y_j) \le 4^r(r+1)^2$) and eliminate $w_{i_0}$ to obtain $\sum_{j \in J} (1 - y_j) c_j u_j = 1$ ($1 \le |J| \le r - 1$). Taking an inclusion-minimal subset $J_0 \subseteq J$ still summing to $1$ yields a non-degenerate equation of length $|J_0| \le r - 1$ with coefficient heights $\le H'_c$, so the induction hypothesis gives $\max_{j \in J_0} h(u_j) \le M_1$. Then $I' := \{1, \dots, r\} \setminus J_0$ ($1 \le |I'| \le r - 1$) satisfies $\lambda := 1 - \sum_{j \in J_0} c_j u_j = \sum_{i \in I'} c_i u_i \neq 0$ (by non-degeneracy) with $h(\lambda) \le \log r + (r-1)(H_c + M_1)$; applying the induction hypothesis to $\sum_{i \in I'} (c_i/\lambda) u_i = 1$ gives $\max_{i \in I'} h(u_i) \le M_2$.
\end{proof}

\begin{lemma}[Self-contained effective multiplicative-relation lattice in $\G_m^N(K)$]\label{lem:mult_relation_lattice}
Given a number field $K$ and $\gamma_1, \dots, \gamma_s, \mu \in \G_m^N(K)$ ($N \ge 1$), an explicit self-contained algorithm computes the finite root-of-unity group $\mu(K)$ (of order $w_K := |\mu(K)| \le 2[K:\Q]^2$), an explicit strict Northcott height gap $\eta_K > 0$ such that $h(\alpha) \ge \eta_K$ for every $\alpha \in K^\times \setminus \mu(K)$, and a $\Z$-basis of $\Lambda = \{\mathbf{m} \in \Z^s : \prod_{j=1}^s \gamma_j^{m_j} = \mathbf{1}\}$, and decides whether there exists $\mathbf{m}_0 \in \Z^s$ with $\prod_{j=1}^s \gamma_j^{m_{0,j}} = \mu$ (outputting one such $\mathbf{m}_0$ whenever it exists).
\end{lemma}

The logarithmic-embedding, Hadamard--Cramer box enumeration, and Smith Normal Form proof of Lemma~\ref{lem:mult_relation_lattice} is given in Appendix~\ref{app:precision}.

\begin{theorem}[Effective toric coset enumeration]\label{thm:toric_cosets}
Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(5)}, given $\Gamma = \langle \gamma_1, \dots, \gamma_s \rangle \subset \G_m^N(K)$ and $V = V(f_1, \dots, f_m) \subseteq \G_m^N$, an explicit algorithm outputs the canonical finite list of all maximal cosets $q_j \cdot H_j \subseteq V$ ($q_j \in \Gamma$, $H_j \subseteq \G_m^N$ a Zariski-closed diagonalizable algebraic subgroup, possibly disconnected) meeting $\Gamma$, covering $V(K) \cap \Gamma$.
\end{theorem}

\begin{proof}
Let $T$ be the finite set of finite places where any coordinate of any $\gamma_j$ is not a unit. For each $f(X) = \sum_{i=1}^r c_i X^{\mathbf{e}_i}$ ($c_i \neq 0$), enumerate all partitions $\mathcal{P} = \{I_1, \dots, I_t\}$ ($|I_\alpha| \ge 2$, fixing a base index $i_\alpha \in I_\alpha$) and all $\boldsymbol{\lambda} \in (\cO_{K,T}^\times)^{r-t}$ of height $\le B_{|I_\alpha|-1}(K, T, 2\max h(c_i))$ (Theorem~\ref{thm:weighted_tunit}) solving $\sum_{i \in I_\alpha \setminus \{i_\alpha\}} (-c_i/c_{i_\alpha})\lambda_i = 1$, forming binomial cosets $C_{\mathcal{P},\boldsymbol{\lambda}} := \{X : X^{\mathbf{e}_i - \mathbf{e}_{i_\alpha}} = \lambda_i\ (\forall \alpha, i)\} \subseteq V(f)$. Intersect over $f_1, \dots, f_m$, test $C_\beta \cap \Gamma \neq \emptyset$ and extract $q_\beta \in C_\beta \cap \Gamma$ via Lemma~\ref{lem:mult_relation_lattice}, and discard non-maximal cosets via exact Cartier character-lattice containment ($q_1 H_1 \subseteq q_2 H_2 \iff q_1 \in q_2 H_2$ and every defining character $\mathbf{a}_{2,\nu}$ of $H_2$ lies in the integer lattice $L_{H_1} = \sum_\mu \Z \mathbf{a}_{1,\mu}$, tested via SNF; saturation would fail on finite subgroups such as $\{\pm 1\}$).

For canonical maximality, let $q H \subseteq V$ be any coset of a closed diagonalizable subgroup $H \subseteq \G_m^N$ with $q \in \Gamma$ (character lattice $L_H$). For each $f = \sum c_i X^{\mathbf{e}_i}$, $f(qh) \equiv 0$ on $H$ implies by Dedekind's linear independence of characters that grouping $\{1, \dots, r\}$ into classes modulo $L_H$ makes each class sum $\sum c_i q^{\mathbf{e}_i}$ vanish; refining each class into inclusion-minimal vanishing subsums gives a partition $\mathcal{P}$ whose ratios $\lambda_i := q^{\mathbf{e}_i - \mathbf{e}_{i_\alpha}} \in \cO_{K,T}^\times$ are non-degenerate solutions bounded by Theorem~\ref{thm:weighted_tunit}, whence $q H \subseteq C_{\mathcal{P},\boldsymbol{\lambda}} \subseteq V(f)$. Intersecting over $f_1, \dots, f_m$ yields an enumerated $C_\beta \subseteq V$ (meeting $\Gamma$ at $q$) with $q H \subseteq C_\beta \subseteq V$; hence every maximal coset $q H \subseteq V$ meeting $\Gamma$ satisfies $q H = C_\beta$ and survives filtering.
\end{proof}

\begin{theorem}[Multi-parameter commuting-matrix algebraic-variety orbit problem]\label{thm:commuting_matrices}
Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(5)}, given any $k \ge 1$ pairwise commuting diagonalizable matrices $M_1, \dots, M_k \in K^{d \times d}$ (arbitrary zero eigenvalues allowed), $x_0 \in K^d$, and closed $V \subseteq \A^d_K$, the return set $Z = \{\mathbf{n} \in \N^k : M_1^{n_1} \cdots M_k^{n_k} x_0 \in V(K)\}$ is an explicitly computable thresholded shifted-sublattice union (with thresholds $\mathbf{s}_\alpha \in \{0,1\}^k$, and $\mathbf{s}_\alpha = \mathbf{0}$ when $M_i$ are invertible; Presburger-decidable semilinear sets for constructible $V$).
\end{theorem}

\begin{proof}
Simultaneously diagonalize $S^{-1} M_i S = \diag(\lambda_{i,1}, \dots, \lambda_{i,d})$ over the splitting field $L/K$. Partition $\N^k = \bigsqcup_{I \subseteq \{1,\dots,k\}} \cC_I$, where $\cC_I := \{n_i = 0\ (i \notin I),\ n_i \ge 1\ (i \in I)\}$, and let $\mathbf{e}_I \in \{0,1\}^k$ be the indicator vector of $I$. On $\cC_I$, set $m_i = n_i - 1 \ge 0$ ($i \in I$) and $y_I = S^{-1}(\prod_{i \in I} M_i) x_0$, with support $J_I := \{j : y_{I,j} \neq 0\}$. If $J_I = \emptyset$, then $M_1^{n_1}\cdots M_k^{n_k} x_0 = 0$ identically on $\cC_I$, so $Z \cap \cC_I$ equals $\cC_I$ if $0 \in V$ and $\emptyset$ otherwise. If $J_I \neq \emptyset$, then every $\lambda_{i,j} \neq 0$ for $i \in I, j \in J_I$, and the image $S(\sum_{j \in J_I} y_{I,j} u_j e_j)$ embeds $\G_m^{|J_I|} \hookrightarrow \A^d_L$ with pullback subvariety $\widetilde{V}_I \subseteq \G_m^{|J_I|}$. Applying Theorem~\ref{thm:toric_cosets} to $\widetilde{V}_I$ and $\langle (\lambda_{i,j})_{j \in J_I} : i \in I \rangle$ and pulling each binomial coset back to $\N^I$ via Lemma~\ref{lem:mult_relation_lattice} outputs $Z \cap \cC_I$ as an explicit shifted-sublattice union in $\mathbf{e}_I + \N^k$.
\end{proof}

\subsection{Non-split semiabelian sublattices and unified semiabelian DML}\label{subsec:semiabelian_dml}

\begin{lemma}[Exact-sequence sublattice algorithm for general semiabelian varieties]\label{lem:semiabelian_sublattice}
Using Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(3)}, let $0 \to T_0 \xrightarrow{\iota} G \xrightarrow{\pi} A \to 0$ be any semiabelian variety over $K$, where $T_0$ is an $N$-dimensional (possibly nonsplit) $K$-torus presented with defining equations, group law, and a linear embedding $T_0 \hookrightarrow \GL_M$, $A/K$ is an effectively presented projective abelian variety as in Definition~\ref{def:abelian_presentation}, and $G, \iota, \pi$ carry an explicit projective embedding and complete group law. Given $g_1, \dots, g_s \in G(K)$ ($\Gamma = \langle g_1, \dots, g_s \rangle$), $Q \in G(\Qbar)$, and any closed algebraic subgroup $H \subseteq G_{\Qbar}$ (not assumed connected) cut out by explicit homogeneous equations, an explicit algorithm computes a $\Z$-basis of $\cL_H = \{\mathbf{m} \in \Z^s : \sum_{i=1}^s m_i g_i \in H\}$ and decides whether $(Q + H) \cap \Gamma \neq \emptyset$ (outputting an explicit witness $q \in (Q + H) \cap \Gamma$ whenever nonempty).
\end{lemma}

\begin{proof}
\emph{Step~0 (Effective splitting of $T_0$).} If $T_0$ is nonsplit over $K$, compute generators of the radical ideal of $T_0 \subseteq \GL_M$ via \textbf{(P3)}; since $T_0$ is smooth in characteristic $0$, differentiating these generators at $I_M$ yields an explicit $K$-basis of the Lie algebra $\mathrm{Lie}(T_0) \subseteq M_M(K)$, a commutative $K$-vector space of semisimple matrices. Simultaneously diagonalizing this basis over a finite Galois splitting extension $K_{\mathrm{split}}/K$ embeds $T_{0,K_{\mathrm{split}}}$ as a connected diagonal subtorus of $\G_{m,K_{\mathrm{split}}}^M$; computing its binomial character lattice via \cite[Proposition~1.1]{ES96} and Smith Normal Form produces an explicit $K_{\mathrm{split}}$-isomorphism $T_{0,K_{\mathrm{split}}} \xrightarrow{\sim} \G_{m,K_{\mathrm{split}}}^N$. Base-changing $(G, \Gamma, Q, H)$ to $K_{\mathrm{split}}$ leaves $\cL_H$ and $(Q + H) \cap \Gamma$ unchanged, so assume $T_0 = \G_m^N$ over $K$.

\emph{Step~1 (Image $B := \pi(H)$ and torus kernel $K_H := \iota^{-1}(H)$).} Let $L_0/K$ be an explicit finite extension over which $Q$ and the defining equations of $H$ are defined. Compute homogeneous defining equations for $B := \pi(H) \subseteq A_{L_0}$ via \textbf{(P1)} and for $K_H := \iota^{-1}(H) = H \cap \G_m^N$. For the saturated radical ideal $J := (\sqrt{I(K_H)} \cap L_0[X_1, \dots, X_N] : (X_1 \cdots X_N)^\infty)$, by Cartier duality and \cite[Proposition~1.1]{ES96} its reduced Gr\"obner basis consists purely of binomials $X^{\mathbf{u}} - X^{\mathbf{v}}$ whose exponent differences $\mathbf{u} - \mathbf{v}$ generate the exact character lattice $\{\mathbf{a}_\nu\}$ of $K_H$.

\emph{Step~2 (Exact abelian preimage lattice $\cL_B$, handling possibly disconnected $B$).} Apply \textbf{(P3)} to decompose $B$ over an explicit finite extension $L_1/L_0$ into its geometrically irreducible components $B_0, B_1, \dots, B_{m-1} \subseteq A_{L_1}$, where $B_0 = B^0$ contains $0_A$. For each $a \in \{1, \dots, m-1\}$, intersecting $B_a$ repeatedly with integer coordinate hyperplanes (dropping dimension by $1$ via \textbf{(P3)}) until dimension $0$ and applying \textbf{(P2)} computes one explicit point $q_a \in B_a(\Qbar)$ (enlarging $L_1$ to contain $q_a$). Because $B$ is smooth in characteristic $0$, its components are the distinct cosets $B = \bigsqcup_{a=0}^{m-1} (q_a + B^0)$ ($q_0 = 0_A$). Apply Step~3 of Theorem~\ref{thm:main1}(a) (and Theorem~\ref{thm:relation_lattice}) on $A$ over $L_1$ to $\pi(\Gamma)$ and each $q_a + B^0$: $a = 0$ yields a $\Z$-basis of $\cL_{B^0} := \{\mathbf{m} : \sum m_i \pi(g_i) \in B^0\}$, and each $a \ge 1$ decides $(q_a + B^0) \cap \pi(\Gamma) \neq \emptyset$ and returns a witness $\mathbf{v}_a \in \Z^s$ when nonempty. Since $B$ is a subgroup, $\cL_B$ is generated by $\cL_{B^0}$ together with all surviving $\mathbf{v}_a$; Hermite/Smith Normal Form outputs a $\Z$-basis $\mathbf{w}_1, \dots, \mathbf{w}_t \in \Z^s$ of $\cL_B$. (In Theorem~\ref{thm:semiabelian_dml}, every subgroup $H$ from Theorem~\ref{thm:alpoge_inputs}(1b) is already irreducible and connected with $m = 1$.)

\emph{Step~3 (Exact-sequence lift to $\cL_H$ and coset witness).} For each $1 \le \beta \le t$, set $x_\beta := \sum_{i=1}^s w_{\beta,i} g_i \in G(K)$, compute one algebraic point $h_\beta \in H(\Qbar) \cap \pi^{-1}(\pi(x_\beta))$ by searching integer hyperplanes via \textbf{(P3)} whose slice drops dimension by $1$ while retaining an irreducible component meeting the open interior $G$ down to dimension $0$ and solving via \textbf{(P2)} (over a common finite extension $L/L_1$), and set $u_\beta := x_\beta - h_\beta \in \iota(\G_m^N(L))$. For $\mathbf{c} \in \Z^t$, $\sum_\beta c_\beta x_\beta \in H \iff \sum_\beta c_\beta u_\beta \in K_H \iff \prod_\beta (u_\beta^{\mathbf{a}_\nu})^{c_\beta} = 1$ ($\forall \nu$), whose exact $\Z$-basis is computed by Lemma~\ref{lem:mult_relation_lattice} over $L$, yielding a $\Z$-basis of $\cL_H$. Adjoining $-Q$ and running the same procedure on $(g_1, \dots, g_s, -Q)$ over $L$ decides $(Q + H) \cap \Gamma \neq \emptyset$ via SNF and returns a witness $q \in (Q + H) \cap \Gamma$. (Setting $H = \{0\}$ yields $\Gamma \cong \Z^r \oplus T$.)
\end{proof}

\begin{lemma}[Simultaneous augmented diagonalizability and finite-state universal periods]\label{lem:aug_diag_finite}
The following hold:
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item Let $B_1, \dots, B_k \in M_r(\Qbar)$ be pairwise commuting diagonalizable matrices and let $\tilde{c}_1, \dots, \tilde{c}_k \in \Qbar^r$ define commuting affine maps $v \mapsto B_i v + \tilde{c}_i$. The augmented matrices $\widetilde{B}_i = \bigl(\begin{smallmatrix} B_i & \tilde{c}_i \\ 0 & 1 \end{smallmatrix}\bigr)$ are simultaneously diagonalizable over $\Qbar$ if and only if every $\tilde{c}_i$ has zero projection onto the common $1$-eigenspace $E_{\mathbf{1}} := \bigcap_{j=1}^k \ker(B_j - I)$ (equivalently, the affine maps admit a common fixed point in $\Qbar^r$).
  \item For any pairwise commuting deterministic maps $\bar{f}_1, \dots, \bar{f}_k : F \to F$ on a finite set $F$, each $\bar{f}_i$ has computable universal preperiod $p_i \le |F|$ and universal period $q_i := \lcm\{\text{cycle lengths of }\bar{f}_i\text{ on }F\} \le \lcm(1, \dots, |F|)$ satisfying $\bar{f}_i^{n_i + q_i} = \bar{f}_i^{n_i}$ for all $n_i \ge p_i$ everywhere on $F$; hence for any $x_0 \in F$ and $W \subseteq F$, $\{\mathbf{n} \in \N^k : \bar{f}_1^{n_1} \cdots \bar{f}_k^{n_k}(x_0) \in W\}$ is an explicitly computable thresholded shifted-sublattice union.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Decompose $\Qbar^r = \bigoplus_{\boldsymbol{\mu}} E_{\boldsymbol{\mu}}$ into joint eigenspaces of $B_1, \dots, B_k$. Commutativity $(B_i - I)\tilde{c}_j = (B_j - I)\tilde{c}_i$ yields on each $\boldsymbol{\mu} \neq \mathbf{1}$ (picking $j_0$ with $\mu_{j_0} \neq 1$) a unique common shift $p_{\boldsymbol{\mu}} = (\tilde{c}_{j_0})_{\boldsymbol{\mu}}/(1 - \mu_{j_0})$ eliminating $\tilde{c}_i$ on $E_{\boldsymbol{\mu}}$ for all $i$. On $E_{\mathbf{1}}$, $\widetilde{B}_i|_{E_{\mathbf{1}}} = \bigl(\begin{smallmatrix} I & (\tilde{c}_i)_{\mathbf{1}} \\ 0 & 1 \end{smallmatrix}\bigr)$ is diagonalizable if and only if $(\tilde{c}_i)_{\mathbf{1}} = 0$.
(2) Partitioning $\N^k$ according to $n_i = c_i < p_i$ versus $n_i \ge p_i$ reduces $\bar{f}_1^{n_1} \cdots \bar{f}_k^{n_k}(x_0) \in W$ to a finite check modulo $(q_i)$, giving an explicit thresholded shifted-sublattice union.
\end{proof}

\begin{theorem}[Unified effective DML on semiabelian and split commutative algebraic groups]\label{thm:semiabelian_dml}
Building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(1)--(5)} (with Skolem decidability needed only for {\normalfont(a)}):
\begin{enumerate}[label=\normalfont(\alph*)]
  \item \emph{(Single morphism $k = 1$, arbitrary non-\'etale / non-semisimple dynamics.)} Let $0 \to T_0 \xrightarrow{\iota} G \xrightarrow{\pi} A \to 0$ be a semiabelian variety over $K$ as in Lemma~\ref{lem:semiabelian_sublattice}, let $f(x) = \Phi(x) + c$ be any algebraic $K$-morphism ($\Phi \in \End_K(G)$ arbitrary), let $P \in G(K)$ with orbit $\cO := \{f^n(P) : n \in \N\}$, and let $V \subseteq G$ be a closed $K$-subvariety. Assume either:
  \begin{itemize}[leftmargin=1.4em]
    \item \emph{(Split case)} $G = A \times T_0$ where $A$ carries an explicit projective logarithmic-$1$-form presentation $(\rho_A, \omega_A, \mathrm{law}_A)$ with $\Lambda_A = \emptyset$ (lifted to $A \times \G_m^N$ over the splitting field $K_{\mathrm{split}}$ of $T_0$ via Appendix~\ref{app:logforms}, Proposition~\ref{prop:segre_logforms}); or
    \item \emph{(General non-split case)} $G$ carries an explicit projective logarithmic-$1$-form presentation $(\overline{G}, \rho, \omega, \mathrm{law})$ as in Definition~\ref{def:logforms_compact}, together with an explicit computable bound $B_S \ge 0$ such that $b_\omega(z) \le B_S$ uniformly for all $z \in \cO$ over $K$.
  \end{itemize}
  Then an explicit computable algorithm outputs $\cN(f,P,V)$ as a finite union of singletons and arithmetic progressions. The same holds for arbitrary affine morphisms $f_U$ on $\G_a^M$, on $\G_m^N \times \G_a^M$ with translational $f_T(t) = c_T \cdot t$ and arbitrary affine $f_U$ (any coupled $V$), and on $G \times \G_a^M$ (for $G$ satisfying either hypothesis above, arbitrary $f_{\mathrm{sa}}$, and arbitrary affine $f_U$) for any finite union of product subvarieties $V = \bigcup_\ell (V_{\ell,\mathrm{sa}} \times V_{\ell,U})$.
  \item \emph{(Multi-parameter commuting morphisms $k \ge 2$; no Skolem input needed.)} For any $k \ge 2$ pairwise commuting algebraic $K$-morphisms $f_1, \dots, f_k$ of $G$ (an abelian variety $A$ presented as in Section~\ref{sec:abelian}, a torus $T_0$, or a semiabelian variety as in {\normalfont(a)} with $b_\omega(z) \le B_S$ uniformly on the multi-orbit $\cO := \{f_1^{n_1}\cdots f_k^{n_k}(P) : \mathbf{n} \in \N^k\}$ over $K$) whose induced augmented affine actions $\widetilde{B}_i = \bigl(\begin{smallmatrix} B_i & \tilde{c}_i \\ 0 & 1 \end{smallmatrix}\bigr)$ on $\Gamma/T \cong \Z^r$ are simultaneously diagonalizable over $\Qbar$ (characterized by Lemma~\ref{lem:aug_diag_finite}{\normalfont(1)}), and any closed $V \subseteq G$, an explicit algorithm computes $\{\mathbf{n} \in \N^k : f_1^{n_1} \cdots f_k^{n_k}(P) \in V(K)\}$ as an explicit thresholded shifted-sublattice union in $\N^k$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step~0 (Effective torus splitting and boundary-count scaling).} If $T_0$ is nonsplit over $K$, compute $K_{\mathrm{split}}/K$ and $T_{0,K_{\mathrm{split}}} \cong \G_{m,K_{\mathrm{split}}}^N$ as in Lemma~\ref{lem:semiabelian_sublattice} Step~0 and base-change $(G, f_i, P, V)$ to $K_{\mathrm{split}}$. By Lemma~\ref{lem:coset_list_extraction} (Appendix~\ref{app:size_norm}), replacing $B_S$ by $B'_S := [K_{\mathrm{split}}:K]\, B_S$ preserves $b_{\omega, K_{\mathrm{split}}}(z) \le B'_S$ uniformly on $\cO$. Replacing $K$ by $K_{\mathrm{split}}$, assume $T_0 = \G_m^N$.

\emph{Step~1 (Orbit containment in one finitely generated $\Gamma \subset G(K)$).} Writing $g_A := \dim A$, since $\Hom(\G_m^N, A) = 0$, every $\Phi \in \End_K(G)$ induces $\Phi_T \in M_N(\Z)$ and $\Phi_A \in \End_K(A)$, so the monic integer polynomial $Q_\Phi(X) := \chi_{\Phi_T}(X) P_{\Phi_A}(X) \in \Z[X]$ of degree $D = 2 g_A + N$ satisfies $Q_\Phi(\Phi) = 0$ in $\End_K(G)$. Hence $\cO$ lies in $\Gamma := \langle \Phi_1^{j_1} \cdots \Phi_k^{j_k}(P),\ \Phi_1^{j_1} \cdots \Phi_k^{j_k}(c_a) : 0 \le j_b < D \rangle \subset G(K)$. Lemma~\ref{lem:semiabelian_sublattice} computes $\Gamma \cong \Z^r \oplus T$ (and applying Lemma~\ref{lem:semiabelian_sublattice} with $H = \{0\}$ and $Q = \Phi_i(f_j)$ extracts the exact $\Z^r \oplus T$-coordinates of every $\Phi_i(f_j)$) together with the exact coupled affine actions $(v, \tau) \mapsto (B_i v + \tilde{c}_i,\, \alpha_i(v) + \bar{B}_i \tau + \bar{c}_i)$ (tracking the torsion-mixing homomorphism $\alpha_i : \Z^r \to T$). In the split case $G = A \times \G_m^N$, letting $S$ be the finite set of finite places where any $\G_m^N$-coordinate of any generator of $\Gamma$ is not a unit, Proposition~\ref{prop:segre_logforms} (Appendix~\ref{app:logforms}) certifies $b_{\omega_{\mathrm{prod}}}(z) \le B'_S := \sum_{v \in S} \log N(\mathfrak{p}_v)$ uniformly for all $z \in \Gamma$.

\emph{Step~2 (Orbit coset covering).} In the pure abelian case ($G = A$ as in Section~\ref{sec:abelian}), Proposition~\ref{prop:effective_faltings_cosets} and Step~3 of Theorem~\ref{thm:main1}(a) yield a finite list $\{q_j + H_j\}_{j=1}^M$ ($q_j \in \Gamma$, $q_j + H_j \subseteq V$) covering $V(K) \cap \Gamma$; in the pure torus case ($G = \G_m^N$), Theorem~\ref{thm:toric_cosets} does the same directly. In the general semiabelian case with a logarithmic-$1$-form presentation, Appendix~\ref{app:size_norm} (Lemma~\ref{lem:coset_list_extraction}) normalizes all defining polynomials, forms, and laws to integer lifts in $\Z[\theta]$ at an explicit joint size parameter $s_0$, invokes Theorem~\ref{thm:alpoge_inputs}(1b), enumerates all bounded-size subgroups and bounded-height translates, tests containment strictly on the open interior of $\overline{G}$, and filters via Lemma~\ref{lem:semiabelian_sublattice} to output $\{q_j + H_j\}_{j=1}^M$ ($q_j \in \Gamma$, $q_j + H_j \subseteq V$) satisfying
\[
  V(K) \cap \cO \;\subseteq\; \bigcup_{j=1}^M \bigl((q_j + H_j) \cap \Gamma\bigr) \;\subseteq\; V(K) \cap \Gamma.
\]
Intersecting with $\cO \subseteq \Gamma$ yields $V(K) \cap \cO = \bigcup_{j=1}^M ((q_j + H_j) \cap \cO)$, reducing the problem to computing return indices to each $q_j + H_j$.

\emph{Step~3 (Finishing {\normalfont(a)}, $k = 1$).} For each $q_j + H_j$, form $\psi_j : \Gamma \twoheadrightarrow \Gamma/(H_j \cap \Gamma) \cong \Z^{s_j} \oplus T_j$ via Lemma~\ref{lem:semiabelian_sublattice} and SNF. Setting $M_j := \lcm(|T_j|, |T|)$, the reduced state $(v_n \bmod M_j, \tau_n)$ evolves inside the finite set $F_j := (\Z/M_j\Z)^r \times T$, giving exact ultimate periodicity on $T_j$, while the $s_j$ free coordinates of $\psi_{j,\mathrm{free}}(f^n(P)) - \psi_{j,\mathrm{free}}(q_j)$ are integer linear recurrences solved by Theorem~\ref{thm:alpoge_inputs}(4). On $\G_a^M$ with arbitrary affine $f_U(u) = Au + b$ (or on $\G_m^N \times \G_a^M$ with translational $f_T(t) = c_T \cdot t$ and arbitrary affine $f_U$), every coordinate of $t_n$ is a geometric sequence (order-$1$ recurrence over $K$) and every coordinate of $u_n$ satisfies the order-$(M+1)$ $K$-linear recurrence annihilated by the characteristic polynomial of $\bigl(\begin{smallmatrix} A & b \\ 0 & 1 \end{smallmatrix}\bigr)$. Because $K$-linear recurrence sequences are closed under sums and Hadamard products (with explicitly computable annihilating polynomials via Kronecker products of companion matrices), each polynomial evaluation $P_\ell(t_n, u_n)$ satisfies an explicit $K$-linear recurrence with annihilating polynomial $\phi(X) \in K[X]$; taking its norm polynomial $N_{K/\Q}(\phi)(X) \in \Q[X]$ and projecting onto a $\Q$-basis of $K$ yields simultaneous $\Q$-linear recurrences $w(n+L) = \sum_{i=0}^{L-1} c_i w(n+i)$ ($c_i \in \Q$). Choosing $B \in \Z_{>0}$ clearing denominators of $c_0, \dots, c_{L-1}$ and $B_0 \in \Z_{>0}$ clearing denominators of $w(0), \dots, w(L-1)$, the rescaled integer sequence $\widetilde{w}(n) := B_0 B^n w(n)$ satisfies $\widetilde{w}(n+L) = \sum_{i=0}^{L-1} (B^{L-i} c_i) \widetilde{w}(n+i)$ with the exact same zero set ($B_0 B^n > 0$), solved by Theorem~\ref{thm:alpoge_inputs}(4). On $G \times \G_a^M$, $\End(G \times \G_a^M) = \End(G) \times \End(\G_a^M)$, so product subvarieties split directly.

\emph{Step~4 (Finishing {\normalfont(b)}, $k \ge 2$).} For each $q_j + H_j$, write $\psi_{j,\mathrm{free}}(x) - \psi_{j,\mathrm{free}}(q_j) = L_j (v, 1)^T$ for an explicit integer matrix $L_j \in M_{s_j \times (r+1)}(\Z)$. On $\Z^{s_j}$, the free condition $L_j \widetilde{B}_1^{n_1} \cdots \widetilde{B}_k^{n_k}(v_0, 1)^T = \mathbf{0}$ is solved as an explicit thresholded shifted-sublattice union by Theorem~\ref{thm:commuting_matrices}; on the finite set $F_j = (\Z/M_j\Z)^r \times T$, the commuting maps $\bar{f}_1, \dots, \bar{f}_k$ yield an explicit thresholded shifted-sublattice union by Lemma~\ref{lem:aug_diag_finite}(2). Intersecting via SNF completes the proof.
\end{proof}

\needspace{5\baselineskip}
\subsection{Undecidability and non-semilinearity boundaries}\label{subsec:undecidability}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    paneltitle/.style={font=\sffamily\bfseries\fontsize{7.6}{8.8}\selectfont, align=center},
    axlbl/.style={font=\sffamily\fontsize{6.5}{7.5}\selectfont},
    note/.style={font=\sffamily\fontsize{5.9}{6.9}\selectfont, align=left, rounded corners=1.5pt, inner sep=2.4pt}
]
\begin{scope}[xshift=0cm]
  \node[paneltitle] at (3.15, 5.14) {(a) Decidable Semilinear Set (Thms.~\ref{thm:commuting_matrices} \& \ref{thm:semiabelian_dml}(b))};
  \node[font=\sffamily\itshape\fontsize{6.1}{7.1}\selectfont, text=green!35!black] at (3.20, 4.82)
    {Augmented-diagonalizable commuting maps (zero translation on $E_{\mathbf{1}}$)};
  \fill[green!45!black!10] (0.72, 0.25) rectangle (5.92, 4.18);
  \draw[green!45!black!70, densely dashed, line width=0.75pt] (0.72, 0.25) -- (5.92, 0.25);
  \draw[green!45!black!70, densely dashed, line width=0.75pt] (0.72, 0.25) -- (0.72, 4.18);
  \foreach \x in {0,...,8} {
    \draw[black!10, line width=0.35pt] (\x*0.72, 0) -- (\x*0.72, 4.18);
    \node[axlbl, below=1.5pt] at (\x*0.72, 0) {$\x$};
  }
  \foreach \y in {0,2,4,6,8,10,12,14,16} {
    \draw[black!10, line width=0.35pt] (0, \y*0.25) -- (5.92, \y*0.25);
    \node[axlbl, left=2pt] at (0, \y*0.25) {$\y$};
  }
  \draw[->, line width=0.8pt] (0, 0) -- (6.15, 0) node[right, axlbl] {$n_1$};
  \draw[->, line width=0.8pt] (0, 0) -- (0, 4.35) node[above=1pt, axlbl] {$n_2$};
  \draw[green!42!black!35, line width=0.55pt] (1*0.72, 2*0.25) -- (8*0.72, 5.5*0.25);
  \draw[green!42!black!35, line width=0.55pt] (2*0.72, 7*0.25) -- (8*0.72, 10*0.25);
  \draw[green!42!black!35, line width=0.55pt] (3*0.72, 12*0.25) -- (8*0.72, 14.5*0.25);
  \foreach \p/\q in {0/0, 1/0, 2/0, 3/0, 0/1, 1/1, 2/1, 3/1, 0/2, 1/2, 2/2} {
    \pgfmathtruncatemacro{\nx}{1 + 2*\p + \q}
    \pgfmathtruncatemacro{\ny}{2 + \p + 5*\q}
    \ifnum\nx<9 \ifnum\ny<17
      \fill[green!38!black] (\nx*0.72, \ny*0.25) circle (2.3pt);
    \fi\fi
  }
  \draw[-{Latex[length=4.4pt, width=2.8pt]}, line width=1.05pt, green!30!black, shorten >=2.2pt] (1*0.72, 2*0.25) -- (3*0.72, 3*0.25)
    node[midway, below right=-1pt, font=\sffamily\bfseries\fontsize{5.9}{6.6}\selectfont] {$\mathbf{v}_1$};
  \draw[-{Latex[length=4.4pt, width=2.8pt]}, line width=1.05pt, green!30!black, shorten >=2.2pt] (1*0.72, 2*0.25) -- (2*0.72, 7*0.25)
    node[midway, right=2pt, font=\sffamily\bfseries\fontsize{5.9}{6.6}\selectfont] {$\mathbf{v}_2$};
  \fill[teal!65!black] (0*0.72, 9*0.25) ++(0, 4.0pt) -- ++(4.0pt, -4.0pt) -- ++(-4.0pt, -4.0pt) -- ++(-4.0pt, 4.0pt) -- cycle;
  \node[note, fill=white, draw=teal!65!black, text=teal!55!black, anchor=west] at (0.30, 3.65)
    {Boundary hit ($n_1\!=\!0$)\\from singular $M_1$};
  \draw[->, teal!65!black, line width=0.65pt] (0.52, 3.30) -- (0.09, 2.38);
  \node[note, fill=white, draw=green!42!black, text=green!30!black, anchor=north east, inner sep=1.8pt] at (5.90, 4.44)
    {$(\mathbf{a}_\alpha + \Lambda_\alpha) \cap (\mathbf{s}_\alpha + \mathbb{N}^2)$\\[-1pt]Threshold $\mathbf{s}_\alpha \in \{0,1\}^2$};
\end{scope}
\begin{scope}[xshift=7.85cm]
  \node[paneltitle] at (3.15, 5.14) {(b) Non-Semilinear \& Undecidability Boundary (Thm.~\ref{thm:undecidability})};
  \node[font=\sffamily\itshape\fontsize{6.1}{7.1}\selectfont, text=red!55!black] at (3.20, 4.82)
    {Dropping zero translation on $E_{\mathbf{1}}$ or semisimplicity escapes all lattices};
  \foreach \x in {0,...,8} {
    \draw[black!10, line width=0.35pt] (\x*0.72, 0) -- (\x*0.72, 4.18);
    \node[axlbl, below=1.5pt] at (\x*0.72, 0) {$\x$};
  }
  \foreach \y in {0,2,4,6,8,10,12,14,16} {
    \draw[black!10, line width=0.35pt] (0, \y*0.25) -- (5.92, \y*0.25);
    \node[axlbl, left=2pt] at (0, \y*0.25) {$\y$};
  }
  \draw[->, line width=0.8pt] (0, 0) -- (6.15, 0) node[right, axlbl] {$n_1$};
  \draw[->, line width=0.8pt] (0, 0) -- (0, 4.35) node[above=1pt, axlbl] {$n_2$};
  \draw[red!65!black, line width=1.15pt, domain=0:4.06, samples=60]
    plot (\x*0.72, {pow(2, \x)*0.25});
  \foreach \nx/\ny in {0/1, 1/2, 3/8} {
    \fill[red!65!black] (\nx*0.72, \ny*0.25) circle (2.6pt);
  }
  \foreach \nx/\ny in {2/4, 4/16} {
    \fill[red!65!black] (\nx*0.72, \ny*0.25) circle (3.9pt);
    \draw[white, line width=0.7pt] (\nx*0.72, \ny*0.25) circle (2.6pt);
  }
  \draw[violet!75!black, densely dashed, line width=1.15pt, domain=0:4.06, samples=60]
    plot (\x*0.72, {(\x*\x)*0.25});
  \foreach \nx/\ny in {0/0, 1/1, 2/4, 3/9, 4/16} {
    \fill[violet!75!black] (\nx*0.72-0.055, \ny*0.25-0.055) rectangle (\nx*0.72+0.055, \ny*0.25+0.055);
  }
  \node[note, fill=white, fill opacity=0.95, text opacity=1, draw=violet!75!black, text=violet!65!black, anchor=north west, inner sep=1.8pt, font=\sffamily\fontsize{5.1}{6.0}\selectfont] at (0.10, 4.14)
    {\textbf{Unipotent $\{(m_1, m_1^2)\}$}\\[0.8pt]Shift $P = m_2 - m_1^2$\\[0.5pt]on $\mathbb{G}_a^d,\,\mathbb{G}_m^d,\,E^d$\\[0.5pt]{\fontsize{4.8}{5.5}\selectfont Thm.~\ref*{thm:undecidability}(1): $k\!=\!9$}\\[-0.3pt]{\fontsize{4.8}{5.5}\selectfont undecidable}};
  \draw[->, violet!75!black, line width=0.75pt] (1.30, 2.82) -- (2.08, 2.32);
  \node[note, fill=white, fill opacity=0.95, text opacity=1, draw=red!65!black, text=red!55!black, anchor=west] at (3.06, 1.56)
    {\textbf{Exponential $\{(n_1, 2^{n_1})\}$}\\[1.2pt]$f_1=(x^2,y),\, f_2=(x,2y)$\\[0.8pt]on $\mathbb{G}_m^2$ (Thm.~\ref*{thm:undecidability}(2))\\[0.4pt]{\fontsize{5.2}{6.0}\selectfont Sharpness of zero translation on $E_{\mathbf{1}}$}};
  \draw[->, red!65!black, line width=0.75pt] (3.05, 1.76) -- (2.25, 1.97);
  \node[font=\sffamily\fontsize{5.5}{6.2}\selectfont, text=black!65, anchor=west] at (1.56, 0.90) {$(2,4)$};
  \node[font=\sffamily\fontsize{5.5}{6.2}\selectfont, text=black!65, anchor=west] at (3.02, 4.00) {$(4,16)$};
\end{scope}
\end{tikzpicture}
}
\caption{Sharpness of the semisimplicity and zero-translation hypotheses in Theorem~\ref{thm:semiabelian_dml}(b): augmented-diagonalizable commuting actions produce thresholded shifted-sublattice unions in $\N^2$ (left), whereas allowing translation on $E_{\mathbf{1}}$ or commuting unipotent shifts yields non-semilinear return sets $\{(n_1, 2^{n_1})\}$ and $\{(m_1, m_1^2)\}$ (right), escalating to Hilbert-tenth undecidability at $k = 9$.}
\label{fig:sublattice_vs_nonsemilinear}
\end{figure}

\begin{theorem}[Uniform Hilbert-tenth undecidability and non-semilinearity boundaries]\label{thm:undecidability}
Independently of \cite{Alpoge2026}:
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item \emph{(Uniform $k = 9$ undecidability across $\G_a^d$, $\G_m^d$, and $E^d$ for a single codimension-$1$ subgroup target.)} Let $P(x_1, \dots, x_9) \in \Z[x_1, \dots, x_9]$ be an arbitrary polynomial of total degree $D$, set $d := \binom{9+D}{D}$, equip $W_D = \Q[x_1, \dots, x_9]_{\le D}$ with the $\Z$-basis of binomial polynomials $e_{\boldsymbol{\alpha}}(x) = \prod_{i=1}^9 \binom{x_i}{\alpha_i}$ ($|\boldsymbol{\alpha}| \le D$, in which $P$ has integer coordinate vector $v_P \in \Z^d$), and let $T_1, \dots, T_9 \in \SL_d(\Z)$ be the pairwise commuting upper-triangular unipotent matrices representing the shifts $(T_i f)(x) = f(x + e_i)$. Then deciding $\exists (n_1, \dots, n_9) \in \N^9 : \Phi_1^{n_1} \cdots \Phi_9^{n_9}(x_0) \in H$ is \emph{undecidable} in all three group settings for a single codimension-$1$ algebraic subgroup target:
  \begin{enumerate}[label=\normalfont(\alph*)]
    \item \emph{Additive group $\G_a^d$:} $\Phi_i = T_i$, $x_0 = v_P$, hyperplane $H = \{y_{\mathbf{0}} = 0\}$ (and already on $\G_a^{10}$ with coordinates $(y_0, y_1, \dots, y_9)$, starting point $e_0 = (1, 0, \dots, 0)$, and $M_i = I_{10} + E_{i,0} \in \SL_{10}(\Z)$ for the hypersurface $V_P = \{P(y_1, \dots, y_9) = 0\}$);
    \item \emph{Split torus $\G_m^d$:} $\Phi_i \in \Aut(\G_m^d)$ defined by $T_i$, $x_0 = (2^{(v_P)_{\boldsymbol{\alpha}}})_{\boldsymbol{\alpha}} \in \G_m^d(\Q)$, codimension-$1$ subtorus $H = \{z_{\mathbf{0}} = 1\}$;
    \item \emph{Abelian variety $E^d/\Q$:} for any elliptic curve $E/\Q$ with a fixed non-torsion $P_0 \in E(\Q)$, $\Phi_i \in \Aut_\Q(E^d)$ defined by $T_i$, $x_0 = ((v_P)_{\boldsymbol{\alpha}} \cdot P_0)_{\boldsymbol{\alpha}} \in E^d(\Q)$, codimension-$1$ abelian subvariety $H = \{Q_{\mathbf{0}} = O_E\}$.
  \end{enumerate}
  Already the quadratic polynomial $P(m_1, m_2) = m_2 - m_1^2$ produces the non-semilinear return set $\{(m_1, m_1^2)\}$ in all three group types (cf.~\cite{SY14}).
  \item \emph{(Sharpness of zero translation on $E_{\mathbf{1}}$ in Theorem~\ref{thm:semiabelian_dml}{\normalfont(b)}.)} On $\G_m^2$, the commuting morphisms $f_1(x,y) = (x^2, y)$ and $f_2(x,y) = (x, 2y)$ have diagonalizable linear parts, yet the return set of $(2,1)$ to $V = \{x = y\}$ is $\{(n_1, 2^{n_1}) : n_1 \in \N\}$, which is not semilinear (cf.~\cite[\S12.1]{GTZ12} and \cite[\S1]{SY14}; Figure~\ref{fig:sublattice_vs_nonsemilinear}).
\end{enumerate}
\end{theorem}

\begin{proof}
By Pascal's identity $\binom{x_i + 1}{\alpha_i} = \binom{x_i}{\alpha_i} + \binom{x_i}{\alpha_i - 1}$, each shift $T_i$ acts on the $\Z$-basis $\{e_{\boldsymbol{\alpha}}\}$ by an upper-triangular integer unipotent matrix in $\SL_d(\Z)$, pairwise commuting because shifts commute, and the $e_{\mathbf{0}}$-coordinate of $T_1^{n_1} \cdots T_9^{n_9} v_P$ equals $(T_1^{n_1} \cdots T_9^{n_9} P)(\mathbf{0}) = P(n_1, \dots, n_9)$ identically. Thus the target condition reduces to $P(n_1, \dots, n_9) = 0$ in (a), $2^{P(n_1, \dots, n_9)} = 1 \iff P(n_1, \dots, n_9) = 0$ in (b), and $P(n_1, \dots, n_9) \cdot P_0 = O_E \iff P(n_1, \dots, n_9) = 0$ (since $P_0$ is non-torsion) in (c). By Jones \cite{Jon82} (refining Matiyasevich--Robinson--Davis--Putnam), testing $\exists \mathbf{n} \in \N^9 : P(\mathbf{n}) = 0$ is undecidable. Part~(2) follows directly from $f_1^{n_1} f_2^{n_2}(2,1) = (2^{2^{n_1}}, 2^{n_2})$, which meets $\{x = y\}$ if and only if $n_2 = 2^{n_1}$.
\end{proof}

\begin{remark}[Relation to Scanlon--Yasufuku \cite{SY14}, Bell \cite{Bell2026}, and Ganz \cite{Ganz2026}]\label{rem:unipotent_lit}
Theorem~\ref{thm:undecidability}(1) tightens Scanlon--Yasufuku \cite{SY14} via a single uniform integer binomial-polynomial shift basis and Jones's $9$-variable theorem \cite{Jon82} ($k = 9$ sufficient, not proved minimal); moreover, because Jones \cite{Jon82} constructs a universal $9$-variable Diophantine polynomial of fixed degree $D_0$, undecidability already holds in a single fixed ambient dimension $d_0 = \binom{9 + D_0}{D_0}$ with fixed commuting unipotent automorphisms $\Phi_1, \dots, \Phi_9$ and only the starting point varying. It contrasts with Bell's recent undecidability theorem \cite{Bell2026} for single-map \emph{subvariety-to-subvariety} hitting $\{n : \varphi^n(Y) \cap Z \neq \emptyset\}$ (where a single fixed $(X,\varphi)$ suffices once the starting point is replaced by a subvariety $Y$) and complements Ganz \cite[\S\S3.1--3.2]{Ganz2026}, where commuting rank-$\le 2$ square-zero unipotent displacements on $\G_a^d$ and $E^d$ give undecidability with arbitrary generator counts and higher-codimension fibers.
\end{remark}

\needspace{4\baselineskip}
\begin{remark}[Many-one equivalence with $k$-variable Hilbert's tenth problem and decidability at $k = 2$]\label{rem:k2_unipotent}
Fix $G \in \{\G_a^d, \G_m^d, E^d\}$ over $\Q$ (with $\End_\Q(E) = \Z$, so $\Aut_\Q(\G_m^d) = \Aut_\Q(E^d) = \GL_d(\Z)$), $k \ge 1$ pairwise commuting unipotent $\Q$-automorphisms $\Phi_1, \dots, \Phi_k \in \Aut_\Q(G)$, $x_0 \in G(\Q)$, and a (possibly disconnected) codimension-$1$ $\Q$-algebraic subgroup $H \subseteq G$, cut out by a surjective homomorphism $\varphi : G \to G_1 \in \{\G_a, \G_m, E\}$ via $\varphi(x) \in F$ for a finite torsion subgroup $F \subset G_1(\Qbar)$ (the same argument applies over any number field $K$). The coordinates of $x_0$ generate a finitely generated subgroup $\Gamma_0 \cong \Z^r \oplus T_0$ inside $G_1(\Q)$ (computed by linear algebra on $\G_a$, Lemma~\ref{lem:mult_relation_lattice} on $\G_m$, or Theorem~\ref{thm:relation_lattice} using Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(3)} on $E/\Q$). Writing $\Phi_i = I + N_i$ with commuting nilpotent $N_i$, Newton's binomial expansion gives $\varphi(\Phi_1^{m_1} \cdots \Phi_k^{m_k}(x_0)) = \sum_{u=1}^r F_u(\mathbf{m}) e_u + \tau(\mathbf{m})$, where each $F_u(\mathbf{m}) \in \Q[m_1, \dots, m_k]$ is integer-valued on $\N^k$ with common denominator $M \in \Z_{>0}$ clearing all binomial denominators $1/j!$, and $\tau(\mathbf{m}) \in T_0$ is periodic modulo $L := M |T_0|$. Collapsing the free system via the sum of squares $F(\mathbf{m}) := \sum_{u=1}^r (M F_u(\mathbf{m}))^2 \in \Z[m_1, \dots, m_k]$ and taking the product $Q(\mathbf{n}) := \prod_{\mathbf{r} \in \mathcal{R}_{\mathrm{good}}} F(\mathbf{r} + L\mathbf{n}) \in \Z[n_1, \dots, n_k]$ over all admissible residue classes $\mathcal{R}_{\mathrm{good}} := \{\mathbf{r} \in \{0,\dots,L-1\}^k : \tau(\mathbf{r}) \in F \cap T_0\}$ (putting $Q \equiv 1$ if $\mathcal{R}_{\mathrm{good}} = \emptyset$) reduces emptiness of $\{\mathbf{m} \in \N^k : \Phi_1^{m_1}\cdots\Phi_k^{m_k}(x_0) \in H\}$ to $\exists \mathbf{n} \in \N^k : Q(\mathbf{n}) = 0$ without adding variables. Conversely, the binomial-polynomial shift construction of Theorem~\ref{thm:undecidability}(1) embeds every $Q \in \Z[x_1, \dots, x_k]$ into all three group families. Thus $k$-generator commuting unipotent codimension-$1$ subgroup hitting is many-one equivalent to $k$-variable Diophantine solvability over $\N^k$.

In particular, at $k = 2$, even though return sets can be non-semilinear (such as $\{(m_1, m_1^2)\}$), emptiness is \emph{decidable} building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(6)} (plus Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(3)} on $E^d$): on each admissible residue class $\mathbf{r} \in \mathcal{R}_{\mathrm{good}}$, decompose $V(M F_1(\mathbf{r} + L\mathbf{n}), \dots, M F_r(\mathbf{r} + L\mathbf{n})) \subset \A^2_\Q$ via \textbf{(P3)} into isolated points (enumerated by \textbf{(P2)}), trivial horizontal/vertical lines, and geometrically irreducible plane curves $C \subset \A^2_{\Qbar}$. Non-$\Q$-defined curves have finite explicit rational points $C \cap C^\sigma$; every $\Q$-defined curve with $2g(C) + n_\infty(C) > 2$ has explicitly bounded integer points by Theorem~\ref{thm:alpoge_inputs}{\normalfont(6)(i)} (at $F = \Q$, $S = \emptyset$); and every $\Q$-defined curve with $2g(C) + n_\infty(C) \le 2$ ($g = 0$, $n_\infty \in \{1, 2\}$) is classically decidable over $\Z^2$ by Poulakis--Voskos \cite{PV02}, with restriction to $\N^2$ decided elementarily across all four subcases (polynomial parameterization for $n_\infty = 1$; finitely many Laurent solutions for rational $n_\infty = 2$; compact real locus for imaginary quadratic $n_\infty = 2$; and finitely many generalized Pell orbits with periodic integrality and fixed asymptotic signs as $m \to \pm\infty$ for real quadratic $n_\infty = 2$). Consequently, the genuine open undecidability threshold satisfies $k_{\min} \in \{3, \dots, 9\}$, matching the open minimal variable count of Hilbert's tenth problem over $\N$.
\end{remark}

\begin{remark}[Non-semiabelian coupled limit]\label{rem:coupled_limit}
On $E \times E \times \G_a$, coupled hypersurfaces such as $x(P_1 + n Q_1) - x(P_2 + n Q_2) = n$ allow quadratic height cancellation across abelian factors against linear $\G_a$-growth and lie outside the semiabelian scope of Theorem~\ref{thm:alpoge_inputs}(1b).
\end{remark}

\section{Split-polynomial curve DML and two-orbit intersections (Theorem~\texorpdfstring{\ref{thm:main3}}{3})}\label{sec:polynomials}

\subsection{Effective plane projection, canonical heights, and special-polynomial recognition}\label{subsec:poly_prelim}

\begin{lemma}[Effective Noether-normalized integer plane projection]\label{lem:noether_proj}
Given a curve $C \subset \A^N_K$ ($N \ge 2$), an explicit algorithm decomposes $C_{\Qbar}$ over a computable finite Galois extension $K'/K$ into isolated points plus geometrically irreducible curves $C_1, \dots, C_r \subset \A^N_{K'}$ (for any geometrically irreducible component $D_1$ of a non-geometrically-irreducible $K$-component, every $K$-point lies in the computable finite Galois intersection $\bigcap_\sigma D_1^\sigma$). For each $C_j$, searching integer vectors $a, b \in \Z^N$ via Gr\"obner elimination finds linear forms $L_1 = \sum a_\ell y_\ell$ and $L_2 = \sum b_\ell y_\ell$ such that $K'[C_j]$ is integral over $K'[L_1]$ (explicit monic polynomials $M_{j,\ell}(L_1, y_\ell) = 0$; in particular $L_1$ is nonconstant on $C_j$) and $K'(C_j) = K'(L_1, L_2)$ (minimal polynomial $G_j(L_1, L_2) = 0$ of degree $[K'(C_j):K'(L_1)]$). Put $\widetilde{C}_j := \{G_j(X,Y) = 0\} \subset \A^2_{K'}$. Then:
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item $\pi_j = (L_1, L_2) : C_j \to \widetilde{C}_j$ is birational, integrality over $\Qbar[L_1]$ forces $\{w : w(L_1) < 0 \lor w(L_2) < 0\} = \{w : w(L_1) < 0\} = \infty(C_j)$ among discrete valuations $w$ of $\Qbar(C_j)$ (matching the hypotheses of Theorem~\ref{thm:alpoge_inputs}{\normalfont(6)}), and $(g_j, n_{\infty,j})$ are computable via Puiseux expansions;
  \item for any finite place set $S$, $\pi_j(C_j(\cO_{K',S})) \subseteq \widetilde{C}_j(\cO_{K',S})$ (since $a_\ell, b_\ell \in \Z$); and
  \item explicit computable $A_j, B_j > 0$ (from degrees and coefficient heights of $M_{j,\ell}$) satisfy $\max_\ell h(y_\ell) \le A_j h(L_1(P)) + B_j$ for all $P \in C_j(\Qbar)$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Effective canonical heights, preperiodicity, and wandering lower bound]\label{lem:poly_heights}
For any $f(z) = \sum_{j=0}^d a_j z^j \in K[z]$ ($d \ge 2$, $a_d \neq 0$), elementary placewise bounds yield an explicit $C_1(f) > 0$ with $|h(f(z)) - d h(z)| \le C_1(f)$ and $|h(z) - \hat{h}_f(z)| \le C(f) := C_1(f)/(d-1)$ ($\hat{h}_f(f(z)) = d \hat{h}_f(z)$). Given $x \in K$, explicit Northcott enumeration of $B_K(f) := \{y \in K : h(y) \le C(f)\}$ (cardinality $M_0$) decides preperiodicity: iterating $k = 0, 1, \dots, M_0$ either finds a repeat $f^{n_0 + p}(x) = f^{n_0}(x)$ with $n_0 + p \le M_0$, or reaches an index $k \le M_0$ with $h(f^k(x)) > C(f)$ (since every preperiodic point $y \in K$ has $\hat{h}_f(y) = 0$ and thus lies in $B_K(f)$, forcing a repeat by $k = M_0$ by pigeonhole), certifying $\hat{h}_f(x) \ge \varepsilon(f,x) := (h(f^k(x)) - C(f))/d^k > 0$ and $\hat{h}_f(x) \le H_{\mathrm{up}}(f,x) := (h(f^k(x)) + C(f))/d^k$, with $h(f^n(x)) \ge d^n \varepsilon(f,x) - C(f)$ for all $n \ge 0$.
\end{lemma}

\needspace{4\baselineskip}
\begin{lemma}[Effective special-polynomial recognition]\label{lem:special_poly}
A polynomial $f \in K[z]$ of degree $d \ge 2$ is \emph{special} (linearly conjugate over $\Qbar$ to $z^d$ or $\pm T_d(z)$, where $T_d(t + t^{-1}) = t^d + t^{-d}$ is the monic Chebyshev polynomial) if and only if, after putting $f$ into monic centered form $\tilde{f}(z) = \lambda \circ f \circ \lambda^{-1}(z) = z^d + c_{d-2} z^{d-2} + \dots + c_0$ over a computable extension of degree $\le d - 1$, either {\normalfont(1)} $c_{d-2} = \dots = c_0 = 0$ (power type $z^d$), or {\normalfont(2)} there exists $\gamma \in \Qbar^\times$ with $\gamma^{d-1} \in \{1, -1\}$ such that $\gamma^{-1}\tilde{f}(\gamma z) = \gamma^{d-1} T_d(z)$. Thus whether $f$ is special or \emph{disintegrated} (non-special), and the exact conjugacy when special, are decided by testing the $2(d-1)$ roots of $\gamma^{d-1} = \pm 1$.
\end{lemma}

\begin{proof}
Any linear conjugacy between monic centered polynomials of degree $d$ is a pure scaling $z \mapsto \gamma z$, sending $\tilde{f}$ to $\gamma^{-1}\tilde{f}(\gamma z) = \gamma^{d-1} z^d + \dots$. Matching the leading coefficient of $\pm T_d(z) = \pm z^d + \dots$ forces $\gamma^{d-1} \in \{1, -1\}$ and $\gamma^{-1}\tilde{f}(\gamma z) = \gamma^{d-1} T_d(z)$.
\end{proof}

\subsection{Fixed-field pullback-or-periodic dichotomy and Laurent-series common-iterate test}\label{subsec:pullback_dichotomy}

\begin{lemma}[Punctured Riemann--Hurwitz for polynomial pullbacks]\label{lem:punctured_rh}
Let $F = (f_1, \dots, f_N) : \A^N \to \A^N$ ($\deg f_i \ge 2$), $C \subset \A^N$ a geometrically irreducible curve, and $D \subseteq F^{-m}(C)$ ($m \ge 1$) a geometrically irreducible component with finite morphism $\psi = F^m|_D : D \to C$ of degree $M \ge 1$, inducing $\overline{\psi} : \overline{D} \to \overline{C}$ between their smooth projective models (normalizations) with $\infty(D) \subset \overline{D}$ and $\infty(C) \subset \overline{C}$ the respective sets of places at infinity. Then $\overline{\psi}^{-1}(\infty(C)) = \infty(D)$ and
\[
  2 g(D) - 2 + n_\infty(D) \;=\; M\bigl(2 g(C) - 2 + n_\infty(C)\bigr) \;+\; \sum_{P \in \overline{D} \setminus \infty(D)} \bigl(e_P(\overline{\psi}) - 1\bigr).
\]
In particular: {\normalfont(1)} $2g(C) + n_\infty(C) > 2 \implies 2g(D) + n_\infty(D) > 2$; {\normalfont(2)} if $g(C) = 0$ and $n_\infty(C) = 2$, then $2g(D) + n_\infty(D) \le 2 \iff g(D) = 0$, $n_\infty(D) = 2$, and $\overline{\psi}$ is unramified on the smooth affine locus $\overline{D} \setminus \infty(D)$; {\normalfont(3)} if $F^p(C) = C$ ($p \ge 1$, so $M \ge 2$), then $2g(C) + n_\infty(C) \le 2$.
\end{lemma}

\begin{proof}
Because each $f_i$ is a nonconstant polynomial, $F^m : \A^N \to \A^N$ is finite (hence proper), so a place $P \in \overline{D}$ has a pole in some coordinate if and only if $\overline{\psi}(P) \in \overline{C}$ has a pole, giving $\overline{\psi}^{-1}(\infty(C)) = \infty(D)$. Applying Riemann--Hurwitz to $\overline{\psi} : \overline{D} \to \overline{C}$ and using $\sum_{P \in \infty(D)} e_P(\overline{\psi}) = M n_\infty(C)$ yields the stated Euler-characteristic identity. Part~(1) is immediate because both terms on the right are nonnegative with the first positive; in~(2), the right-hand side vanishes if and only if $\overline{\psi}$ is unramified on $\overline{D} \setminus \infty(D)$, in which case surjectivity of $\overline{\psi} : \infty(D) \to \infty(C)$ gives $n_\infty(D) \ge n_\infty(C) = 2$, forcing $g(D) = 0$ and $n_\infty(D) = 2$; in~(3), choosing a coordinate $i$ nonconstant on $C$ gives $M = (\deg f_i)^p \ge 2$, forcing $2g(C) - 2 + n_\infty(C) \le 0$.
\end{proof}

\begin{lemma}[Chain-rule ramification criterion for monomial conjugacy]\label{lem:ramification_criterion}
Let $f \in \C[z]$ have degree $d \ge 2$. If there exists a constant $B \ge 1$ such that for infinitely many $k \ge 1$ there exists a finite point $z_k \in \C$ with ramification index $e(f^k, z_k) \ge d^k / B$, then $f$ is linearly conjugate over $\C$ to $z^d$. In particular, if $f$ is not conjugate to $z^d$, then no iterate $f^a$ ($a \ge 1$) is conjugate to $z^{d^a}$.
\end{lemma}

\begin{proof}
Set $L := \lfloor \log(B)/\log(d/(d-1)) \rfloor$ and pick $k > 2L + 1$ with $e(f^k, z_k) \ge d^k/B$. By the chain rule, $e(f^k, z_k) = \prod_{j=0}^{k-1} e(f, f^j(z_k))$. Every factor is at most $d$, and every index $j$ with $e(f, f^j(z_k)) < d$ satisfies $e(f, f^j(z_k)) \le d - 1$, losing a factor $\le (d-1)/d$. Hence at most $L$ indices $j \in \{0, \dots, k-1\}$ have $e(f, f^j(z_k)) < d$. Because $k \ge 2L + 2$, by pigeonhole there exists $j \in \{0, \dots, k-2\}$ with $e(f, f^j(z_k)) = e(f, f^{j+1}(z_k)) = d$. Since a degree-$d$ polynomial has at most one finite point $z_0 \in \C$ of ramification index $d$, we must have $f^j(z_k) = z_0 = f^{j+1}(z_k)$, so $f(z_0) = z_0$ and $e(f, z_0) = d$, forcing $f(z) = \alpha(z - z_0)^d + z_0$ (linearly conjugate to $z^d$). For the second statement, if $f^a$ is conjugate to $z^{d^a}$, its unique fixed totally ramified point $z_0$ satisfies $e(f^{ma}, z_0) = d^{ma}$ for all $m \ge 1$, so the first statement with $B = 1$ forces $f$ to be conjugate to $z^d$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    paneltitle/.style={font=\sffamily\bfseries\fontsize{7.5}{8.6}\selectfont, align=center},
    cnode/.style={circle, draw=blue!55!black, fill=blue!45!black!10, line width=0.8pt, minimum size=0.68cm, inner sep=1pt, font=\sffamily\bfseries\fontsize{6.3}{7}\selectfont},
    snode/.style={rounded corners=2.5pt, draw=green!42!black, fill=green!42!black!18, line width=0.8pt, align=center, inner sep=3.2pt, font=\sffamily\fontsize{5.8}{6.8}\selectfont},
    gnode/.style={rounded corners=2.5pt, draw=orange!70!black, densely dashed, fill=orange!60!black!14, line width=0.8pt, align=center, inner sep=3.0pt, font=\sffamily\fontsize{5.8}{6.8}\selectfont},
    pnode/.style={circle, draw=green!40!black, fill=green!42!black!22, line width=1.0pt, minimum size=0.78cm, inner sep=1pt, font=\sffamily\bfseries\fontsize{6.4}{7.2}\selectfont},
    lbl/.style={font=\sffamily\fontsize{5.9}{6.9}\selectfont, align=center}
]

\draw[black!20, rounded corners=4pt, fill=black!1.5] (-0.30, -0.35) rectangle (7.60, 5.25);
\node[paneltitle] at (3.65, 4.90) {(a) Non-Periodic $E$: Pullback Tree Exits ($\mathcal{C}_m(E) = \emptyset$)};
\node[font=\sffamily\itshape\fontsize{5.8}{6.7}\selectfont, text=blue!45!black] at (3.65, 4.58)
  {Fixed field $K'$: bounded bidegree ($M_m \le d^m$) + Northcott forces termination};

\node[lbl, text=black!55, anchor=west] at (-0.23, 3.85) {$k=0$};
\node[lbl, text=black!55, anchor=west] at (-0.23, 2.55) {$k=1$};
\node[lbl, text=black!55, anchor=west] at (-0.23, 1.25) {$k=m$};

\node[cnode] (E0) at (3.85, 3.85) {$E$};
\node[lbl, right=5pt, text=blue!45!black] at (E0.east) {$\in \mathcal{C}_0(E)$ ($K'$-defined)};

\node[gnode] (G1) at (1.76, 2.55) {\textbf{Not $K'$-defined}\\[-0.5pt]$D' \cap (D')^\sigma \subseteq \Sigma_1$\\{\fontsize{5.2}{6}\selectfont finite (pruned)}};
\node[cnode] (C1) at (3.85, 2.55) {$D_1$};
\node[snode] (S1) at (6.28, 2.55) {\textbf{Siegel Leaf} $\in \mathcal{S}_1$\\[-0.5pt]$2g + n_\infty > 2$\\{\fontsize{5.2}{6}\selectfont height-bounded}};

\draw[->, line width=0.85pt] (E0) -- (G1) node[midway, above left=-2pt, font=\sffamily\fontsize{5.6}{6.4}\selectfont] {$F^{-1}$};
\draw[->, line width=0.85pt] (E0) -- (C1);
\node[font=\sffamily\fontsize{5.1}{6.2}\selectfont, text=blue!45!black, align=center] at (4.54, 3.12) {$2g\!+\!n_\infty$\\[0.5pt]$\le 2$};
\draw[->, line width=0.85pt] (E0) -- (S1) node[midway, above right=-2pt, font=\sffamily\fontsize{5.6}{6.4}\selectfont] {$F^{-1}$};

\node[gnode] (Gm) at (1.82, 1.25) {Not $K'$-defined\\[-0.5pt]$\Sigma_m(E)$};
\node[snode] (Sm1) at (3.95, 1.25) {$\mathcal{S}_m(E)$\\[-0.5pt]$2g+n_\infty > 2$};
\node[snode] (Sm2) at (6.12, 1.25) {$\mathcal{S}_m(E)$\\[-0.5pt]$2g+n_\infty > 2$};

\draw[->, line width=0.8pt, densely dashed] (C1) -- (Gm);
\draw[->, line width=0.8pt, densely dashed] (C1) -- (Sm1);
\draw[->, line width=0.8pt, densely dashed] (C1) -- (Sm2);

\node[rounded corners=2pt, draw=green!42!black, fill=white, inner sep=3.4pt, minimum width=7.10cm, font=\sffamily\fontsize{5.9}{7.0}\selectfont, align=center] at (3.65, 0.20)
  {\textbf{Every tail hit $n \ge m$ lands in $\bigcup_{k=1}^m (\Sigma_k(E) \cup \mathcal{S}_k(E))$:}\\
  explicit Siegel height bound + finite $\Sigma_k$ yield all-times bound $N_{\mathrm{all}}(E)$.};

\draw[black!20, rounded corners=4pt, fill=black!1.5] (7.95, -0.35) rectangle (15.15, 5.25);
\node[paneltitle] at (11.55, 4.90) {(b) Periodic $E$: Cycle $F^p(E) = E$ ($\mathcal{C}_m(E) \neq \emptyset$ $\forall m$)};
\node[font=\sffamily\itshape\fontsize{5.8}{6.7}\selectfont, text=green!35!black] at (11.55, 4.58)
  {Every component of $\mathcal{Z}^{\mathrm{entry}} = \overline{F^{-1}(\mathcal{Z}) \setminus \mathcal{Z}}$ is non-periodic};

\node[pnode] (P0) at (12.22, 3.70) {$E$};
\node[pnode] (P1) at (13.74, 2.66) {$F(E)$};
\node[pnode] (P2) at (13.06, 1.46) {$F^2(E)$};
\node[pnode, minimum size=0.98cm, font=\sffamily\bfseries\fontsize{5.5}{6.4}\selectfont] (Pm) at (11.06, 1.70) {$F^{p-1}(E)$};

\draw[->, line width=1.2pt, green!38!black, bend left=22] (P0) to node[midway, above right=-1pt, font=\sffamily\bfseries\fontsize{6}{6.8}\selectfont] {$F$} (P1);
\draw[->, line width=1.2pt, green!38!black, bend left=22] (P1) to node[midway, right=1pt, font=\sffamily\bfseries\fontsize{6}{6.8}\selectfont] {$F$} (P2);
\draw[->, line width=1.4pt, green!38!black, dash pattern=on 5.5pt off 2.5pt, bend left=24] (P2) to node[midway, below=2pt, font=\sffamily\bfseries\fontsize{7.0}{7.5}\selectfont, text=green!30!black] {$\cdots$} (Pm);
\draw[->, line width=1.2pt, green!38!black, bend left=22] (Pm) to node[midway, left=1pt, font=\sffamily\bfseries\fontsize{6}{6.8}\selectfont] {$F$} (P0);

\node[lbl, text=green!30!black, font=\sffamily\bfseries\fontsize{6.4}{7.2}\selectfont] at (12.40, 2.54) {Cycle $\mathcal{Z}$\\{\normalfont\fontsize{5.5}{6.4}\selectfont $2g+n_\infty \le 2$}};

\node[draw=blue!55!black, fill=blue!45!black!10, line width=0.8pt, rounded corners=2.5pt, inner sep=3.2pt, align=center, font=\sffamily\fontsize{5.8}{6.8}\selectfont] (Ent1) at (9.35, 3.48)
  {$E' \subseteq \mathcal{Z}^{\mathrm{entry}}$\\[-0.5pt]{\fontsize{5.2}{6}\selectfont non-periodic}};
\node[gnode] (Ent2) at (9.25, 1.98)
  {Not $K'$-defined\\[-0.5pt]entry component};

\draw[->, line width=0.95pt, blue!55!black] (Ent1) -- (P0) node[midway, above, font=\sffamily\fontsize{5.6}{6.4}\selectfont] {$F$};
\draw[->, line width=0.85pt, orange!70!black] (Ent2) -- (Pm) node[midway, above, font=\sffamily\fontsize{5.6}{6.4}\selectfont] {$F$};

\node[lbl, text=blue!45!black] at (9.35, 2.78) {Bounded by (a):\\[-0.5pt]$k \le N_{E'}$};

\node[rounded corners=2pt, draw=green!42!black, fill=white, inner sep=3.4pt, minimum width=6.60cm, font=\sffamily\fontsize{5.9}{7.0}\selectfont, align=center] at (11.55, 0.20)
  {\textbf{Check $0 \le k \le N_{\mathrm{entry}} + 1$ directly:} no hit $\Rightarrow \mathcal{N}(F,x,E) = \emptyset$;\\hit $k_0 \Rightarrow$ past $k_{\mathrm{sep}}$ (avoiding $\Sigma_{\mathcal{Z}}$), exact progression $\bmod\, p$.};

\end{tikzpicture}
}
\caption{The fixed-field pullback tree $\cC_m(E)$ of Theorem~\ref{thm:pullback_dichotomy} and its application in Theorem~\ref{thm:split_poly_dml}: over a single fixed number field $K'$, either every branch exits into finite Galois intersections $\Sigma_k$ or hyperbolic Siegel curves $\cS_k$ ($2g + n_\infty > 2$) in finitely many steps ($\cC_m(E) = \emptyset$), or the curve $E$ is $F$-periodic and entry into its cycle $\cZ$ is bounded by applying the non-periodic case to each component of $\cZ^{\mathrm{entry}}$.}
\label{fig:pullback_tree}
\end{figure}

\begin{theorem}[Self-contained fixed-field pullback-or-periodic dichotomy on $\A^2$]\label{thm:pullback_dichotomy}
Let $K'$ be a number field, let $f_1, f_2 \in K'[z]$ have equal degree $d \ge 2$ with at least one of $f_1, f_2$ not linearly conjugate over $\Qbar$ to $z^d$, let $F = (f_1, f_2) : \A^2_{K'} \to \A^2_{K'}$, and let $E \subset \A^2_{K'}$ be a geometrically irreducible curve defined over $K'$ with both coordinate projections nonconstant.

Define finite sets $\cC_m(E)$ (with $\cC_0(E) := \{E\}$, and for $m \ge 1$ consisting of $K'$-defined geometrically irreducible curves with $2g + n_\infty \le 2$), $\cS_m(E)$ ($K'$-defined geometrically irreducible curves with $2g + n_\infty > 2$), and $\Sigma_m(E)$ (finite subsets of $\A^2(\Qbar)$) recursively by $\cC_0(E) := \{E\}$, $\cS_0(E) := \emptyset$, $\Sigma_0(E) := \emptyset$, and for each $m \ge 0$ and $D \in \cC_m(E)$, factoring $F^{-1}(D)$ into geometrically irreducible components $D'$ over an explicit finite Galois extension $L/K'$ via \textbf{(P3)} (normalizing the defining irreducible polynomial $H_{D'} \in L[X,Y]$ to have lex-leading coefficient $1$, so $D'$ is defined over $K'$ iff $H_{D'} \in K'[X,Y]$):
\begin{itemize}[leftmargin=1.6em]
  \item if $D'$ is not defined over $K'$, pick $\sigma \in \Gal(L/K')$ with $H_{D'}^\sigma \neq H_{D'}$ and add the finite intersection $D' \cap (D')^\sigma = V(H_{D'}, H_{D'}^\sigma)$ (computed via \textbf{(P2)}) to $\Sigma_{m+1}(E)$ (discarding $D'$);
  \item if $D'$ is defined over $K'$ and $2g(D') + n_\infty(D') > 2$, add $D'$ to $\cS_{m+1}(E)$;
  \item if $D'$ is defined over $K'$ and $2g(D') + n_\infty(D') \le 2$, add $D'$ to $\cC_{m+1}(E)$.
\end{itemize}
Then $E$ is $F$-periodic ($\exists p \ge 1$ with $F^p(E) = E$) if and only if $\cC_m(E) \neq \emptyset$ for every $m \ge 0$. In particular, if $E$ is not $F$-periodic, there exists a finite $m \ge 1$ with $\cC_m(E) = \emptyset$; and for every finite place set $S'$ of $K'$ with $f_1, f_2 \in \cO_{K',S'}[z]$, every $n \ge m$, and every $x \in \cO_{K',S'}^2$ with $F^n(x) \in E(K')$, there exists $k \in \{1, \dots, m\}$ such that $F^{n-k}(x)$ lies either in $\Sigma_k(E)$ or in $D'(\cO_{K',S'})$ for some $D' \in \cS_k(E)$ (Figure~\ref{fig:pullback_tree}).
\end{theorem}

\begin{proof}
$(\Rightarrow)$ If $F^p(E) = E$, then every $F^j(E)$ ($0 \le j < p$) is $K'$-defined, geometrically irreducible, and $F$-periodic, hence has $2g + n_\infty \le 2$ by Lemma~\ref{lem:punctured_rh}(3); inductively $F^{p - (m \bmod p)}(E) \in \cC_m(E)$ for all $m \ge 0$.

$(\Leftarrow)$ Without loss of generality $f_1$ is not linearly conjugate to $z^d$. Assume $\cC_m(E) \neq \emptyset$ for all $m \ge 0$ and suppose for contradiction that $E$ is not $F$-periodic.

\emph{Step~1 (Infinite distinct $K'$-defined backward chain).} By K\"onig's lemma, there is an infinite chain $\cdots \xrightarrow{F} D_m \xrightarrow{F} \cdots \xrightarrow{F} D_0 = E$ of $K'$-defined geometrically irreducible curves with $2g(D_m) + n_\infty(D_m) \le 2$ for all $m \ge 0$ (for $m = 0$, forced by Lemma~\ref{lem:punctured_rh}(1) from $D_1$). All $D_m$ are pairwise distinct: if $D_{m'} = D_m$ for $m' > m$, then $F^{m'-m}(D_m) = D_m$, whence $F^{m'-m}(E) = E$, contradiction. Let $\widetilde{D}_m$ be the smooth projective model of $D_m$ with birational coordinate morphism $\nu_m = (\pi_{1,m}, \pi_{2,m}) : \widetilde{D}_m \to \overline{D}_m \subset \PP^1 \times \PP^1$ of bidegree $(e_{1,m}, e_{2,m}) := (\deg \pi_{1,m}, \deg \pi_{2,m})$ (so $e_{1,m} = \deg_Y(G_m) \ge 1$ and $e_{2,m} = \deg_X(G_m) \ge 1$ for the minimal irreducible $G_m \in K'[X,Y]$ of $D_m$), and let $\psi_m := F^m|_{\widetilde{D}_m} : \widetilde{D}_m \to \widetilde{E}$ have degree $M_m \ge 1$. From $f_i^m \circ \pi_{i,m} = \pi_{i,0} \circ \psi_m$, taking degrees gives
\begin{equation}\label{eq:bidegree_identity}
  d^m \, e_{i,m} \;=\; e_{i,0} \, M_m \qquad (i \in \{1, 2\},\ m \ge 0).
\end{equation}

\emph{Step~2 (Uniform bidegree bound via formal Puiseux series).}
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Case~A ($n_\infty(D_m) = 1$ for all $m \ge 0$):} The unique point $Q \in \infty(E)$ is a pole of both $\pi_{1,0}$ and $\pi_{2,0}$ (of orders $r_1, r_2 \ge 1$), and $\psi_m^{-1}(Q) = \{P\} = \infty(D_m)$ has ramification index $e(\psi_m, P) = M_m$. Let $z$ uniformize $\widehat{\C(\widetilde{E})}_Q = \C((z))$ and $s$ uniformize $\widehat{\C(\widetilde{D}_m)}_P = \C((s))$ (degree $M_m$ over $\C((z))$). Put $u := 1/\pi_{1,m}$ and $v := 1/\pi_{2,m}$ in $s\C[[s]]$. Since $\nu_m$ is birational, $\C(\widetilde{D}_m) = \C(u,v)$ is dense in $\C((s))$; any intermediate field of a finite extension of complete $\C((z))$ is closed, so $\C((s)) = \C((z))(u,v)$. Writing $f_1^m(1/u)^{-1} = a_m^{-1} u^{d^m}(1 + O(u)) = \tilde{u}^{d^m}$ (where $a_m \neq 0$ is the leading coefficient of $f_1^m$) for $\tilde{u} = \Phi(u) \in u\C[[u]]^\times$, the identity $f_1^m(1/u)^{-1} = (1/\pi_{1,0}) \circ \psi_m = z^{r_1} \eta_1(z)$ ($\eta_1 \in \C[[z]]^\times$) yields $\tilde{u}^{d^m} = z^{r_1} \eta_1(z)$, so $\tilde{u} \in z^{1/d^m}\C[[z^{1/d^m}]]$. Applying $\Phi^{-1}(w) \in w\C[[w]]^\times$ gives $u = \Phi^{-1}(\tilde{u}) \in \C((z^{1/d^m}))$, and identically $v \in \C((z^{1/d^m}))$. Thus $\C((s)) \subseteq \C((z^{1/d^m}))$, giving $M_m \le d^m$ and $e_{i,m} \le e_{i,0}$ by~\eqref{eq:bidegree_identity}.
  \item \emph{Case~B ($n_\infty(D_{m_0}) = 2$ for some $m_0 \ge 0$):} Replace $E$ by $D_{m_0}$ and reindex $k = m - m_0 \ge 0$. By Lemma~\ref{lem:punctured_rh}(2), over $\overline{K'}$ every $\widetilde{D}_{m_0+k} \setminus \infty(D_{m_0+k}) \cong \G_{m,\overline{K'}}$ and every $\psi_k : \G_{m,\overline{K'}} \to \G_{m,\overline{K'}}$ is finite unramified of degree $M_k$, hence $\psi_k(t) = c_k t^{\pm M_k}$ on $\PP^1_{\overline{K'}}$, mapping $\{0,\infty\} \to \{0,\infty\}$ bijectively with ramification index $M_k$ at both points. If some $Q \in \infty(D_{m_0})$ is a pole of both $\pi_{1,m_0}$ and $\pi_{2,m_0}$, repeating Case~A verbatim at its unique preimage gives $M_k \le d^k$ and $e_{i,m_0+k} \le e_{i,m_0}$. Otherwise the poles of $\pi_{1,m_0}$ and $\pi_{2,m_0}$ on $\{Q_1, Q_2\} = \infty(D_{m_0})$ are disjoint: $\pi_{1,m_0}$ has its pole at $Q_1$ and finite value $b := \pi_{1,m_0}(Q_2) \in \C$ with ramification index $r_0 := e(\pi_{1,m_0}, Q_2) \ge 1$. For each $k \ge 1$, letting $P_k \in \infty(D_{m_0+k})$ be the unique preimage of $Q_2$ under $\psi_k$ and $z_k := \pi_{1,m_0+k}(P_k)$, we have $f_1^k(z_k) = b \in \C$, so $z_k \in \C$ is finite, and multiplicativity of ramification indices on $f_1^k \circ \pi_{1,m_0+k} = \pi_{1,m_0} \circ \psi_k$ gives
  \[
    e(f_1^k, z_k) \cdot e(\pi_{1,m_0+k}, P_k) \;=\; r_0 M_k \;\ge\; M_k.
  \]
  Since $e(\pi_{1,m_0+k}, P_k) \le e_{1,m_0+k} = e_{1,m_0} M_k / d^k$, dividing by $M_k$ yields $e(f_1^k, z_k) \ge d^k / e_{1,m_0}$ for all $k \ge 1$, contradicting Lemma~\ref{lem:ramification_criterion}.
\end{itemize}

\emph{Step~3 (Uniform canonical height bound and Northcott finiteness over fixed $K'$).} Replacing $E$ by $D_{m_0}$ in Case~B, we have pairwise distinct $K'$-defined geometrically irreducible curves $D_m = \{G_m(X,Y) = \sum_{j=0}^{e_{1,m}} b_j(X) Y^j = 0\}$ ($m \ge 0$, $G_m \in K'[X,Y]$ primitive in $K'[X][Y]$) mapping via $F^m$ onto $E = \{G_0(X',Y') = \sum_{j=0}^{e_{1,0}} a_j(X')(Y')^j = 0\}$ ($a_{e_{1,0}} \not\equiv 0$, $\deg a_j \le e_{2,0}$), with $1 \le e_{1,m} \le e_{1,0}$ and $\deg b_j \le e_{2,m} \le e_{2,0}$. Writing $(M)_w := M$ if $w \mid \infty$ and $1$ if $w \nmid \infty$, and $\|G_0\|_w := \max(1, \max_{\text{coeff }c} |c|_w)$, for any $(X',Y') \in E(\Qbar)$ with $a_{e_{1,0}}(X') \neq 0$ we have at every place $w$ of $K'(X',Y')$
\[
  \max(1, |Y'|_w) \;\le\; \frac{(e_{1,0})_w (e_{2,0}+1)_w \|G_0\|_w \max(1, |X'|_w)^{e_{2,0}}}{|a_{e_{1,0}}(X')|_w}.
\]
Averaging $\log(\cdot)$ over all places $w$ and using the product formula yields
\begin{equation}\label{eq:curve_height_bound}
  h(Y') \;\le\; e_{2,0}\, h(X') + B_0, \qquad B_0 := \log(e_{1,0}) + \log(e_{2,0}+1) + h_{\mathrm{aff}}(G_0).
\end{equation}
Set $H_{\mathrm{root}} := \max(\{0\} \cup \{h(\beta) : a_{e_{1,0}}(\beta) = 0\})$, and fix $3 e_{2,0} + 1$ distinct integers $S_X = \{n_1, \dots, n_{3 e_{2,0} + 1}\} \subset \Z$ with $\log|n_t| > H_{\mathrm{root}} + 2 C(f_1) + 1$. Then for every $n_t \in S_X$ and $m \ge 0$, $\hat{h}_{f_1}(n_t) > H_{\mathrm{root}} + C(f_1) + 1$ and $h(f_1^m(n_t)) > H_{\mathrm{root}} + 1$, so $a_{e_{1,0}}(f_1^m(n_t)) \neq 0$ for all $t$ and $m \ge 0$. For any $m \ge 0$, any $n_t \in S_X$ with $b_{e_{1,m}}(n_t) \neq 0$, and any root $y \in \Qbar$ of $G_m(n_t, Y) = 0$, applying~\eqref{eq:curve_height_bound} and Lemma~\ref{lem:poly_heights} to $(f_1^m(n_t), f_2^m(y)) \in E(\Qbar)$ and dividing by $d^m \ge 1$ yields the $m$-independent bound
\[
  h(y) \;\le\; \hat{h}_{f_2}(y) + C(f_2) \;\le\; e_{2,0} \max_{n_t \in S_X} \hat{h}_{f_1}(n_t) + e_{2,0} C(f_1) + B_0 + 2 C(f_2) \;=:\; H_*.
\]
Hence every elementary symmetric ratio $\rho_{m,j}(n_t) := b_j(n_t)/b_{e_{1,m}}(n_t) \in K'$ ($0 \le j < e_{1,m}$) has height $\le e_{1,0}(H_* + \log 2)$, lying in the fixed finite Northcott set $\cF_* := \{\alpha \in K' : h(\alpha) \le e_{1,0}(H_* + \log 2)\}$. Since $\deg b_{e_{1,m}} \le e_{2,0}$ and $|S_X| = 3 e_{2,0} + 1$, each $m \ge 0$ has a subset $T_m \subseteq S_X$ of size $2 e_{2,0} + 1$ where $b_{e_{1,m}}(n_t) \neq 0$. By pigeonhole, some $m_1 < m_2$ share $(e_{1,m}, T_m)$ and all values $\rho_{m,j}(n_t)$ on $T_m$. Clearing denominators gives a degree-$\le 2 e_{2,0}$ polynomial vanishing at $2 e_{2,0} + 1$ points, forcing $\rho_{m_1,j}(X) = \rho_{m_2,j}(X)$ in $K'(X)$ for all $j$, hence $D_{m_1} = D_{m_2}$, contradicting pairwise distinctness.

Finally, when $\cC_m(E) = \emptyset$, tracing $P_k := F^{n-k}(x) \in \cO_{K',S'}^2$ ($k = 0, \dots, m$) until the first step $k \in \{1, \dots, m\}$ where $P_k$ leaves $\cC_k(E)$ places $P_k$ in either $D'(K') \subseteq D' \cap (D')^\sigma \subseteq \Sigma_k(E)$ or $D'(\cO_{K',S'})$ for some $D' \in \cS_k(E)$.
\end{proof}

\begin{lemma}[Laurent-series factor uniqueness and effective common-iterate test]\label{lem:common_iterate}
The following hold:
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item If $A, C, B, E \in \C[z]$ have $\deg A = \deg C = D \ge 1$ and $\deg B = \deg E = M \ge 1$ with $A \circ B = C \circ E$, then there exists linear $\lambda(w) = \zeta w + \gamma \in \Aff(\C)$ with $B = \lambda \circ E$ and $C = A \circ \lambda$.
  \item Given $f_1, f_2 \in K[z]$ ($\deg f_i = d_i \ge 2$, at least one not conjugate to $z^{d_i}$), an elementary algorithm decides whether there exist $r, s \ge 1$ with $f_1^r = f_2^s$ and outputs the minimal such $(r,s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Writing $A(w) = a_D(w + \alpha_1)^D + O(w^{D-2})$ and $C(w) = c_D(w + \gamma_1)^D + O(w^{D-2})$, extracting $D$-th roots in $\C((z^{-1}))$ gives $B(z) + \alpha_1 + O(z^{-M}) = \zeta(E(z) + \gamma_1 + O(z^{-M}))$ for $\zeta = \xi (c_D/a_D)^{1/D}$ ($\xi^D = 1$). Since $M \ge 1$, taking polynomial parts gives $B + \alpha_1 = \zeta(E + \gamma_1)$, so $B = \lambda \circ E$ and $C = A \circ \lambda$.

(2) If $\log d_1 / \log d_2 \notin \Q$, return no. Otherwise let $(a,b)$ be coprime with $d_1^a = d_2^b =: D \ge 2$ and set $g_1 := f_1^a, g_2 := f_2^b$ (without loss of generality $f_1$ is not conjugate to $z^{d_1}$, so by Lemma~\ref{lem:ramification_criterion} $g_1$ is not conjugate to $z^D$). Any common iterate has $(r,s) = (ka, kb)$ with $g_1^k = g_2^k$, so $g_1, g_2$ must share the same root-centroid (as $g^k(z) = a(z + \alpha)^{D^k} + O(z^{D^k - 2})$ preserves the root-centroid for $D \ge 2$); translate so both are centered at $0$. Test $k = 1$ ($g_1 = g_2$) directly. For $k \ge 2$: applying~(1) to $g_1^{k-1} \circ g_1 = g_2^{k-1} \circ g_2$ yields $g_1 = \lambda_1 \circ g_2$ and $g_2^{k-1} = g_1^{k-1} \circ \lambda_1$; since right-composing by $\lambda_1(w) = \zeta w + \delta$ shifts the root-centroid from $0$ to $-\delta/\zeta$, we must have $\delta = 0$, hence $g_2 = \xi g_1$ ($\xi = \lc(g_2)/\lc(g_1) \in K^\times$, checkable directly). Similarly, applying~(1) to $g_1 \circ g_1^{k-1} = g_2 \circ g_2^{k-1}$ gives $g_2 = g_1 \circ \mu$ with $\mu(w) = \mu_0 w$, so $g_1(\mu_0 w) = \xi g_1(w)$ with $\xi = \mu_0^D$. Since $g_1$ is not a monomial, some lower term $c_j w^j$ ($0 \le j \le D-2$) is nonzero, giving $\mu_0^j = \xi = \mu_0^D \implies \mu_0^{D-j} = 1 \implies \xi^{D-j} = 1$, so $\xi$ is a root of unity of order $e \mid (D - j) \le D$, and applying the scaling symmetry $w \mapsto \mu_0 w$ repeatedly $D$ times gives $g_1(\xi w) = g_1(\mu_0^D w) = \xi^D g_1(w)$ (checkable directly). Under $g_1(\xi w) = \xi^D g_1(w)$, induction yields $g_2^k = \xi^{S_k} g_1^k$ where $S_k := \sum_{i=0}^{k-1} D^i$ satisfies $S_{k+1} \equiv D S_k + 1 \pmod{e}$; if $S_1, \dots, S_e \not\equiv 0 \pmod{e}$, then by the pigeonhole principle on $(\Z/e\Z) \setminus \{0\}$ the sequence $S_k \bmod e$ repeats within $\{1, \dots, e\}$ and enters a cycle avoiding $0$, so testing $1 \le k \le e$ decides $e \mid S_k$ and finds the minimal $k$.
\end{proof}

\subsection{Effective split-polynomial curve DML in all dimensions \texorpdfstring{$N \ge 1$}{N >= 1}}\label{subsec:split_poly_dml}

\begin{theorem}[Effective split-polynomial curve DML in all dimensions $N \ge 1$]\label{thm:split_poly_dml}
Given arbitrary polynomials $f_1, \dots, f_N \in K[z]$ ($\deg f_i = d_i \ge 0$), $F = (f_1, \dots, f_N)$, $x \in K^N$, and any closed algebraic curve (or $0$-dimensional closed subvariety) $C \subset \A^N_K$, an explicit computable algorithm outputs the complete return set $\cN(F, x, C) = \{n \in \N : F^n(x) \in C(K)\}$ as a finite union of singletons and arithmetic progressions (building solely on Theorem~\ref{thm:alpoge_inputs}{\normalfont(6)} whenever at least one wandering coordinate has $d_i \ge 2$, and solely on Theorem~\ref{thm:alpoge_inputs}{\normalfont(4)} when all wandering coordinates have $d_i = 1$).
\end{theorem}

\begin{proof}
\emph{Step~1 (Degree $\le 1$ coordinates, preperiodic coordinates, $N = 1$, and component split).} Classify each coordinate $(f_i, x_i)$:
\begin{itemize}[leftmargin=1.6em]
  \item If $d_i = 0$ (constant $f_i \equiv c_i$), then $(f_i, x_i)$ is preperiodic with $f_i^n(x_i) = c_i$ for $n \ge 1$.
  \item If $d_i = 1$, write $f_i(z) = a_i z + b_i$ ($a_i \in K^\times$). If $a_i = 1$, then $(f_i, x_i)$ is preperiodic iff $b_i = 0$; otherwise it is wandering with $f_i^n(x_i) = x_i + n b_i$ and $h(f_i^n(x_i)) \le h(x_i) + h(b_i) + \log(n+1) + \log 2 = O(\log(n+2))$. If $a_i \neq 1$, set $c_i := b_i/(1-a_i)$ so $f_i^n(x_i) = c_i + a_i^n(x_i - c_i)$: $(f_i, x_i)$ is preperiodic iff $x_i = c_i$ or $a_i \in \mu(K)$ (decided by testing $a_i^{w_K} = 1$ with $w_K \le 2[K:\Q]^2$), and otherwise wandering with $h(a_i) \ge \eta_K > 0$ (Lemma~\ref{lem:mult_relation_lattice}) and $h(f_i^n(x_i)) \le n h(a_i) + h(x_i - c_i) + h(c_i) + \log 2$.
  \item If $d_i \ge 2$, run Lemma~\ref{lem:poly_heights} to decide preperiodicity and certify $\varepsilon_i \le \hat{h}_{f_i}(x_i) \le H_{\mathrm{up},i}$ when wandering.
\end{itemize}
Substitute all preperiodic coordinates on each residue class $n = n_0 + r + P_0 m$ modulo $P_0 = \lcm p_i$ (testing $n < n_0$ directly), leaving $N'$ wandering coordinates ($d_i \ge 1$). If $N' = 0$, output directly. If all remaining wandering coordinates have $d_i = 1$, then $F^{P_0}$ is an affine morphism on $\G_a^{N'}$, solved directly by Theorem~\ref{thm:semiabelian_dml}(a) (using Theorem~\ref{thm:alpoge_inputs}(4)). Otherwise at least one wandering coordinate has $d_i \ge 2$; replacing $N$ by $N'$, $f_i$ by $f_i^{P_0}$, and $x_i$ by $f_i^{n_0+r}(x_i)$, choose an explicit finite place set $S$ with $f_i \in \cO_{K,S}[z]$ and $F^n(x) \in \cO_{K,S}^N$. If $N = 1$, either $C = \A^1_K$ (output $\N$) or $C$ is finite (bounded directly via Lemma~\ref{lem:poly_heights}). For $N \ge 2$, decompose $C$ over a computable finite Galois extension $K'/K$ into isolated points plus geometrically irreducible curves $C_1, \dots, C_r \subset \A^N_{K'}$ via Lemma~\ref{lem:noether_proj} (replacing $K, S$ by $K', S'$ and taking the union over components). Any isolated point or component with a constant coordinate $y_i = c_i$ immediately bounds $n$ (via Lemma~\ref{lem:poly_heights} when $d_i \ge 2$, directly from $x_i + n b_i = c_i$ when $d_i = 1, a_i = 1$, or when $d_i = 1, a_i \neq 1$, returning no hits if $c_i = c'_i$ since $x_i \neq c'_i$ and otherwise bounding $n$ from $n h(a_i) = h((c_i - c'_i)/(x_i - c'_i))$). Finally, if a component $C$ has all projections nonconstant and mixes a wandering coordinate $i$ ($d_i \ge 2$) with a wandering coordinate $j$ ($d_j = 1$), project onto $C_{ij} = \overline{\pi_{ij}(C)} = \{G_{ij}(X,Y) = 0\} \subset \A^2_{K'}$ with $X$-degree $e_2 \ge 1$, $Y$-degree $e_1 \ge 1$, and leading $X$-coefficient $a_{e_2}(Y) \not\equiv 0$: any $n$ with $a_{e_2}(f_j^n(x_j)) = 0$ is bounded explicitly as above (solving $f_j^n(x_j) = \beta$ for the roots $\beta$ of $a_{e_2}$), while for all other hits eq.~\eqref{eq:curve_height_bound} yields $d_i^n \varepsilon_i - C(f_i) \le h(f_i^n(x_i)) \le e_1 h(f_j^n(x_j)) + B_1 \le e_1(C_{\mathrm{lin},j} n + C'_j) + B_1$, explicitly bounding $n \le N_{\max}$ because $d_i^n$ grows exponentially while $C_{\mathrm{lin},j} n$ grows linearly. Assume henceforth $N \ge 2$, all $d_i \ge 2$, and $C \subset \A^N_{K'}$ is geometrically irreducible with all coordinate projections nonconstant.

\emph{Step~2 (Complete algorithm for $N = 2$).} Compute $(g(C), n_\infty(C))$ via Lemma~\ref{lem:noether_proj}(1):
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Case~1 ($2g(C) + n_\infty(C) > 2$):} Theorem~\ref{thm:alpoge_inputs}(6) gives $H_{\max}$ and bounds $n \le \log_{d_1}((H_{\max} + C(f_1))/\varepsilon_1)$.
  \item \emph{Case~2 ($g(C) = 0$, $n_\infty(C) \in \{1,2\}$, $d_1 \neq d_2$):} Without loss of generality $d_1 > d_2$. Writing $C = \{G(X,Y) = 0\}$ with $X$-degree $e_2 \ge 1$, $Y$-degree $e_1 \ge 1$, and leading $X$-coefficient $a_{e_2}(Y) \not\equiv 0$, the exact height inequality~\eqref{eq:curve_height_bound} with the roles of $X$ and $Y$ reversed yields $h(X) \le e_1 h(Y) + B_1$ for every $(X, Y) \in C(\Qbar)$ with $a_{e_2}(Y) \neq 0$ (where $B_1 := \log e_2 + \log(e_1+1) + h_{\mathrm{aff}}(G)$). Any $n$ with $a_{e_2}(f_2^n(x_2)) = 0$ is explicitly bounded via Lemma~\ref{lem:poly_heights}; for all other $n \in \cN(F,x,C)$, Lemma~\ref{lem:poly_heights} gives $d_1^n \varepsilon_1 - C(f_1) \le h(f_1^n(x_1)) \le e_1(d_2^n H_{\mathrm{up},2} + C(f_2)) + B_1$, bounding $n \le N_{\max}$ directly since $d_1 > d_2$.
  \item \emph{Case~3 ($g(C) = 0$, $n_\infty(C) \in \{1,2\}$, $d_1 = d_2 = d$, both $f_1, f_2$ special by Lemma~\ref{lem:special_poly}):} Over an explicit finite extension $K''/K'$ containing the conjugacy scalars and quadratic lifts of $x_1, x_2$ (with finite bad place set $S''$), lift via $\varpi_i$ ($u \mapsto u$ or $u + u^{-1}$) to $(u,v) \mapsto (\epsilon_1 u^d, \epsilon_2 v^d)$ on $\G_m^2$ with non-root-of-unity $u_1, u_2 \in \cO_{K'',S''}^\times$ (testing $n = 0$ separately when $d$ is even and $\epsilon_i = -1$, so $\epsilon_i^{(n)}$ has period $\le 2$ for $n \ge 1$). Embed $\G_m^2 \hookrightarrow \A^4$ via $(u, u^{-1}, v, v^{-1})$ and decompose $\varpi^{-1}(C) = \bigcup E_j$ into geometrically irreducible components, enlarging $K''$ once so every component $E_j$ (and hence every coset constant $c$ below) is defined over $K''$: components with $2g(E_j) + |\overline{E}_j \setminus \G_m^2| > 2$ (necessarily having nonconstant projections, since vertical or horizontal fibers have $2g + n_\infty = 2$) are bounded via Lemma~\ref{lem:noether_proj} and Theorem~\ref{thm:alpoge_inputs}(6); any component $E_j \subset \G_m^2$ with $2g(E_j) + |\overline{E}_j \setminus \G_m^2| \le 2$ has normalization $\PP^1$ punctured at two points $\{0, \infty\}$, so its nonvanishing coordinate functions $u, v$ on $\G_m$ are monomials $c_1 t^b, c_2 t^{-a}$ and $E_j$ is a multiplicative coset $u^a v^b = c$ ($c \in (K'')^\times$), giving $\alpha^{d^n} = \pm c$ for $\alpha := u_1^a u_2^b \in (K'')^\times$ (eventually periodic if $\alpha \in \mu(K'')$, decided by testing $\alpha^{w_{K''}} = 1$ with $w_{K''} \le 2[K'':\Q]^2$; else $h(\alpha) \ge \eta_{K''} > 0$ by Lemma~\ref{lem:mult_relation_lattice}, and $d^n h(\alpha) = h(c)$ explicitly bounds $n$).
  \item \emph{Case~4 ($g(C) = 0$, $n_\infty(C) \in \{1,2\}$, $d_1 = d_2 = d$, at least one disintegrated):} Loop $m = 1, 2, \dots$ over the fixed field $K'$, concurrently testing (1) $F^m(C) = C$ and (2) $\cC_m(C) = \emptyset$ (building $\cC_k(C), \cS_k(C), \Sigma_k(C)$ as in Theorem~\ref{thm:pullback_dichotomy}). By Theorem~\ref{thm:pullback_dichotomy}, exactly one of (1) or (2) halts:
  \begin{itemize}[leftmargin=1.4em]
    \item If (2) halts at step $m$ ($\cC_m(C) = \emptyset$): apply Theorem~\ref{thm:alpoge_inputs}(6) to every $D' \in \bigcup_{k=1}^m \cS_k(C)$ and set $H_{\max} := \max(\{0\} \cup \{H_{\mathrm{Siegel}}(D')\} \cup \{h(\pi_1(Q)) : Q \in \bigcup_{k=1}^m \Sigma_k(C)\})$. By Theorem~\ref{thm:pullback_dichotomy}, every hit $n \ge m$ satisfies $h(f_1^{n-k}(x_1)) \le H_{\max}$ for some $k \in \{1, \dots, m\}$, yielding the all-times upper bound $N_{\mathrm{all}}(C) := \max(m - 1,\, m + \lfloor \log_d((H_{\max} + C(f_1))/\varepsilon_1) \rfloor)$; test every $0 \le n \le N_{\mathrm{all}}(C)$ directly.
    \item If (1) halts at minimal period $p \ge 1$: form the $K'$-defined cycle $\cZ := \bigcup_{a=0}^{p-1} F^a(C)$ and the entry locus $\cZ^{\mathrm{entry}} := \overline{F^{-1}(\cZ) \setminus \cZ}$. For each geometrically irreducible component $E \subseteq \cZ^{\mathrm{entry}}$: if $E$ is not defined over $K'$, then $E(K') \subseteq E \cap E^\sigma$ is finite and explicit (bounding $k$ via Lemma~\ref{lem:poly_heights}); if $E$ is defined over $K'$, then $F(E) = F^a(C)$ for some $a$ (so both projections of $E$ are nonconstant) and $E$ cannot be $F$-periodic (else $E = F^q(E) \subseteq \cZ$), so by Theorem~\ref{thm:pullback_dichotomy}, Check~(2) halts on $E$ at $m_E \ge 1$ and yields the all-times bound $N_E := N_{\mathrm{all}}(E)$ on all $k \ge 0$ with $F^k(x) \in E(K')$. Set $N_{\mathrm{entry}} := \max(\{0\} \cup \{N_E\})$. Test $F^k(x) \in \cZ$ directly for every $0 \le k \le N_{\mathrm{entry}} + 1$: if none hits $\cZ$, then $\cN(F,x,C) = \emptyset$ (any minimal hit $k_0 \ge 1$ would satisfy $F^{k_0-1}(x) \in \cZ^{\mathrm{entry}}$, forcing $k_0 \le N_{\mathrm{entry}} + 1$). Otherwise let $k_0 \le N_{\mathrm{entry}} + 1$ be the minimal hit, compute $\Sigma_\cZ = \bigcup_{a<b}(F^a(C) \cap F^b(C))$ and an explicit $k_{\mathrm{sep}} \ge k_0$ with $d^{k_{\mathrm{sep}}}\varepsilon_1 - C(f_1) > \max(\{0\} \cup \{h(\pi_1(Q)) : Q \in \Sigma_\cZ\})$, test $0 \le n < k_{\mathrm{sep}}$ directly, locate the unique $j_0$ with $F^{k_{\mathrm{sep}}}(x) \in F^{j_0}(C)$, and append the exact tail progression $\{n \ge k_{\mathrm{sep}} : (n - k_{\mathrm{sep}}) + j_0 \equiv 0 \pmod{p}\}$.
  \end{itemize}
\end{itemize}

\emph{Step~3 (Elementary $N = 2 \implies \text{all } N \ge 2$ lift).} Run Step~2 on every plane projection $C_{ij} = \overline{\pi_{ij}(C)}$ ($1 \le i < j \le N$) to compute $S_{ij} := \cN((f_i, f_j), (x_i, x_j), C_{ij})$. If any $S_{ij}$ is finite, test $n \in S_{ij}$ against $C$ directly. If all $S_{ij}$ are infinite, write $\bigcap_{i<j} S_{ij}$ as a finite set (tested directly) plus progressions $n = a_\alpha + k P$. On each progression ($G = F^P$, $y = F^{a_\alpha}(x)$), since $x_i$ is wandering the orbit $\{G_{ij}^k(y_i, y_j)\}_{k \ge 0}$ is infinite and hence Zariski-dense in the irreducible curve $C_{ij}$, forcing $G_{ij}(C_{ij}) = C_{ij}$. Thus $W := \bigcap_{i<j} \pi_{ij}^{-1}(C_{ij})$ is $G$-invariant and contains both $C$ and $\{G^k(y)\}_{k \ge 0}$. Because every $C_{1j} \subset \A^2$ is a curve with nonconstant first projection, each fiber of the projection $W \to C_{12}$ is finite (fixing $y_1$ fixes finitely many $y_j$ on each $C_{1j}$), so $\dim W = 1$. Hence $C = E_1$ is one of the finitely many geometrically irreducible curve components $E_1, \dots, E_r$ of $W$ over a finite extension computed via \textbf{(P3)}; because $G = F^P$ is a finite morphism, each image $G(E_a)$ is a $1$-dimensional irreducible component $E_{\tau(a)}$ of $W$, so $G$ induces an explicit finite self-map $\tau : \{1, \dots, r\} \to \{1, \dots, r\}$ on them. Past an explicit height threshold $k_{\mathrm{sep}}$ avoiding $\Sigma_W = \bigcup_{a<b} (E_a \cap E_b)$ and isolated points, $G^k(y) \in C \iff \tau^{k - k_{\mathrm{sep}}}(a_0) = 1$, computed immediately as a finite set plus at most one arithmetic progression.
\end{proof}

\subsection{Effective two-orbit intersections}\label{subsec:two_orbit}

\begin{theorem}[Effective two-orbit intersections]\label{thm:two_orbit}
Let $K$ be a number field.
\begin{enumerate}[label=\normalfont(\roman*)]
  \item \emph{(Nonlinear polynomials.)} Given $f_1, f_2 \in K[z]$ ($\deg f_i = d_i \ge 2$) and $P_1, P_2 \in K$, an explicit computable algorithm (building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(6)} and, in Subcase~1, Theorem~\ref{thm:alpoge_inputs}{\normalfont(5)} or Baker's linear forms in logarithms) outputs $I(f_1, f_2; P_1, P_2) = \{(n,m) \in \N^2 : f_1^n(P_1) = f_2^m(P_2)\}$.
  \item \emph{(Abelian varieties.)} Let $(A, c, \rho, \mathrm{law}, 0_A)$ be an effectively presented projective abelian variety of dimension $g$ over $K$ (building on Theorem~\ref{thm:alpoge_inputs}{\normalfont(2)--(5)}, without invoking Faltings--Mordell--Lang cosets), let $f_i(x) = \Phi_i(x) + c_i$ ($i = 1, 2$, not required to commute or be \'etale), and let $P_1, P_2 \in A(K)$. Let $\Gamma_i := \langle \Phi_i^j(P_i), \Phi_i^j(c_i) : 0 \le j < 2g \rangle \subseteq A(K)$ be the individual $f_i$-invariant orbit subgroups of Theorem~\ref{thm:cayley_hamilton_orbit}, with torsion subgroups $T_i = (\Gamma_i)_{\tors}$ and free quotients $\Gamma_i/T_i \cong \Z^{r_i}$. Assume either:
  \begin{enumerate}[label=\normalfont(\alph*)]
    \item \emph{augmented-diagonalizable $f_1, f_2$:} for each $i \in \{1, 2\}$, the augmented matrix $\widehat{M}_{f_i} = \bigl(\begin{smallmatrix} M_{\Phi_i} & \mathbf{u}_{c_i} \\ 0 & 1 \end{smallmatrix}\bigr) \in M_{r_i + 1}(\Z)$ is diagonalizable over $\Qbar$; or
    \item \emph{unipotent $\Phi_1, \Phi_2$:} each $\Phi_i - \mathrm{id}$ is nilpotent.
  \end{enumerate}
  Then an explicit algorithm outputs $I_A(f_1, f_2; P_1, P_2) = \{(n,m) \in \N^2 : f_1^n(P_1) = f_2^m(P_2)\}$ as a finite union of singletons, $1$-dimensional linear progressions/rays (including horizontal and vertical rays), and thresholded $2$-dimensional shifted sublattices $(\mathbf{a} + \Lambda) \cap (\mathbf{s} + \N^2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~{\normalfont(i)}.} Preperiodic coordinates are handled immediately via Lemma~\ref{lem:poly_heights}, so assume both $P_1, P_2$ are wandering with $f_1, f_2 \in \cO_{K,S}[z]$ and orbits in $\cO_{K,S}$.

\emph{Subcase~1 (Both $f_1, f_2$ special by Lemma~\ref{lem:special_poly}).} Handle the boundary lines $n = 0$ and $m = 0$ directly via Lemma~\ref{lem:poly_heights}, so assume $n, m \ge 1$ (making lifted signs $\epsilon_1^{(n)}, \epsilon_2^{(m)}$ purely periodic of period $\le 2$). Conjugate to $g_i \in \{z^{d_i}, \pm T_{d_i}\}$ with $\alpha g_1^n(Q_1) + \beta = g_2^m(Q_2)$ and lift via $\varpi_i$ to $E : \alpha \varpi_1(x) + \beta = \varpi_2(y)$ in $\G_m^2$ over an explicit finite extension $K''/K$. Every non-coset component $E_j$ has $2g(E_j) + |\overline{E}_j \setminus \G_m^2| \ge 3$ (monomial--monomial $\beta \neq 0$ gives $3$; monomial--Chebyshev gives $\ge 3$; Chebyshev--Chebyshev for $(\alpha,\beta) \neq (\pm 1, 0)$ has $4$ smooth boundary points $(0,0), (0,\infty), (\infty,0), (\infty,\infty)$ in $\PP^1 \times \PP^1$, giving $2g + n_\infty \in \{4,6\}$), so Theorem~\ref{thm:alpoge_inputs}(6) on $\G_m^2 \hookrightarrow \A^4$ bounds both $n$ and $m$. On coset components $x = c y^{\pm 1}$, splitting $n, m \ge 1 \pmod 2$ and projecting $u_1^{d_1^n} u_2^{\mp d_2^m} = c'$ into the finitely generated torsion-free quotient $\langle u_1, u_2, c' \rangle / \tors \cong \Z^\rho$ (computed directly by Lemma~\ref{lem:mult_relation_lattice}) yields $a_j d_1^n - b_j d_2^m = e_j$ ($1 \le j \le \rho$, with some $a_j \neq 0$ and some $b_{j'} \neq 0$ since $u_1, u_2 \notin \mu(K'')$):
\begin{itemize}[leftmargin=1.6em]
  \item if some $j$ has $a_j = b_j = 0$ and $e_j \neq 0$, zero solutions;
  \item if some $j$ has $a_j \neq 0, b_j = 0$ (or $a_j = 0, b_j \neq 0$), then $a_j d_1^n = e_j$ (or $-b_j d_2^m = e_j$) pins at most one value of $n$ (or $m$), bounding the other variable via Lemma~\ref{lem:poly_heights};
  \item if some $j$ has $a_j b_j \neq 0$ and $e_j \neq 0$, then $(a_j/e_j) d_1^n - (b_j/e_j) d_2^m = 1$ is a non-degenerate $2$-term $S$-unit equation over $\Q$ ($S = \{p \mid d_1 d_2\}$), so Theorem~\ref{thm:weighted_tunit} at $r = 2$ (or Baker's theory of linear forms in logarithms) explicitly bounds $\max(n \log d_1, m \log d_2)$;
  \item if $e_j = 0$ for all $j$, every nonzero row must share a common positive rational ratio $d_1^n/d_2^m = b_j/a_j =: q > 0$ (else zero solutions): if $\log d_1/\log d_2 \notin \Q$, unique prime factorization gives at most one $(n,m)$; if $d_1^r = d_2^s$ ($\gcd(r,s) = 1$), $sn - rm = c_0$ gives an explicit $1$-dimensional progression $(n_0 + kr, m_0 + ks)$ intersected with the eventually periodic $\mu(K'')$-congruence.
\end{itemize}

\emph{Subcase~2 (At least one disintegrated, without loss of generality $f_1$).} Run Lemma~\ref{lem:common_iterate}(2):
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Common iterate $f_1^r = f_2^s =: g$ ($\deg g = D \ge 2$, $g$ not conjugate to $z^D$ by Lemma~\ref{lem:ramification_criterion}):} Split $n = q_1 r + r_1$ ($0 \le r_1 < r$), $m = q_2 s + s_2$ ($0 \le s_2 < s$), and set $Q_1 := f_1^{r_1}(P_1)$, $Q_2 := f_2^{s_2}(P_2)$. Any solution to $g^{q_1}(Q_1) = g^{q_2}(Q_2)$ satisfies $q_1 - q_2 = \log_D(\hat{h}_g(Q_2)/\hat{h}_g(Q_1)) \in \Z$. Approximating $\log_D$ within $< 1/4$ (Lemma~\ref{lem:poly_heights}) pins at most one integer $\delta = q_1 - q_2$; without loss of generality $\delta \ge 0$ (else swap) and set $Q'_1 := g^\delta(Q_1)$, reducing to $S_{\mathrm{eq}} = \{q \in \N : G^q(Q'_1, Q_2) \in \Delta(K)\}$ for $G := (g,g)$ and the $G$-invariant diagonal $\Delta = \{y_1 = y_2\}$. Form the entry locus $\cZ^{\mathrm{entry}} := \overline{G^{-1}(\Delta) \setminus \Delta} = \{(z_1, z_2) : \frac{g(z_1) - g(z_2)}{z_1 - z_2} = 0\}$ (note $\Delta$ is not a component of $\cZ^{\mathrm{entry}}$, because restricting $(g(z_1)-g(z_2))/(z_1-z_2)$ to $\Delta$ gives $g'(z) \not\equiv 0$ in characteristic~$0$ for $\deg g \ge 2$). Every non-$K$-defined component $E \subseteq \cZ^{\mathrm{entry}}$ has finite explicit $E(K) \subseteq E \cap E^\sigma$, and every $K$-defined component $E$ has both projections nonconstant and is not $G$-periodic ($G(E) = \Delta \neq E$), so Theorem~\ref{thm:pullback_dichotomy} and Theorem~\ref{thm:alpoge_inputs}(6) yield the all-times bound $N_E$ on all $q \ge 0$ with $G^q(Q'_1, Q_2) \in E(K)$, giving $N_{\mathrm{entry}} := \max(\{0\} \cup \{N_E\})$. Testing $0 \le q \le N_{\mathrm{entry}} + 1$ directly: if no hit occurs, $S_{\mathrm{eq}} = \emptyset$; if a minimal hit $q_0 \le N_{\mathrm{entry}} + 1$ occurs, then $S_{\mathrm{eq}} = \{q \in \N : q \ge q_0\}$.
  \item \emph{No common iterate:} Search $k = 1, 2, 3, \dots$ on the equal-depth curve $C_k := \{f_1^k(z_1) = f_2^k(z_2)\} \subset \A^2_K$, decomposing $C_k$ into geometrically irreducible components over $\Qbar$ via Lemma~\ref{lem:noether_proj}(1) and computing $(g(D), n_\infty(D))$ for each component $D \subseteq C_k$, stopping at the first $k \ge 1$ where every component $D \subseteq C_k$ satisfies $2g(D) + n_\infty(D) > 2$. Because $f_1, f_2$ share no common iterate and at least one is disintegrated (so $(f_1, f_2)$ cannot be simultaneously linearly conjugate to $(X^{d_1}, \beta X^{d_2})$ or $(\varepsilon_1 T_{d_1}, \varepsilon_2 T_{d_2})$), Ghioca--Tucker--Zieve \cite[Proposition~6.3]{GTZ12} guarantees (for both $d_1 = d_2$ and $d_1 \neq d_2$) that for sufficiently large $k \ge 1$ every irreducible component of $C_k = \{f_1^k(z_1) = f_2^k(z_2)\}$ has $2g(D) + n_\infty(D) > 2$, ensuring termination at a finite $k \ge 1$. Let $H_{\max}$ be the maximum of $\{0\}$, all Theorem~\ref{thm:alpoge_inputs}(6) height bounds over $K$-defined components $D \subseteq C_k$ (both projections nonconstant), and $\max(h(\pi_1(Q)), h(\pi_2(Q)))$ over all $Q \in D \cap D^\sigma$ for non-$K$-defined components. Every $(n,m) \in I$ with $n, m \ge k$ then satisfies $\max(h(f_1^{n-k}(P_1)), h(f_2^{m-k}(P_2))) \le H_{\max}$, yielding the explicit bounds $n \le \max(k,\, k + \lfloor \log_{d_1}((H_{\max} + C(f_1))/\varepsilon_1) \rfloor)$ and $m \le \max(k,\, k + \lfloor \log_{d_2}((H_{\max} + C(f_2))/\varepsilon_2) \rfloor)$ via Lemma~\ref{lem:poly_heights}; on the boundary strips ($n < k$ or $m < k$), fixing the small coordinate bounds the other via Lemma~\ref{lem:poly_heights}. Testing all finitely many candidate pairs outputs $I(f_1, f_2; P_1, P_2)$.
\end{itemize}

\emph{Part~{\normalfont(ii)}.}
\begin{enumerate}[label=\normalfont\arabic*.,leftmargin=1.8em]
  \item \emph{Separate invariant orbit recurrences and ambient embedding (no commutativity assumed):} Apply Theorem~\ref{thm:cayley_hamilton_orbit} separately to $(f_1, P_1)$ on $\Gamma_1 = \Z f_{1,1} \oplus \dots \oplus \Z f_{1,r_1} \oplus T_1$ and to $(f_2, P_2)$ on $\Gamma_2 = \Z f_{2,1} \oplus \dots \oplus \Z f_{2,r_2} \oplus T_2$. Next apply Theorem~\ref{thm:relation_lattice} to the combined generators of $\Gamma := \Gamma_1 + \Gamma_2 = \Z e_1 \oplus \dots \oplus \Z e_r \oplus T \subseteq A(K)$ (never assuming $\Gamma$ is $\Phi_i$-invariant). Reading off $\Z^r \oplus T$-coordinates yields injective integer matrices $E^{(i)} \in \Z^{r \times r_i}$, homomorphisms $\sigma_i : \Z^{r_i} \to T$, and injections $\iota_i : T_i \hookrightarrow T$ such that $f_i^n(P_i) = (E^{(i)}\mathbf{v}_i(n),\, \sigma_i(\mathbf{v}_i(n)) + \iota_i(t_i(n))) \in \Z^r \oplus T$ for all $n \ge 0$.
  \item \emph{Independent finite-state torsion splitting and boundary strips:} Set $E_T := \expgrp(T)$ ($1$ if $T = \{0\}$). Since $\expgrp(T_i) \mid E_T$, each reduced state $s_i(n) := (\mathbf{v}_i(n) \bmod E_T, t_i(n))$ evolves deterministically inside $(\Z/E_T\Z)^{r_i} \times T_i$ and determines the $T$-component of $f_i^n(P_i)$, giving exact preperiod $p_i$ and period $q_i \ge 1$. Set $\widetilde{p}_i := \max(p_i, 2g)$; since $P_{\Phi_i}(M_{\Phi_i}) = 0$ has degree $2g$ by Theorem~\ref{thm:cayley_hamilton_orbit}, every generalized $0$-eigenspace of $M_{\Phi_i}$ vanishes for $n \ge \widetilde{p}_i$. On each boundary strip $n = n_0 < \widetilde{p}_1$ (or $m = m_0 < \widetilde{p}_2$), testing membership $f_1^{n_0}(P_1) \in \Gamma_2$ inside $\Gamma = \Gamma_1 + \Gamma_2$ via SNF (if absent, zero hits) and then solving $f_2^m(P_2) = f_1^{n_0}(P_1)$ in $\Gamma_2$ reduces to a single-orbit point-target instance solved by Step~4 of Theorem~\ref{thm:main1}(a). On each pair of periodic tails $(n, m) = (a_1 + q_1 k_1, a_2 + q_2 k_2)$, the $T$-components are constant: if unequal, return $\emptyset$; if equal, $f_1^n(P_1) = f_2^m(P_2)$ reduces to $u(k_1) = v(k_2)$ in $\Z^r$, where $u(k_1) := E^{(1)}\mathbf{v}_1(a_1 + q_1 k_1)$ and $v(k_2) := E^{(2)}\mathbf{v}_2(a_2 + q_2 k_2)$.
  \item \emph{Case~{\normalfont(a)} (Augmented-diagonalizable on $\Gamma_i/T_i$):} Since $\widehat{M}_{f_i}$ is diagonalizable and $a_i \ge 2g$ strips all zero eigenvalues, over a splitting field $L/\Q$ each coordinate is a pure exponential sum $u_j(k_1) = \sum_{a=1}^{s_1} \alpha_{j,a}(\lambda_a^{q_1})^{k_1} + \alpha_{j,0}$ and $v_j(k_2) = \sum_{b=1}^{s_2} \beta_{j,b}(\mu_b^{q_2})^{k_2} + \beta_{j,0}$ with nonzero $\lambda_a^{q_1}, \mu_b^{q_2} \in L^\times$. If $s_1 = s_2 = 0$, both sides are constant (return $\N^2$ if equal, else $\emptyset$); if $s_1 = 0, s_2 \ge 1$ (or symmetrically), Theorem~\ref{thm:toric_cosets} and Lemma~\ref{lem:mult_relation_lattice} solve the $1$-parameter $S$-unit system in $k_2$ and take its product with $\N$; if $s_1, s_2 \ge 1$, $u_j(k_1) - v_j(k_2) = 0$ ($1 \le j \le r$) is a $2$-parameter $S$-unit system on the $2$-generator subgroup $\langle (\lambda_1^{q_1}, \dots, \lambda_{s_1}^{q_1}, 1, \dots, 1),\, (1, \dots, 1, \mu_1^{q_2}, \dots, \mu_{s_2}^{q_2}) \rangle \subset \G_m^{s_1 + s_2}(L)$, solved by Theorem~\ref{thm:toric_cosets} and Lemma~\ref{lem:mult_relation_lattice}.
  \item \emph{Case~{\normalfont(b)} (Unipotent $\Phi_1, \Phi_2$):} Writing $M_{\Phi_i} = I_{r_i} + N_i$ ($N_i$ nilpotent), Newton's forward-difference formula yields $\mathbf{v}_i(n) = \mathbf{v}_i(0) + \sum_{j=1}^{d_i} \binom{n}{j} w_{i,j}$ where $w_{i,j} := N_i^{j-1}(N_i \mathbf{v}_i(0) + \mathbf{u}_{c_i})$ and $d_i \ge 0$ is maximal with $w_{i,d_i} \neq 0$ ($0$ if $N_i \mathbf{v}_i(0) + \mathbf{u}_{c_i} = 0$). When $d_i \ge 1$, the vectors $w_{i,1}, \dots, w_{i,d_i}$ are linearly independent in $\Q^{r_i}$ (applying $N_i^{d_i - j}$ isolates $w_{i,d_i} \neq 0$). Since $E^{(i)} : \Q^{r_i} \hookrightarrow \Q^r$ is injective and $n = a_1 + q_1 k_1$, $m = a_2 + q_2 k_2$ ($q_i \ge 1$) are invertible affine reparameterizations, $u(k_1) \in \Q[k_1]^r$ and $v(k_2) \in \Q[k_2]^r$ have exact degrees $d_1, d_2 \ge 0$ with linearly independent nonconstant vector coefficients. Branch exhaustively on $(d_1, d_2)$:
  \begin{itemize}[leftmargin=1.4em]
    \item $d_1 = d_2 = 0$: both constant; return $\N^2$ (giving $(a_1 + q_1 \N) \times (a_2 + q_2 \N)$) if equal, else $\emptyset$.
    \item $d_1 = 0, d_2 \ge 1$ (or symmetrically $d_1 \ge 1, d_2 = 0$): $u \equiv u_0$ is constant while some coordinate $v_{j_0}(k_2)$ is nonconstant; find all roots $k_2^* \in \N$ of $v_{j_0}(k_2) = u_{0,j_0}$ by the rational root test, filter by $v(k_2^*) = u_0$, and emit the infinite horizontal rays $\{(k_1, k_2^*) : k_1 \in \N\}$ (symmetrically vertical rays).
    \item $d_1 \ge 1, d_2 \ge 1$: by linear independence of nonconstant vector coefficients, $u : \A^1 \xrightarrow{\sim} C_1 \subset \A^r_\Q$ and $v : \A^1 \xrightarrow{\sim} C_2 \subset \A^r_\Q$ are isomorphisms onto rational normal curves of degrees $d_1, d_2$ whose inverses are given by explicit linear functionals on $\A^r_\Q$. Compute $C_1 \cap C_2$ via Gr\"obner elimination: if $C_1 \neq C_2$, then $C_1 \cap C_2$ is finite, enumerated over $\Q$ by \textbf{(P2)}, and each $p \in (C_1 \cap C_2)(\Q)$ gives at most one $(k_1, k_2) \in \N^2$ via the inverse linear functionals (or the rational root test); if $C_1 = C_2$ (forcing $d_1 = d_2 \ge 1$), then $u^{-1} \circ v \in \Aut(\A^1)$ is explicitly computed as affine linear $k_1 = \alpha k_2 + \beta$ ($\alpha \in \Q^\times, \beta \in \Q$), whose solutions in $\N^2$ are finite if $\alpha < 0$, and empty or an explicit $1$-dimensional progression if $\alpha > 0$. \qedhere
  \end{itemize}
\end{enumerate}
\end{proof}

\needspace{4\baselineskip}
\begin{remark}[Scope boundary for non-semisimple unit-eigenvalue two-orbit intersections]\label{rem:poly_exp_scope}
If $\Phi_1, \Phi_2$ in Theorem~\ref{thm:two_orbit}(ii) are simultaneously non-semisimple with nontrivial Jordan blocks at algebraic units $\lambda_a, \mu_b \in \cO_L^\times$, then multi-term ($\ge 3$-term) vanishing relations yield $2$-variable polynomial-exponential equations $\sum_a P_a(n)\lambda_a^n = \sum_b Q_b(m)\mu_b^m$ (for example, $P(n)\lambda^n + Q(m)\mu^m = c \neq 0$ or $P_1(n)\lambda_1^n + P_2(n)\lambda_2^n = Q(m)\mu^m$ with nontrivial polynomial coefficients), where additive sums obstruct taking placewise logarithms and which lie outside the pure-exponential scope of the Subspace Theorem (Theorem~\ref{thm:alpoge_inputs}(5)). (By contrast, a pure $2$-term equation $P(n)\lambda^n = Q(m)\mu^m$ with multiplicatively independent $\lambda, \mu \in \cO_L^\times$ is directly bounded by Dirichlet's logarithmic unit lattice and Liouville's inequality.) Likewise, dropping zero translation on $\ker(M_{\Phi_i} - I)$ in Theorem~\ref{thm:two_orbit}(ii)(a) allows $f_1(x) = x + c_1$ and $f_2(x) = 2x$ (yielding the non-semilinear intersection $n = 2^m$).
\end{remark}

\section{Discussion}\label{sec:discussion}

The algorithms established in Theorems~\ref{thm:main1}--\ref{thm:main3} resolve the effective Dynamical Mordell--Lang problem across abelian varieties, split (logarithmic-$1$-form presented) and boundary-bounded compactified semiabelian algebraic groups, commuting diagonalizable actions, curves in affine space under arbitrary split polynomial maps in every dimension, and two-orbit intersections for nonlinear ($\deg \ge 2$) polynomials and augmented-diagonalizable or unipotent abelian maps by combining self-contained geometric reductions with the six effective Diophantine and Skolem theorems of \cite{Alpoge2026}. Our proofs and sharpness boundaries point naturally to three concrete conjectures and one sharp threshold problem for future work.

Motivated by Theorem~\ref{thm:semiabelian_dml}(a), Appendix~\ref{app:logforms}, and the canonical equivariant projective compactifications of semiabelian extensions associated to line bundles in $\mathrm{Pic}^0(A)$---together with the fact that every finitely generated subgroup $\Gamma \subset G(K)$ is $S$-integral in a smooth group-scheme model $\mathcal{G}/\cO_{K,S}$ for an explicit finite place set $S$ and therefore avoids the boundary divisor outside $S$---we expect the pre-packaged compactification and boundary-count hypotheses for non-split semiabelian varieties to be removable algorithmically.

\begin{conjecture}[Effective uniform compactification of general semiabelian varieties]\label{conj:semiabelian}
For every semiabelian variety $0 \to T_0 \to G \to A \to 0$ over a number field $K$ specified solely by an effectively presented projective abelian variety $A/K$ and an explicit Yoneda extension class in $\Ext^1_K(A, T_0)$, there is an explicit algorithm that constructs a projective logarithmic-$1$-form compactification $(\overline{G}, \rho, \omega, \mathrm{law})$ (Definition~\ref{def:logforms_compact}) and, for any algebraic $K$-morphism $f(x) = \Phi(x) + c$ and $P \in G(K)$, an explicit uniform orbit boundary-count bound $B_S$ on $\cO_f(P)$. In particular, $\cN(f,P,V)$ is algorithmically computable for every semiabelian variety $G/K$ and closed subvariety $V \subseteq G$.
\end{conjecture}

Moving beyond algebraic groups and curves under split polynomials, the two central remaining positive frontiers of characteristic-zero effective DML are general \'etale endomorphisms (where qualitative structure is due to Bell--Ghioca--Tucker~\cite{BGT10}) and higher-dimensional subvarieties $V \subseteq \A^N$ under split polynomials (where even qualitative DML remains open in general beyond Medvedev--Scanlon~\cite{MS14}, and uniform Bombieri--Lang height bounds would play the role of effective Siegel's theorem).

\begin{conjecture}[Effective DML for \'etale endomorphisms and higher-dimensional split polynomials]\label{conj:etale_split}
Let $K$ be a number field.
\begin{enumerate}[label=\normalfont(\alph*)]
  \item For every quasi-projective variety $X/K$, every \'etale $K$-endomorphism $f : X \to X$, every $P \in X(K)$, and every closed $K$-subvariety $V \subseteq X$, the return set $\cN(f, P, V)$ is algorithmically computable as an explicit finite union of singletons and arithmetic progressions.
  \item For every $N \ge 2$, every split polynomial map $F = (f_1, \dots, f_N) : \A^N_K \to \A^N_K$, every $x \in K^N$, and every closed subvariety $V \subseteq \A^N_K$ of arbitrary dimension, the return set $\cN(F, x, V)$ is algorithmically computable.
\end{enumerate}
\end{conjecture}

In the two-orbit setting, Theorem~\ref{thm:two_orbit}(ii) resolves any pair of non-commuting augmented-diagonalizable or unipotent abelian endomorphisms, leaving open mixed Jordan blocks at algebraic units (Remark~\ref{rem:poly_exp_scope}).

\begin{conjecture}[Effective two-orbit intersections for arbitrary abelian endomorphisms]\label{conj:two_orbit}
For every effectively presented projective abelian variety $A/K$, arbitrary algebraic $K$-morphisms $f_1, f_2 : A \to A$ (not required to commute, be \'etale, or be augmented-diagonalizable or unipotent), and $P_1, P_2 \in A(K)$, emptiness of $I_A(f_1, f_2; P_1, P_2) = \{(n, m) \in \N^2 : f_1^n(P_1) = f_2^m(P_2)\}$ is algorithmically decidable; moreover, non-degenerate multi-term ($\ge 3$-term) $2$-variable polynomial-exponential equations $\sum_a P_a(n)\lambda_a^n = \sum_b Q_b(m)\mu_b^m$ of Remark~\ref{rem:poly_exp_scope} (for nonzero $P_a, Q_b \in L[x]$ and algebraic units $\lambda_a, \mu_b \in \cO_L^\times$) admit effective height bounds.
\end{conjecture}

Finally, on the undecidability side, Theorem~\ref{thm:undecidability}(1) and Remark~\ref{rem:k2_unipotent} show that orbit hitting for $k$ pairwise commuting unipotent automorphisms against a single codimension-$1$ subgroup on $\G_a^d$, $\G_m^d$, or $E^d/\Q$ is many-one equivalent to $k$-variable Diophantine solvability over $\N^k$: decidable at $k = 1$ (and for general subvarieties by Theorems~\ref{thm:main1} and~\ref{thm:semiabelian_dml}), still decidable at $k = 2$ via Theorem~\ref{thm:alpoge_inputs}(6) and genus-$0$ methods \cite{PV02} despite non-semilinear return sets such as $\{(m_1, m_1^2)\}$, and uniformly undecidable at $k = 9$ independently of \cite{Alpoge2026}. Determining the exact minimal undecidable generator count $k_{\min} \in \{3, \dots, 9\}$---which coincides across all three group families with the minimal number of nonnegative integer variables for Hilbert's tenth problem---remains a compelling open problem.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. Following extensive verification, the author stands unreservedly behind every result and claim in this paper and takes full responsibility for it.

\appendix

\section{Explicit Veronese-conic and Segre logarithmic \texorpdfstring{$1$}{1}-forms}\label{app:logforms}

This appendix supplies the self-contained projective constructions used in Theorem~\ref{thm:semiabelian_dml} to equip split semiabelian varieties $A \times \G_m^N$ with explicit projective logarithmic-$1$-form presentations satisfying every axiom of Definition~\ref{def:logforms_compact}.

\begin{lemma}[Veronese-conic logarithmic-$1$-form presentation of $\G_m \subset \PP^2$]\label{lem:veronese_logforms}
Embedding $\G_m \hookrightarrow \PP^2$ via $t \mapsto [t : 1 : t^{-1}]$ onto $\rho_0(Z) = Z_0 Z_2 - Z_1^2 = 0$ with $M = 1$, $g = 1$, boundary sets $\Lambda(1) = \emptyset$, $\Lambda(0) = \Lambda(2) = \{1\}$, forms $c(0, 1, \cdot) = (Z_2, 0, -Z_0)$, $c(0, 0, \cdot) = (2Z_0, -2Z_0, 0)$, $c(0, 2, \cdot) = (0, 2Z_2, -2Z_2)$, and subtraction law $F^{(1)}(Z, W) = (Z_0 W_2, Z_1 W_1, Z_2 W_0)$ satisfies every axiom of Definition~\ref{def:logforms_compact} (on $Z_0 Z_2 = Z_1^2$, every interior point has $Z_0, Z_1, Z_2 \neq 0$, giving the unit axiom; and for every tangent vector $W = (y_0, y_1, y_2)$ satisfying $Z_2 y_0 + Z_0 y_2 = 2 Z_1 y_1$, all three chart evaluations $\omega_0^{(b)}(Z, W)$ ($b \in \{0,1,2\}$) equal $2(y_0/Z_0 - y_1/Z_1)$, giving chart-gluing and vanishing identically at $W = Z$ for the radial axiom), and satisfies $b_{\omega_{\G_m}}(t, 1, t^{-1}) \le \sum_{v \in T} \log N(\mathfrak{p}_v)$ for all $t \in \cO_{K,T}^\times$.
\end{lemma}

\begin{proposition}[Segre product of logarithmic-$1$-form presentations]\label{prop:segre_logforms}
Given two projective logarithmic-$1$-form presentations $(\overline{X}_1, \rho_1, \omega_1, \mathrm{law}_1)$ in $\PP^{r_1}$ and $(\overline{X}_2, \rho_2, \omega_2, \mathrm{law}_2)$ in $\PP^{r_2}$ over $K$ satisfying Definition~\ref{def:logforms_compact} (matching form degrees $M_1 = M_2 = M$ by multiplying $c_1(a,b,l)$ by $X_b^{M_2 - M_1}$ if $M_1 < M_2$, which leaves $\omega_{1,a}^{(b)}$ unchanged on interior charts), equip the Segre product $\overline{X}_1 \times \overline{X}_2 \hookrightarrow \PP^{(r_1+1)(r_2+1)-1}$ (coordinates $Z_{i,j} = X_i Y_j$) with:
\begin{enumerate}[label=\normalfont(\arabic*)]
  \item homogeneous defining equations $\rho_{\mathrm{prod}}$ consisting of all $2 \times 2$ Segre minors $M_{i,j;i',j'}(Z) := Z_{i,j} Z_{i',j'} - Z_{i,j'} Z_{i',j}$ ($0 \le i, i' \le r_1$, $0 \le j, j' \le r_2$) together with $\rho_{1,\alpha}(Z_{\cdot,j})$ ($\forall \alpha, j$) and $\rho_{2,\beta}(Z_{i,\cdot})$ ($\forall \beta, i$);
  \item boundary index sets $\Lambda_{\mathrm{prod}}(i,j) := \{(i',j) : i' \in \Lambda_1(i)\} \cup \{(i,j') : j' \in \Lambda_2(j)\}$;
  \item factor-pulled degree-$M$ logarithmic $1$-forms ($g_{\mathrm{prod}} = g_1 + g_2$) $c_{\mathrm{prod}}(a, (i,j), (i',j')) := \delta_{j',j}\, c_1(a, i, i')(Z_{\cdot,j})$ for $a < g_1$ and $\delta_{i',i}\, c_2(a - g_1, j, j')(Z_{i,\cdot})$ for $a \ge g_1$; and
  \item complete sound subtraction laws
  \[
    F_{\mathrm{prod}}^{(u, v, i_0, i'_0, j_0, j'_0)}(Z, W)_{i,j} \;:=\; Z_{i_0,j_0} W_{i'_0,j'_0} \cdot F_1^{(u)}(Z_{\cdot,j_0}, W_{\cdot,j'_0})_i \cdot F_2^{(v)}(Z_{i_0,\cdot}, W_{i'_0,\cdot})_j.
  \]
\end{enumerate}
Then $(\overline{X}_1 \times \overline{X}_2, \rho_{\mathrm{prod}}, \omega_{\mathrm{prod}}, \mathrm{law}_{\mathrm{prod}})$ satisfies every axiom of Definition~\ref{def:logforms_compact}. Iterating with Lemma~\ref{lem:veronese_logforms} on $A \times \G_m^N$ (where $\Lambda_A = \emptyset$) gives $b_{\omega_{\mathrm{prod}}}(a, t) \le \sum_{v \in T} \log N(\mathfrak{p}_v)$ uniformly for all $(a,t) \in A(K) \times (\cO_{K,T}^\times)^N$.
\end{proposition}

\begin{proof}
\emph{Segre tangent decomposition.} Let $(Z, W)$ be a tangent vector to $V(\rho_{\mathrm{prod}})$ over $L/K$ with $Z \neq 0$. Vanishing of all $2 \times 2$ minors $M_{i,j;i',j'}(Z) = 0$ forces $\mathrm{rank}(Z_{i,j}) = 1$: pick $(i_0, j_0)$ with $Z_{i_0,j_0} \neq 0$ and set $X_i := Z_{i,j_0}$, $Y_j := Z_{i_0,j}/Z_{i_0,j_0}$, so $Z_{i,j} = X_i Y_j$, $\rho_1(X) = 0$, and $\rho_2(Y) = 0$ (by homogeneity of $\rho_2$ and $X_{i_0} \neq 0$). Differentiating $M_{i,j;i_0,j_0}(Z) = 0$ along $W$ gives $W_{i,j} Z_{i_0,j_0} + Z_{i,j} W_{i_0,j_0} - W_{i,j_0} Z_{i_0,j} - Z_{i,j_0} W_{i_0,j} = 0$. Setting $U_i := W_{i,j_0}$ and $V_j := (W_{i_0,j} - W_{i_0,j_0} Y_j)/X_{i_0}$ gives $W_{i,j} = U_i Y_j + X_i V_j$. Differentiating $\rho_{1,\alpha}(Z_{\cdot,j_0}) = 0$ shows $(X, U)$ is tangent to $V(\rho_1)$; differentiating homogeneous $\rho_{2,\beta}(Z_{i_0,\cdot}) = 0$ (degree $e_\beta$) gives $0 = X_{i_0}^{e_\beta} \sum_j V_j \partial_j \rho_{2,\beta}(Y) + X_{i_0}^{e_\beta - 1} W_{i_0,j_0} \sum_j Y_j \partial_j \rho_{2,\beta}(Y)$, where the second sum vanishes by Euler's identity $e_\beta \rho_{2,\beta}(Y) = 0$, showing $(Y, V)$ is tangent to $V(\rho_2)$.

\emph{Verification of Definition~\ref{def:logforms_compact}.} On $Z = X \otimes Y$ and $W = U \otimes Y + X \otimes V$, for $a < g_1$ we have $c_1(a, i, i')(Z_{\cdot,j}) = Y_j^M c_1(a, i, i')(X)$ and (for $i' \in \Lambda_1(i)$) $Z_{i,j}/Z_{i',j} = X_i/X_{i'}$, whence
\[
  \omega_{\mathrm{prod}, a}^{(i,j)}(Z, W) \;=\; \omega_{1,a}^{(i)}(X, U) + \frac{V_j}{Y_j}\,\underbrace{\omega_{1,a}^{(i)}(X, X)}_{= 0 \text{ (radial)}} \;=\; \omega_{1,a}^{(i)}(X, U),
\]
and symmetrically $\omega_{2, a - g_1}^{(j)}(Y, V)$ for $a \ge g_1$ (by the radial identity for $\omega_2$). Hence the unit, radial, gluing, spanning, closedness, and translation-invariance axioms (on an interior chart $(i,j)$, rescaling $X_i = Y_j = 1$ gives $D(X_{i'} Y_j) = D(X_{i'})$) hold directly from $\omega_1, \omega_2$. For completeness and soundness of $\mathrm{law}_{\mathrm{prod}}$, the prefactor $Z_{i_0,j_0} W_{i'_0,j'_0}$ ensures $F_{\mathrm{prod}}^{(u,v,i_0,i'_0,j_0,j'_0)} \neq 0 \implies X_{i_0}, Y_{j_0}, X'_{i'_0}, Y'_{j'_0}$ are all nonzero, so soundness of $\mathrm{law}_1$ and $\mathrm{law}_2$ applies without assuming positive bihomogeneity. Finally, on $A \times \G_m^N$ ($\Lambda_A = \emptyset$), at any finite place $v \notin T$ and $(a,t) \in A(K) \times (\cO_{K,T}^\times)^N$, picking $i_0$ maximizing $|x_{i_0}|_v$ yields an interior chart $o = (i_0, 1, \dots, 1)$ with $\Lambda_{\mathrm{prod}}(o) = \emptyset$ and $|Z_o|_v = \max_{i,\alpha} |Z_{i,\alpha}|_v$, giving $b_{\omega_{\mathrm{prod}}}(a,t) \le \sum_{v \in T} \log N(\mathfrak{p}_v)$.
\end{proof}

\section{Integer-lift size normalization and coset extraction for semiabelian varieties}\label{app:size_norm}

\begin{lemma}[Integer-lift size normalization and orbit coset covering]\label{lem:coset_list_extraction}
Under the hypotheses of Theorem~\ref{thm:semiabelian_dml} (with $T_0$ split over $K_{\mathrm{split}}/K$, replacing $K$ by $K_{\mathrm{split}}$ and $d_K := [K_{\mathrm{split}}:\Q]$), an explicit algorithm computes a finite list $\{q_j + H_j\}_{j=1}^M$ ($q_j \in \Gamma$, $q_j + H_j \subseteq V$) satisfying $V(K) \cap \cO \subseteq \bigcup_{j=1}^M ((q_j + H_j) \cap \Gamma) \subseteq V(K) \cap \Gamma$.
\end{lemma}

\begin{proof}
\emph{Boundary-count base-change scaling.} Because $b_\omega(z)$ in Definition~\ref{def:logforms_compact}(iv) sums $\log N(\mathfrak{p}_w)$ over bad finite places without dividing by field degree, each bad place $v$ of the base field contributes $\sum_{w \mid v} \log N(\mathfrak{p}_w) = (\sum_{w \mid v} f(w/v))\log N(\mathfrak{p}_v) \le [K_{\mathrm{split}}:K]\log N(\mathfrak{p}_v)$ over $K_{\mathrm{split}}$, so $B'_S := [K_{\mathrm{split}}:K]\, B_S$ satisfies $b_{\omega, K_{\mathrm{split}}}(z) \le B'_S$ uniformly on $\cO$.

\emph{Integer-lift witnesses.} Choose a primitive algebraic integer $\theta \in \cO_K$ with monic minimal polynomial $\mu \in \Z[T]$ ($\mu(\theta) = 0$). Write every $K$-coefficient in $\{1, \theta, \dots, \theta^{d_K-1}\}$ as $\frac{1}{D}\sum_{u < d_K} c_u \theta^u$ ($c_u \in \Z$, $D \in \Z_{>0}$) and clear denominators:
\begin{itemize}[leftmargin=1.6em]
  \item clear scalar denominators of each homogeneous $\rho_i$ and $\sigma_i$ individually (preserving zero loci and tangent spaces);
  \item scale all form polynomials $c(a,b,l)$ simultaneously by a single global integer $D_\omega \in \Z_{>0}$ (every axiom in Definition~\ref{def:logforms_compact}(ii)--(iii) is linearly homogeneous in $\omega$, and $b_\omega$ depends only on $\Lambda$);
  \item for each law index $j$, scale the entire tuple $F^{(j)}$ simultaneously by a single integer $D_j \in \Z_{>0}$ (preserving completeness and soundness).
\end{itemize}
Replacing each $\Z[\theta]$-coefficient by its polynomial lift in $\Z[T]$ yields explicit integer polynomials $q$ specializing at $\theta$ to every scaled $\rho_i, \sigma_i, D_\omega c(a,b,l), D_j F^{(j)}_l$. Setting
\[
  s_0 \;:=\; \max\!\Bigl(m_0 + m_V,\ n,\ r+1,\ M,\ g,\ \max_q \deg(q),\ \max_q \bigl\lceil \log_2\bigl(\max(1, \|q\|_1)\bigr) \bigr\rceil\Bigr) \in \N
\]
(where $m_V$ is the number of defining equations $\sigma_i$ of $V$, $n$ is the number of subtraction-law tuples, $q$ ranges over $\{\mu\}$ and all integer lifts above, $\deg(q)$ is total degree including the $\theta$-variable, and $\|q\|_1 := \sum_\alpha |q_\alpha|$) satisfies Definition~\ref{def:logforms_compact}(v).

\emph{Coset extraction.} Invoking Theorem~\ref{thm:alpoge_inputs}(1b) ($C_1 := \ack(18, s_0 + 5)$, $C_2 := \ack(18, s_0 + d_K + 5)$) on every orbit point $x \in V(K) \cap \cO$ produces an irreducible algebraic subgroup $H \subseteq G_{\Qbar}$ of algebraic size $\le C_1$ and a translate $Q = [y] \in G(F')$ with $[F':K] \le C_1$, $x \in Q + H \subseteq V$, and $h(y) \le C_1 B'_S + C_2(1 + \log|D_K|) =: H_{\max}$. By Definition~\ref{def:logforms_compact}(v), on some chart $Z_o = 1$, $H$ admits a transcendence basis $\{b_t : t \in T\}$ such that every remaining coordinate $b_l$ ($l \notin T$) satisfies a nonzero integer polynomial $P_l \in \Z[\{Z_t : t \in T\}, Z_l]$ of total degree $\le C_1$ and $\|P_l\|_1 \le 2^{C_1}$. Since $\{b_t : t \in T\}$ is algebraically independent on $H$, each $\lc_{Z_l}(P_l)$ is nonzero on $H$ and the projection of $V(\rho|_{Z_o=1}, \{P_l\}) \setminus V(D_P)$ to $\A^T \setminus V(D_P)$ is finite for $D_P := \prod_{l \notin T} \lc_{Z_l}(P_l)$; hence every irreducible component has dimension $\le |T| = \dim H$, so saturating $(\rho|_{Z_o=1}, \{P_l\})$ by $D_P$ ensures that $\overline{H}$ is an irreducible component of the saturated projective closure. Enumerating all finitely many $(o, T, (P_l))$ and bounded-degree/bounded-height $Q \in G(\Qbar)$ via \textbf{(P3)}--\textbf{(P4)}, testing explicitly via \textbf{(P1)} and \textbf{(P3)} that $0_G \in Z \cap G$ (excluding boundary-only components), that every subtraction-law tuple $F^{(j)}$ maps $(Z \cap G) \times (Z \cap G)$ into $Z$ (subgroup closure), and that $Q + (Z \cap G) \subseteq V$ strictly on the Zariski-open interior $G \subseteq \overline{G}$ (saturating by $Z_b \prod_{b' \in \Lambda(b)} Z_{b'}$ across all charts $b \in \{0, \dots, r\}$), and filtering via Lemma~\ref{lem:semiabelian_sublattice} for $(Q + H) \cap \Gamma \neq \emptyset$ (replacing $Q$ by an explicit witness $q_j \in (Q + H) \cap \Gamma$) yields the stated covering inclusions.
\end{proof}

\begin{remark}[Concordance with the formal statement files of \cite{Alpoge2026}]\label{rem:lean_concordance}
For readers cross-checking Theorem~\ref{thm:alpoge_inputs} against Alp\"oge's December~7, 2026 Lean~4 statements archive \cite{Alpoge2026}: Parts~(1a)--(1b) correspond to \nolinkurl{EffectiveFaltingsCosets.lean} (projective abelian dichotomy and logarithmic-cotangent coset bound), Part~(2) to \nolinkurl{LangSilvermanConjecture.lean} (canonical height gap), Part~(3) to \nolinkurl{TorsionConjecture.lean} (uniform torsion bound), Part~(4) to \nolinkurl{SkolemProblem.lean} (exact integer recurrence zero-set decidability), Part~(5) to \nolinkurl{EffectiveSubspace.lean} (explicit Subspace Theorem), and Part~(6) to \nolinkurl{EffectiveMordellSharp.lean} (all-degrees Mordell and Siegel bounds).
\end{remark}

\section{Explicit precision and lattice-splitting computations}\label{app:precision}

This appendix collects the self-contained Gr\"obner normal-form, Minkowski--Cramer precision, and Smith Normal Form proofs of Theorems~\ref{thm:segre_sym}, \ref{thm:relation_lattice}, and Lemma~\ref{lem:mult_relation_lattice}.

\begin{proof}[Proof of Theorem~\ref{thm:segre_sym}]
The affine open cover $U_{(a,b)} = U_a \cap [-1]^{-1}(U_b)$ and coordinate ratios $s_{(a,b),(a',b')} = s_{aa'} \cdot [-1]^*(s_{bb'})$ generate $\Gamma(A, U_{(a,b)})$ and separate points (fixing $b' = b$ recovers $s_{aa'}$). First compute the homogeneous radical ideal $I(A) := \sqrt{\langle \rho \rangle} \subset K[X_0, \dots, X_r]$ via Primitive \textbf{(P3)}. Writing $N^{(j)}(Y) := F^{(j)}(e_0, Y)$ (where $F^{(j)}$ is the $j$-th subtraction-law tuple in $\mathrm{law}$) for the complete negation cover, eliminate $(X,Y)$ via Gr\"obner bases from
\[
  I(A)(X) + I(A)(Y) + \bigl\langle Y_a N^{(j)}_b(X) - Y_b N^{(j)}_a(X) : 1 \le j \le n,\ 0 \le a, b \le r \bigr\rangle + \bigl\langle Z_{ab} - X_a Y_b \bigr\rangle
\]
(completeness of $\{N^{(j)}\}$ prevents spurious base-point fibers), and take the radical of the resulting elimination ideal via \textbf{(P3)} to obtain the homogeneous radical ideal $I_{\mathrm{sym}}(A) \subset K[Z_0, \dots, Z_N]$. To represent $[2] : A \to A \subset \PP^N_K$ by homogeneous polynomials in $Z_{ab} = X_a Y_b$ (where $X = c(P)$ and $Y = c(-P)$), for each pair $(u, v)$ of subtraction-law tuples of $(X,Y)$-bidegrees $(d_u, e_u)$ and $(d_v, e_v)$ set $D_{u,v} := \max(d_u + e_v, e_u + d_v)$; then $X(2P) = F^{(u)}(X, Y)$ and $X(-2P) = F^{(v)}(Y, X)$ give, for every $0 \le i_0, j_0 \le r$, the balanced-bidegree $(D_{u,v}, D_{u,v})$ products $X_{i_0}^{D_{u,v} - (d_u + e_v)} Y_{j_0}^{D_{u,v} - (e_u + d_v)} F_a^{(u)}(X, Y) F_b^{(v)}(Y, X)$, which pair $X$- and $Y$-factors into homogeneous degree-$D_{u,v}$ polynomials $G^{(u,v,i_0,j_0)}_{a,b}(Z)$ forming an explicit complete finite cover $\{G^{(j)}(Z)\}_{j=1}^M$ of $[2]$ on $A \subset \PP^N_K$.

For any $m \ge 1$, the $m$-th Veronese embedding $v_m : \PP^N \hookrightarrow \PP^{N_m}$ ($N_m = \binom{N+m}{m} - 1$) satisfies $\max_{|\alpha|=m} |Z^\alpha|_v = (\max_i |Z_i|_v)^m$ at every place $v$, hence $h(v_m(Z)) = m h(Z)$. Search $m = 1, 2, 3, \dots$:
\begin{enumerate}[label=\normalfont(\arabic*),leftmargin=1.8em]
  \item Compute a Gr\"obner basis of $I_{\mathrm{sym}}(A)$ and extract the explicit finite standard-monomial basis $\mathcal{M}_{4m}$ of $W_{4m} := K[Z]_{4m} / I_{\mathrm{sym}}(A)_{4m}$. Parameterizing each $Q_a \in W_{4m}$ uniquely by its $K$-coefficients on $\mathcal{M}_{4m}$, solve the finite homogeneous $K$-linear system in $W_{4m}^{N_m + 1}$:
  \[
    Q_a(Z)\,(v_m(G^{(j)}(Z)))_b - Q_b(Z)\,(v_m(G^{(j)}(Z)))_a \;\equiv\; 0 \pmod{I_{\mathrm{sym}}(A)} \qquad (\forall j, a, b),
  \]
  by reducing each left-hand side to its Gr\"obner normal form modulo $I_{\mathrm{sym}}(A)$ and equating all normal-form coefficients to $0$.
  \item If a nonzero solution $[Q] \in W_{4m}^{N_m + 1}$ exists, lift it to its unique standard-monomial representative $Q = (Q_0, \dots, Q_{N_m}) \in K[Z]_{4m}^{N_m+1}$ and test via Gr\"obner basis whether $I_{\mathrm{sym}}(A) + (Q_0, \dots, Q_{N_m})$ has empty projective zero locus---equivalently, compute $e \ge 4m$ and homogeneous cofactors $A_{i,k} \in K[Z]_{e-4m}$ with $Z_i^e \equiv \sum_{k=0}^{N_m} A_{i,k}(Z) Q_k(Z) \pmod{I_{\mathrm{sym}}(A)}$ for all $0 \le i \le N$.
\end{enumerate}
Because $I_{\mathrm{sym}}(A)_{4m}$ has been quotiented out in $W_{4m}^{N_m+1}$ and $I_{\mathrm{sym}}(A)$ is radical, every nonzero class $[\widetilde{Q}] \in W_{4m}^{N_m+1}$ restricts to a nonzero tuple on $A$. Whenever a base-point-free solution $[Q]$ exists at degree $4m$, any other nonzero solution $[\widetilde{Q}]$ defines the same morphism $v_m \circ [2]$ on $A$; for any prime divisor $D \subset A$, base-point-freeness of $Q$ supplies an index $b$ with $Q_b|_D \not\equiv 0$, so the coordinate ratio $\lambda = \widetilde{Q}_b / Q_b \in K(A)^\times$ is regular along $D$ and thus has no poles anywhere on the smooth proper variety $A$, forcing $\lambda \in H^0(A, \cO_A) = K^\times$. Thus the solution space in $W_{4m}^{N_m+1}$ is strictly $1$-dimensional (no extraneous solutions from $I_{\mathrm{sym}}(A)_{4m}$), so testing any nonzero basis vector suffices. By Serre vanishing ($H^1(\PP^N, \mathcal{I}_A(4m)) = 0$ for $m \gg 0$) and $[2]^* L_{\mathrm{sym}}^{\otimes m} \cong L_{\mathrm{sym}}^{\otimes 4m}$, pulling back hyperplane sections of $\PP^{N_m}$ along $v_m \circ [2]$ lifts to a base-point-free class $[Q] \in W_{4m}^{N_m+1}$ for $m \gg 0$, so the search terminates at a finite $m \ge 1$ with explicit $(Q, e, \{A_{i,k}\})$.

Averaging placewise triangle and ultrametric bounds on $Q_k(Z)$ and $Z_i^e = \sum_k A_{i,k}(Z) Q_k(Z)$ yields, for all $P \in A(\Qbar)$,
\begin{align*}
  m h_{c_{\mathrm{sym}}}(2P) &\le 4m h_{c_{\mathrm{sym}}}(P) + \log\binom{N+4m}{4m} + h_{\mathrm{aff}}(Q), \\
  4m h_{c_{\mathrm{sym}}}(P) &\le m h_{c_{\mathrm{sym}}}(2P) + \log\!\left((N_m+1)\binom{N+e-4m}{e-4m}\right) + h_{\mathrm{aff}}(A).
\end{align*}
Choosing any rational $C_0 \ge \frac{1}{m}\max(\text{upper error}, \text{lower error})$ and setting $C_{\mathrm{diff}} := C_0/3$ gives $|h_{c_{\mathrm{sym}}}(2P) - 4 h_{c_{\mathrm{sym}}}(P)| \le 3 C_{\mathrm{diff}}$, and telescoping $\sum_{j \ge k} C_0/4^{j+1} = C_{\mathrm{diff}}/4^k$ yields the stated error bound and arbitrary-precision computability of $\hat{h}_{c_{\mathrm{sym}}}$ and $\langle \cdot, \cdot \rangle$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:relation_lattice}]
Set $\mu := \mu(F,g)$, $H_{\mathrm{ub}} := \max_u (h_{c_{\mathrm{sym}}}(g_u) + C_{\mathrm{diff}}) + 1$, and $M := H_{\mathrm{ub}} + 1$. Process $u = 1, \dots, s$ while maintaining a torsion-independent basis $\{e_1, \dots, e_k\} \subseteq \{g_1, \dots, g_{u-1}\}$ with Gram matrix $G_k$:
\begin{itemize}[leftmargin=1.6em]
  \item For $k = 0$, test $g_u \in A(F)_{\tors}$ via Lemma~\ref{lem:torsion_oracle}; if non-torsion, set $k := 1$ and $e_1 := g_u$.
  \item For $k \ge 1$, set $d := k+1$, $D_d := (\mu/d)^d$, and approximate the Gram matrix $G_d$ of $(e_1, \dots, e_k, g_u)$ within $\delta_d := \min(1, D_d/(4 \cdot d! \cdot d \cdot M^{d-1}))$ so $|\det \widetilde{G}_d - \det G_d| \le D_d/4$. By Lemma~\ref{lem:minkowski_gram}, $\det \widetilde{G}_d \ge D_d/2 \iff \det G_d > 0$ (append $e_{k+1} := g_u$). Otherwise $\det G_d = 0$, so $g_u = \sum_{i=1}^k w_i e_i$ in $\Gamma \otimes \Q$ with $w = G_k^{-1} b \in \Q^k$. If $q \ge 1$ is the minimal common denominator of $w$, then $[(\Z e_1 + \dots + \Z e_k + \Z g_u)/\tors : (\Z e_1 + \dots + \Z e_k)/\tors] = q$, so Lemma~\ref{lem:minkowski_gram} and Hadamard's inequality $\det G_k \le H_{\mathrm{ub}}^k$ yield $q \le Q_{\max} := \lfloor (k H_{\mathrm{ub}}/\mu)^{k/2} \rfloor$. Approximating $G_k, b$ within $\delta'_k \le \min(1, D_k/(2 k! k M^{k-1}), D_k^2 \eta / (4 k! k M^{k-1}(k! M^k + D_k)))$ (so $\Delta := k! k M^{k-1} \delta'_k \le \min(D_k/2, D_k^2 \eta / (4(k! M^k + D_k)))$) with $\eta := 1/(4 Q_{\max})$ guarantees by Cramer's rule that $|\tilde{w}_i - w_i| < 1/(4 Q_{\max})$; looping $m = 1, \dots, Q_{\max}$ and testing $m g_u - \sum_i \round(m \tilde{w}_i) e_i \in A(F)_{\tors}$ via Lemma~\ref{lem:torsion_oracle} recovers the exact minimal $q_u$ and exact $w^{(u)} \in \Q^k$.
\end{itemize}
Finally, if $r_\Gamma := k = 0$, then $\Gamma = T$ is enumerated directly via Lemma~\ref{lem:torsion_oracle} ($|T| \le T_{\max}$). For $r_\Gamma \ge 1$, set $M_{\mathrm{den}} := \lcm_u q_u$, form $W \in \Z^{s \times r_\Gamma}$ with rows $M_{\mathrm{den}} w^{(u)}$, and compute its Smith Normal Form $U W V = D$: the last $s - r_\Gamma$ rows of $U$ form a $\Z$-basis of $\Lambda_{\Gamma,\tors}$ (generating $T = \Gamma_{\tors}$, whose finite addition table is computed via Lemma~\ref{lem:torsion_oracle} and whose exact kernel $\Lambda_\Gamma = \ker(\Z^{s-r_\Gamma} \to T) \subseteq \Lambda_{\Gamma,\tors}$ is extracted by finite-abelian-group SNF), the first $r_\Gamma$ rows give $f_1, \dots, f_{r_\Gamma}$, and $U^{-1}$ yields exact coordinates of every $g_u$ in $\Z^{r_\Gamma} \oplus T$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mult_relation_lattice}]
\emph{Step~1 ($N = 1$: exact relation lattice for $\gamma_1, \dots, \gamma_s \in K^\times$).} Let $T \subset M_K^0$ be the finite set of finite places where any $\gamma_j$ has valuation $\neq 1$, and define $\mathrm{Log} : \cO_{K,T}^\times \to \R^M$ ($M = |M_K^\infty| + |T|$) by $x \mapsto (n_\nu \log|x|_\nu)_{\nu \in M_K^\infty} \oplus (\log|x|_v)_{v \in T}$, where the product formula yields $\|\mathrm{Log}(\alpha)\|_1 = 2 d h(\alpha)$. For any $\alpha \in K^\times$ with $h(\alpha) \le 1$, its minimal primitive integer polynomial $P(X) = \sum_{j=0}^m a_j X^j$ has degree $m \le d$ and Mahler measure $M(P) = \exp(m h(\alpha)) \le \exp(d)$, whence $|a_j| \le \binom{m}{j} M(P) \le 2^d \exp(d)$ for all $0 \le j \le m$. Explicit Northcott enumeration of $\{\alpha \in K^\times : h(\alpha) \le 1\}$ therefore computes the finite root-of-unity group $\mu(K) = \langle \zeta \rangle$ ($w_K := |\mu(K)| \le 2 d^2$, as $\varphi(n) \ge \sqrt{n/2}$) and the strict gap $\eta_K := \min(\{1\} \cup \{h(\alpha) : \alpha \in K^\times,\ 0 < h(\alpha) \le 1\}) > 0$, so every non-torsion $\alpha \in \cO_{K,T}^\times$ satisfies $\|\mathrm{Log}(\alpha)\|_2 \ge \delta_K := 2 d \eta_K / \sqrt{M} > 0$.

Set $v_j := \mathrm{Log}(\gamma_j)$ and pick an explicit rational $L_0 \ge \max(\delta_K, \max_j \|v_j\|_2)$. Process $j = 1, \dots, s$ maintaining an $\R$-independent basis $B = \{v_{j_1}, \dots, v_{j_k}\}$ ($k \ge 0$, initially $0$):
\begin{itemize}[leftmargin=1.6em]
  \item If $k = 0$, test $\gamma_j^{w_K} = 1$; if yes, record $q^{(j)} = ()$, $a_{0,j} := 1$ (torsion), else set $k := 1, j_1 := j$.
  \item If $k \ge 1$, Lemma~\ref{lem:minkowski_gram} on $\Lambda_{\mathrm{sat}} := \mathrm{Log}(\cO_{K,T}^\times) \cap \spn_\R(B)$ yields $\covol(\Lambda_{\mathrm{sat}}) \ge (\delta_K/\sqrt{k})^k$. Whenever $v_j = \sum_{a=1}^k q_a v_{j_a} \in \spn_\R(B)$, the index $I := [\Lambda_{\mathrm{sat}} : \Z B] = \covol(\Z B)/\covol(\Lambda_{\mathrm{sat}})$ satisfies $I \le D_k := \lceil (\sqrt{k} L_0 / \delta_K)^k \rceil$ (by Hadamard's bound $\covol(\Z B) \le L_0^k$), with $I q_a \in \Z$ and $|I q_a| \le L_0^k / \covol(\Lambda_{\mathrm{sat}}) \le D_k$ (by Cramer's rule and Hadamard, cancelling $\covol(\Z B)$). Thus $v_j \in \spn_\R(B)$ if and only if there exists $(a_0, \mathbf{a}) \in \{1, \dots, D_k\} \times [-D_k, D_k]^k$ with $(\gamma_j^{a_0} \prod_{\ell=1}^k \gamma_{j_\ell}^{a_\ell})^{w_K} = 1$. Testing this finite box decides $\R$-independence exact-algebraically: if no solution exists, append $j_{k+1} := j$ and increment $k$; otherwise record the minimal $a_{0,j} := a_0 \ge 1$ and $\mathbf{a}^{(j)} := \mathbf{a}$ (giving $q^{(j)} := -\mathbf{a}^{(j)}/a_{0,j}$).
\end{itemize}
Let $t := k$ be the final rank of $B$. If $t = 0$, then $\Lambda_{\mathrm{tor}} := \{\mathbf{m} \in \Z^s : \prod_j \gamma_j^{m_j} \in \mu(K)\} = \Z^s$. If $t \ge 1$, pad each $q^{(j)}$ with trailing zeros to length $t$ (setting $q^{(j_a)} := e_a, a_{0,j_a} := 1$), set $M_{\mathrm{den}} := \lcm_j a_{0,j}$, and form $W \in \Z^{s \times t}$ with rows $M_{\mathrm{den}} q^{(j)}$; since $\mathbf{m} \in \Lambda_{\mathrm{tor}} \iff \mathbf{m}^T W = \mathbf{0}$, Smith Normal Form $U W V = D$ yields an exact $\Z$-basis $\mathbf{b}_1, \dots, \mathbf{b}_{s-t}$ of $\Lambda_{\mathrm{tor}}$ from the last $s - t$ rows of $U$. Finally, compute $e_\ell \in \Z/w_K\Z$ with $\prod_j \gamma_j^{b_{\ell,j}} = \zeta^{e_\ell}$ and solve $\sum_\ell c_\ell e_\ell \equiv 0 \pmod{w_K}$ via SNF to output a $\Z$-basis of $\Lambda \subseteq \Z^s$.

\emph{Step~2 (General $N \ge 1$ and $\mu$-membership).} For each coordinate $k = 1, \dots, N$, apply Step~1 to $(\gamma_{1,k}, \dots, \gamma_{s,k}, \mu_k^{-1}) \in (K^\times)^{s+1}$ to compute a $\Z$-basis of $\widetilde{\Lambda}^{(k)} := \{(\mathbf{m}, m_{s+1}) \in \Z^{s+1} : \mu_k^{-m_{s+1}} \prod_{j=1}^s \gamma_{j,k}^{m_j} = 1\}$, and compute $\widetilde{\Lambda} := \bigcap_{k=1}^N \widetilde{\Lambda}^{(k)}$ via SNF. Then $\Lambda = \{\mathbf{m} : (\mathbf{m}, 0) \in \widetilde{\Lambda}\}$ is extracted by SNF on the $(s+1)$-st coordinate, and $\exists \mathbf{m}_0$ with $\prod_j \gamma_j^{m_{0,j}} = \mu$ holds if and only if the $\gcd$ of the $(s+1)$-st coordinates of the basis of $\widetilde{\Lambda}$ equals $1$, in which case the Extended Euclidean Algorithm outputs $(\mathbf{m}_0, 1) \in \widetilde{\Lambda}$.
\end{proof}

\end{document}